\documentclass[11pt,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.08in,textheight=9in,headheight=14pt,headsep=16pt]{geometry}
\usepackage{amssymb,mathtools,array,microtype}
\usepackage{tikz-cd}
\usepackage{xcolor}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{accent}{RGB}{141,67,25}
\definecolor{ink}{RGB}{26,65,101}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Coherent braid group actions from perverse schobers of type A},
 pdfauthor={Bingyu Xia},
 pdfsubject={Higher category theory and braid groups}}
\usepackage{bookmark}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Lax}{\mathrm{Lax}}

\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}
\newcommand{\cB}{\mathcal B}
\newcommand{\cL}{\mathcal L}
\newcommand{\cU}{\mathcal U}

\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}

\newcommand{\cK}{\mathcal K}

\newcommand{\Ran}{\operatorname{Ran}}

\newcommand{\cl}[1]{\lvert N #1\rvert}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newtheorem{rem}[thm]{Remark}
\newtheorem{example}[thm]{Example}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cF}{\mathcal F}
\newcommand{\cH}{\mathcal H}
\newcommand{\cI}{\mathcal I}

\newcommand{\cM}{\mathcal M}
\newcommand{\cS}{\mathcal S}
\newcommand{\cT}{\mathcal T}
\newcommand{\cV}{\mathcal V}
\newcommand{\cW}{\mathcal W}
\newcommand{\id}{\mathrm{id}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\St}{\mathrm{St}}
\newcommand{\Br}{\mathrm{Br}}
\newcommand{\ex}{\mathrm{ex}}
\newcommand{\ra}{\longrightarrow}
\newcommand{\xto}[1]{\xrightarrow{#1}}
\newcommand{\emp}{\varnothing}
\newcommand{\dd}{\mathbf d}
\newcommand{\aaW}{\mathbf a}
\newcommand{\bbW}{\mathbf b}
\newcommand{\Nn}{\mathsf N}
\newcommand{\Gg}{\mathsf G}
\newcommand{\BC}{\mathrm{BC}}
\newcommand{\sg}{\mathrm{sg}}
\newcommand{\ev}{\mathrm{ev}}
\DeclareMathOperator{\Fun}{Fun}
\DeclareMathOperator{\Map}{Map}
\DeclareMathOperator{\Nat}{Nat}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Tw}{Tw}
\DeclareMathOperator{\fib}{fib}
\DeclareMathOperator{\tfib}{tfib}
\DeclareMathOperator{\hofib}{hofib}
\DeclareMathOperator{\colim}{colim}
\DeclareMathOperator{\Path}{Path}
\DeclareMathOperator{\Comp}{Comp}
\DeclareMathOperator{\Perf}{Perf}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\begin{document}
\title[Coherent braid actions from schobers]{Coherent braid group actions from\\ perverse schobers of type \(\mathbb A\)}
\author{Bingyu Xia}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
  \centering
  \author@andify\authors
  \vskip 12pt
  {\normalsize\authors\par}
  \vskip 3pt
  {\small Foresight Quantum, Shanghai, China\par}
  \endgroup
}
\makeatother
\date{}
\begin{abstract}
We construct a homotopy coherent braid group action on the open category
of a single perverse schober of type \(\mathbb A\). This proves
Conjecture~3.32 of Dyckerhoff and Wedrich with the following conventions.
We apply the vanishing axiom to every pair in its stated range, impose
both rank-two square conditions on each three-strand block, and read
the varying cuts in the recursion from the composition square.
The construction compares moving a strand across a block in one step
with moving it across the parts of any subdivision in succession.
A single diagram of paths encodes these comparisons before we take
total fibers. On four or more strands, transposition reduces the case
of coincident input and output cuts to a vanishing test at distinct cuts.
We also prove a relative universal property of strand insertion on
quotient Salvetti complexes. For a fixed multiplicative section, the
space of universal operations equipped with insertion homotopies is
contractible. For adjacent generators the resulting braid comparison
agrees with the one defined by the common total fiber in rank two.
\end{abstract}
\maketitle

\section{Introduction}

A perverse schober of type \(\mathbb A_{m-1}\) in the sense of Dyckerhoff
and Wedrich \cite{DW} is a diagram indexed by the compositions of \(m\).
Its value at the finest composition is a stable \(\infty\)-category \(C\).
The \(m-1\) elementary refinements into this vertex define twists \(T_i\).
For \(m=3\), Dyckerhoff and Wedrich construct a coherent braid group
action. In arbitrary rank they obtain a homomorphism \(\Br_m\to\pi_0\Aut_{\ex}(C)\)
\cite[Theorem~3.30 and Corollary~3.31]{DW}. Their Conjecture~3.32
asks for a canonical lift of this homomorphism to a coherent action.

Fix a model for each \(T_i\). A relation between two words calls for
a path between the corresponding composites in \(\Aut_{\ex}(C)\). On four
strands these paths occur on the faces of a three-dimensional cell.
The faces together define a map from the boundary sphere to
\(B\Aut_{\ex}(C)\). The map must extend over the cell. As the number
of strands increases, the same extension problem arises in every
higher dimension.

We use the composition square in \cite[Definition~3.14(2)]{DW} to identify
the two varying cuts in the recursion of Dyckerhoff and Wedrich. We impose
both three-strand square conditions of \cite[Definition~2.6 and \S3.5]{DW}
and apply \cite[Definition~3.17]{DW} to every pair in its stated range.
Examples~\ref{fourstrandtests} and~\ref{rankfailure} show how these
conventions affect the class of diagrams to which the proof applies.

\begin{thm}\label{main}
Let \(m\ge 2\) and let \(X\) be an admissible composition diagram
in \(\St\) as in Definition~\ref{admissible}. In particular, one may
take an \(\mathbb A_{m-1}\)-schober in the sense of Dyckerhoff and
Wedrich \cite[Definition~3.17]{DW}, using their composition square
(Definition~3.14(2)) and imposing their rank-two axioms (Definition~2.6)
on every three-strand block. Put \(C=X_{1^m}\) and write
\[
 F_i:X_{1^{i-1}2\,1^{m-i-1}}\ra C,\qquad
 T_i=\fib(F_iF_i^R\xto{\varepsilon_i}\id_C).
\]
There is a canonical based map
\[
 a_X:B\Br_m\ra B\Aut_{\ex}(C)
\]
natural under label-preserving equivalences of \(X\).
The positive generator \(\sigma_i\) acts by \(T_i\).
The braid comparisons agree with \cite[Theorem~3.30]{DW} for adjacent
generators and with the interchange of \cite[Remark~2.4]{DW} for distant
generators.
\end{thm}

Here \(\Aut_{\ex}(C)\) is the space of exact self-equivalences under
composition. Equivalently, the theorem gives a local system on the
unordered configuration space of \(m\) points in the complex plane.
The single diagram \(X\) suffices for the construction, without a
factorizing family extending it or a tensor decomposition of its vertices.

\subsection{Moving one strand}
Start with a block of \(r\) strands and an extra strand
on its right. Moving the extra strand across the block
from right to left gives the word \(K'=T_1\cdots T_r\).
Each elementary crossing within the original block shifts
one position to the right, so we seek a comparison
\[
  K'T_i\simeq T_{i+1}K' \qquad(1\le i<r).
\]
For \(r=2\) we recover the adjacent braid relation since
\(K'T_1=T_1T_2T_1\) and \(T_2K'=T_2T_1T_2\). For \(r=3\)
the two comparisons must also transport the homotopy that
realizes the braid relation within the original block.
This is the first three-dimensional coherence condition.

Fixing the extra strand at the right and left ends gives two diagrams
indexed by the compositions of \(r\). An equivalence between them
transports every construction natural in the original diagram,
including the braid comparisons within the block. We want its
components at the single-block and open vertices to be the higher
twist \(T_{r,1}\) and the product \(K'\), respectively.
Thus each split \(r=a+b\) calls for a filling of the square
\[
\begin{tikzcd}[row sep=large,column sep=huge]
 X_{(r,1)} \ar[r,"T_{r,1}"]\ar[d]& X_{(1,r)}\ar[d]\\
 X_{(a,b,1)}\ar[r,"{T_{a,1}\,T_{b,1}}"']&X_{(1,a,b)} .
\end{tikzcd}
\]
In the bottom row \(T_{b,1}\) acts first on the last two
blocks, followed by \(T_{a,1}\) on the first two. We omit
the fixed blocks from the notation for each twist. The fillings
of these squares must agree under further subdivision.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
 \foreach \x in {0,4.75,9.5}{
    \draw[ink,thin] (\x-1.42,0) -- (\x+1.42,0);}
 \foreach \x/\l in {-1.02/{a},0/{b},3.73/{a},5.77/{b},9.5/{a},10.52/{b}}{
   \draw[draw=ink,fill=ink!6] (\x-.40,-.28) rectangle (\x+.40,.28);
   \node at (\x,0) {\(\l\)};}
 \foreach \x in {1.02,4.75,8.48}{
    \fill[accent] (\x,0) circle (.106);
    \node[accent,above] at (\x,.17) {\(1\)};}
 \draw[->,thick,ink] (1.63,0)--node[above]{\(T_{b,1}\)}(3.12,0);
 \draw[->,thick,ink] (6.38,0)--node[above]{\(T_{a,1}\)}(7.87,0);
 \draw[->,ink] (0,-.44) to[out=-25,in=205]
    node[below,pos=.5]{one transport, restricted to the split} (9.5,-.44);
\end{tikzpicture}
\caption{The extra strand (dot) moves past both blocks in one step along
the curved arrow and stops between them along the upper path. The comparison
of these paths must be natural under refinements of either block.}
\label{strandpicture}
\end{figure}

\subsection{Recovering the action from insertion}
Let \(K_r\) be the quotient Salvetti complex on \(r\) strands.
Juxtaposition makes \(K\) a graded semigroup. For a graded semigroup of
spaces \(B\) with \(u\in B_1\), let \(PB\) parametrize pairs
\[
 (x,\text{ a path from }xu\text{ to }ux),\qquad x\in B_r.
\]
Multiplication runs the right-hand path first, just as in
Figure~\ref{strandpicture}. Inserting the largest label gives a
multiplicative section \(\sigma:K\to PK\). For any multiplicative
section \(S:B\to PB\), we construct a map of graded semigroups
\(f:K\to B\) carrying the vertex of \(K_1\) to \(u\), together with
a homotopy \(Sf\simeq(Pf)\sigma\) over \(f\). Such pairs form a contractible space.

Products of lower weights cover the complement of the open top cell
in \(K_{r+1}\). During insertion the open top cell of \(K_r\)
sweeps out the remaining cell. The two end faces are ordinary products. The rest
of the boundary records the subdivision rule in Figure~\ref{strandpicture}.
The homotopy in the pair specifies the boundary comparison used
in the next weight.

Starting at a point, the section traces a loop representing a crossing.
On this loop it traces a square with two successive crossings along
each horizontal side. The prescribed boundary identifications turn
the square into the six-sided braid cell. A further application of
the section gives a three-dimensional family with a copy of the
braid cell at each end. Multiplicativity determines the remaining
faces. In general the induction applies the section to the entire
complex of the preceding weight.

We take \(B=A\), the semigroup of operations on composition diagrams.
This lets us construct \(S\) independently of the induction defining
\(f\). In weight \(m\) we evaluate only on the given diagram
\(X\). Canonicity in Theorem~\ref{main} means naturality in \(X\)
with the stated normalizations. The contractibility assertion
concerns operations together with their insertion homotopies.

\subsection{Coherence under subdivision}

To construct \(f\), we combine a geometric extension theorem with transport on composition diagrams.
\[
\begin{tikzcd}[column sep=large,row sep=large]
 \text{insertion on }K \ar[r]&
 \text{relative extension}\ar[dr]\\
 \text{transport on diagrams}\ar[r]&
 (S:A\to PA) \ar[r] & (f:K\to A) \ar[r,"\ev_{m,X}"] & a_X
\end{tikzcd}
\]
The two constructions determine \(f\) by Corollary~\ref{contract}.
Consider the bottom row for three blocks \(a|b|c\). Splitting off
\(a\) or \(c\) first leads to the same three crossings, but the
equivalences for the individual splits give two composites.
We need a homotopy between them compatible with further subdivision
into four blocks.

To construct this homotopy, we arrange paths of cuts on a single
line with a possible stop at each integer. The route through \(a|b|c\)
retains both internal stops. Skipping either stop gives the positions
along one of the two intermediate routes. To identify the operations
on that route we also change the decoration of the skipped cut,
which records whether the crossing has already split there.

Each segment has its own deletion coordinates. Joining two segments
takes the union of their coordinate sets, while restricting to
a segment discards the coordinates outside it. We perform both
operations on the line \eqref{unitpath} before taking fibers.
Lemma~\ref{fourmodels} then lifts the composition simplices
together with their limit cones. These lifts give the homotopy for
three blocks and its higher analogues for any number of blocks.

The maps of diagrams arise from adjunctions and need not be
invertible. They yield paths of operations because the comparison
becomes invertible on total fibers (Proposition~\ref{split}).
For a split \(s=a+1\) with \(a\ge2\), Lemma~\ref{transpose} reduces
the test to one at distinct cuts by transposing the entire comparison.
For \(2=1+1\) a rank-two square gives the test directly.

Lemma~\ref{strong} applies these local tests at each split, and
Lemma~\ref{desc} recovers the comparison on the original diagram.
Proposition~\ref{factor} assembles the resulting paths into a family
indexed by intervals. Theorem~\ref{sectionthm} constructs \(S\) from
this family. Formulas~\eqref{convex} and~\eqref{decorationstrip} describe
how the positions and decorations change in two successive mergers.

\paragraph{Naturality under subdivision.}
Consider a route with stops \(r>b>a>0\). Forgetting
the stop at \(b\) composes two transports. Restricting
the route to the segment between \(b\) and \(a\)
gives a shorter transport with the other blocks
fixed. Refining an input changes its target by
restriction and introduces a cut with decoration zero.

These operations must commute. For instance, refining an input and
then taking a two-dimensional face must give the restriction of the
whole face, including its filling homotopy. Even at fixed weight, choosing
comparisons separately would leave a new choice for each composite.
The parameter category of Section~\ref{subdivision} indexes these changes
and their composites. We keep the comparison maps throughout the
following sequence of diagrams.
\[
\begin{tikzcd}[row sep=large,column sep=large]
 \text{lines of refinements}
    \ar[r,"{\text{adjoints}}"]&
 \text{lax transformations}
    \ar[r,"{\text{limit cones}}"]&
 \text{total fibers}\ar[d,"{\text{local tests}}"]\\
 \text{paths of operations}&
 \text{diagrams on } C_E \ar[l,"{\text{currying}}"']&
 \text{strong cells on } P_E \ar[l,"{\text{descent}}"']
\end{tikzcd}
\]
The vertical arrow applies the local tests to every
edge. Whenever we choose a right adjoint or a limit
cone, we lift the entire diagram along an equivalence
of spaces. This preserves the chosen filling of a
face each time it occurs in a larger simplex.
Figure~\ref{slotinterior} shows how a single merger
of three letters uses the interior of a tetrahedron.

Because the relative universal property in
Theorem~\ref{extension} retains the prescribed
homotopies on lower-dimensional cells, we can
check the braid comparison in Proposition~\ref{calibrate}
independently of the higher cells.

\subsection{Scope and conventions}
Section~\ref{local} lists the schober axioms we use and explains the range
of the recursion in \cite[Definition~3.14]{DW}. In particular,
Lemma~\ref{transpose} uses the distinct cuts \(s-1,1\), so we need no
extension of the recursion to coincident cuts in higher rank. We prove the
universal property in Sections~\ref{paths} and~\ref{universal}, construct
the section in Sections~\ref{operations}--\ref{sectionconstruction}, and
identify the low-dimensional comparisons in Section~\ref{evaluation}.

We work with spaces and \(\infty\)-categories. In an \((\infty,2)\)-category,
each Hom is an \(\infty\)-category. Its underlying space retains
the objects and equivalences. A diagram of modifications in the Hom
may also contain noninvertible arrows, so we indicate when we pass
to the core \((-)^\simeq\). All limits, fibers, and spaces of
choices are derived, and diagrams include their higher simplices.

In the composite \(gf\) we apply \(f\) first and \(g\) second.
We use the same convention for words in a fundamental group.
Let \(\cS\) denote the category of spaces. For an integer
\(d\ge0\), \([d]\) denotes the set of cuts \(\{1,\ldots,d\}\),
while \(\langle d\rangle=\{0,\ldots,d\}\) indexes a simplex.
Intervals of cuts are integer intervals. We enlarge
universes when forming categories of operations and ends.

\paragraph{Dependence on the input.}
Only the operations are constructed simultaneously in all
weights. The induction through weight \(m\) uses the section
through weight \(m-1\). At this last stage the section acts
on diagrams of size \(m\). Restriction to a list of blocks
gives every smaller diagram needed on an attaching face,
so the input need never extend beyond weight \(m\).

\clearpage
\tableofcontents

\paragraph{Guide to notation.}
We use paths in two senses. A path in a space records a homotopy.
A path of cuts is a zigzag of refinements, evaluated by using the right
adjoint whenever we traverse an arrow backwards. The value of a single
zigzag need not be invertible. We obtain transport by taking the total
fiber of a cube of such values.

\begin{center}
\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}l@{\quad}p{3.73in}@{\quad}r@{}}
 \textit{Notation} & \textit{Role in the construction} & \textit{See}\\
 \noalign{\vskip3pt}\hline\noalign{\vskip3pt}
 \(\Comp(r)\) & Compositions of \(r\), ordered by adding cuts. & \S\ref{local}\\
 \(\BC(Z)\) & Square of mates testing the defect of a cube. & \eqref{bcpaths}\\
 \(\cL_P(A,B)\) & Lax transformations and their modifications. & \eqref{laxpull}\\
 \(\cW,\, PB\) & Words and paths moving the chosen point. & \eqref{PB}\\
 \(K_r,\, L_rK\) & Quotient Salvetti complex and its proper products. & \eqref{squaregeom}\\
 \(Q_r,\,\delta_E\) & Admissible diagrams and restriction to blocks. & \eqref{delta}\\
 \(A_r,\,u\) & Operations and the chosen one-strand operation. & \eqref{oper}\\
 \(\cT_r\) & Universal target \(\cT(Q_{r+1},\one)\) for transport. & \eqref{univend}\\
 \(C_E,\,P_E\) & Refinements of \(E\) and auxiliary cut parameters. & \eqref{PE}\\
 \(\Nn,\,\Gg\) & Two deletion squares compared at a split. & \eqref{NG}\\
 \(Z_E,\,I\) & Decorations of cuts and a set of deletions. & \eqref{formula}\\
 \(D_F,\,Z_E(F)\) & Allowed stops and decorations full at those stops. & \eqref{slotfunctors}\\
 \(\Psi_E,\,\Phi_{E,F}\) & Transport on the long edge and the slot simplex. & \eqref{phiflag}\\
 \(F_-,\,F_+\) & Slots allowed and decorations forced to be full. & \eqref{pairineq}\\
 \(S,\,f\) & Multiplicative section and resulting map \(K\to A\). & \eqref{action}
\end{tabular}
\end{center}

\paragraph{Reading the indices.}
In a single active block, \(r\) counts the original strands,
so the ambient diagram has \(r+1\) strands. The cut set
\(E\) subdivides the original block. Inserting a strand
at a slot \(c\) shifts every cut strictly to its right
by one. For instance, inserting at the cut \(2\) of \(2|3\)
gives \(2|1|3\), with cuts \(2,3\). We measure positions
from the left and elapsed time from the right, so the
moving strand reaches this slot at time \(5-2=3\).
\clearpage

\section{Local hypotheses and the calculus of paths}\label{local}

\subsection{Composition diagrams}
Identify \(\Comp(m)\) with the poset of subsets of \([m-1]\) ordered by
inclusion. A cut \(i\) separates positions \(i\) and \(i+1\), and a
morphism adds cuts. The refinements of a fixed composition form the product
of the composition posets of its parts. When we vary a single part, we call
it the \emph{active block}. The whole input may also be the active block.

Let \(\cM\) be a locally stable \((\infty,2)\)-category, so each
\(\Hom_{\cM}(x,y)\) is stable and composition is exact in each variable.
Our main example is \(\St\), whose objects are stable
\(\infty\)-categories, with exact functors as morphisms and natural
transformations as two-morphisms. Write \(X_U\) for the value of a
composition diagram at a set of cuts. For a square
\[
\begin{tikzcd}[column sep=large]
 A\ar[r,"I"]\ar[d,"J"']&B\ar[d,"F"]\\
 C\ar[r,"G"']&D
\end{tikzcd}
\qquad FI\simeq GJ
\]
the right mate \(JI^R\to G^RF\) is the transpose of
\(GJI^R\simeq FII^R\to F\). We use the fiber convention for its defect.
For a cube \(D\) on a finite set of directions, put
\[
 \tfib D=\fib\left(D_\emp\ra\lim_{U\ne\emp} D_U\right).
\]
Iterating fibers in any order computes the total fiber. The
projections of the limit cones specify the comparisons between
orders. For a cube with directions \(S\), extend the diagram to
\((0\to 1\leftarrow *)^S\) by assigning zero to every tuple
containing a star. This is a left Kan extension since no arrow
leaves the original cube. Taking limits one coordinate at a time
gives the iterated fiber. To compare it with the formula above,
choose one coordinate and write \(D^0\to D^1\) for the corresponding
faces. For \(j=0,1\) let \(L^j\) be the limit of \(D^j\) with
its initial vertex removed. The punctured cube has limit
\(L^0\times_{L^1}D^1_\emp\). Indeed, a cone on it consists of
cones on the punctured zero face and the entire one face that
agree on restriction to the punctured one face. Pasting pullbacks
therefore identifies the total fiber above with the fiber of
\(\fib(D^0_\emp\to L^0)\to\fib(D^1_\emp\to L^1)\). The induction
begins with a single vertex. All comparisons are maps of cones
and preserve the nullhomotopies encoded by the star entries.

\subsection{The three-dimensional test}
For a cube \(Z\) on coordinates \((o,i,z)\), take input \(010\) and output
\(100\). The Beck--Chevalley square, in the notation of
\cite[Construction~3.7 and Example~3.8]{DW}, is given by the four paths
\begin{equation}\label{bcpaths}
\begin{array}{c|l}
00&010\leftarrow000\to100\\
01&010\to011\leftarrow001\to101\leftarrow100\\
10&010\to110\leftarrow100\\
11&010\to111\leftarrow100 .
\end{array}
\end{equation}
The first bit indexes the rows of the square and the second the columns.
Read each path from left to right, taking the right adjoint whenever
a step runs against an arrow. The vertical maps are the ordinary mates
at \(z=0,1\). For a horizontal map, transport the input forward in
\(z\) and the output back by the right adjoint. This prescription also
determines the homotopy that makes the square commute. Equivalently,
insert identity steps and apply Lemma~\ref{ladder} to the resulting
ladder. Write \(\BC(Z)\) for this square. The defect vanishes
precisely when \(\BC(Z)\) is cartesian, or equivalently bicartesian.

For distinct cuts \(o,i,z\), let \(Z(o,i;z)\) denote the cube in which only
these positions vary and all other internal cuts are absent. For two
distinct cuts \(o,i\), write \(Z(o,i)\) for the analogous square. External
cuts remain fixed.

A crossing must be invertible at every vertex, as must its
comparison with each refinement. The position of the refinement
determines the test. An ordinary mate suffices when a fixed
separator lies between the two operations. A split within the
moving block requires a square of mates. If the input and output
cuts coincide, we test invertibility only after taking fibers
in both directions.

\begin{defn}\label{admissible}
Call a composition diagram \emph{admissible} if its refinements have
right adjoints and it satisfies the following conditions in every active
block, including after any fixed subdivision of the other blocks.
\begin{enumerate}
\item[(F)] Squares of refinements on opposite sides of a fixed cut
satisfy Beck--Chevalley in both directions.
\item[(T)] In a block of length \(s+1\), the twist
\(T_{s,1}:X_{\{s\}}\to X_{\{1\}}\) is an equivalence. For \(s>1\) it
is the defect of \(Z(1,s)\). For \(s=1\) it is the fiber of the counit
of the only nonidentity refinement.
\item[(D)] For \(s=a+b\), \(a\ge1,\ b>1\), the square
\(\BC(Z(a+1,s;a))\) is bicartesian. For \(s\ge3\) the square
\(\BC(Z(1,s-1;s))\) is bicartesian as well.
\item[(R)] On three strands we require the two squares of \cite[\S2.3,
(A2.5)--(A2.6)]{DW} to be bicartesian. The first is \(\BC(Z)\) for the
coordinate map \((o,i,z)\mapsto(z,o\lor i)\), and the second is its
reflection \((o,i,z)\mapsto(o\lor i,z)\).
\end{enumerate}
These conditions are vacuous in length one.
\end{defn}

\begin{prop}\label{inputs}
In \cite[Definition~3.17]{DW} require the defect to vanish
for every pair in the stated range. Use the composition
square of \cite[Definition~3.14(2)]{DW} and impose the rank-two
axioms of \cite[Definition~2.6]{DW} on every three-strand
block. With these conventions every schober is admissible.
\end{prop}
\begin{proof}
To isolate a proper block, retain all prescribed cuts on either
side and treat the block itself as a single part. The resulting
composition is proper, so recursiveness gives a schober on the
active part. For the whole input we use the given schober.
Adjunctability supplies the required adjoints. They are exact
because they preserve finite limits between stable categories.
For (F), take the compositions on each side of the separator
before and after the prescribed refinements. These give the
two ordered pairs in the far-commutativity axiom, which tests
the square and its transpose even for composite refinements.

For \(s=1\), (T) is the elementary twist axiom. For \(s>1\)
the varying cuts in (T) are \(1,s\), as one sees from the
four compositions \((s+1),(s,1),(1,s),(1,s-1,1)\). The
binary string \(o\,0^{s-2}i\) has \(s-2\) interior zeroes.
The choices \((o,i)=(0,1),(1,0)\) give the source and target
of \(T_{s,1}\), respectively. For \(s=2\) the two bits are
adjacent. This count resolves the discrepancy in the
length of the printed string, cf.\ \cite[Remark~2.6]{vdK}.

To prove the first part of (D), start with \(Q((b,1),(1,b))\), prepend
a free coordinate, and then prepend \(a-1\) zeroes, as in
\cite[Definition~3.14(4)--(5)]{DW}. The resulting cube \(Q((s,1),(a+1,b))\)
has the required positions and \(s\ne b\). For the second part use
\begin{equation}\label{distinct}
 Q((s-1,2),(1,s))=Q((s-1,1),(1,s-1))\times\{0,1\}.
\end{equation}
Here \(s-1>1\) and \(s-1\ne s\). Write \(0^d\) for
a string of \(d\) zeroes and \(o,i,z\) for the output,
input, and auxiliary bits, respectively. The two
computations locate the varying cuts as follows.
\[
\begin{array}{c|c|c}
  \text{pair of compositions}&\text{string of cuts}&
            \text{positions of }(o,i,z)\\ \hline
 ((s,1),(a+1,b)) & 0^{a-1}z\,o\,0^{b-2}i &(a+1,s,a)\\
 ((s-1,2),(1,s)) & o\,0^{s-3}i\,z &(1,s-1,s).
\end{array}
\]
In the first row the initial pair has sizes \(b>1\) and \(1\).
Rule (4) adds the free bit \(z\), increasing the first part of
the input to \(b+1\) and that of the output to \(2\). We then
apply rule (5) successively for \(m=1,\ldots,a-1\), an empty
list when \(a=1\). In the second row rule (4) appends the free
bit to a pair of sizes \(s-1>1\) and \(1\). Thus both rows start
in the strict range of the recursion. The inequalities required
for vanishing are \(s\ne b\) and \(s-1\ne s\), respectively.
Since the total fiber vanishes, the map to the pullback of
the other three entries is an equivalence. This proves (D).

For (R), label the corners of the three-strand square \(A,B,C,D\)
as above, with \(B=X_{21}\) and \(C=X_{12}\) in composition
notation. Substitute \((z,o\lor i)\) into \eqref{bcpaths}. The
paths indexed by \(00,10\) pass through \(A,B\), respectively,
and those indexed by \(01,11\) are \(B\to D\leftarrow C\to
D\leftarrow B\) and \(B\to D\leftarrow B\). We obtain the square
\[
\begin{tikzcd}[row sep=large,column sep=huge]
 II^R\ar[r]\ar[d,"\varepsilon_I"']&
 F^RGG^RF\ar[d,"F^R\varepsilon_G F"]\\
 \id_B\ar[r,"\eta_F"']&F^RF .
\end{tikzcd}
\]
The top arrow inserts the unit for \(J\) to give
\(IJ^RJI^R\) and then applies the two mates
\(IJ^R\to F^RG\) and \(JI^R\to G^RF\). To see this
factorization, pad the paths with identity steps
and compare successive rows from top to bottom.
\[
\begin{array}{ccccccccccccc}
 B&\to&B&\leftarrow&A&\to&A&\leftarrow&A&\to&B&\leftarrow&B\\
 B&\to&B&\leftarrow&A&\to&C&\leftarrow&A&\to&B&\leftarrow&B\\
 B&\to&D&\leftarrow&C&\to&C&\leftarrow&C&\to&D&\leftarrow&B
\end{array}
\]
The first comparison changes only the middle peak. The
second fixes that peak and applies one mate on each side.
By Lemma~\ref{ladder} their composite is the direct
ladder. The calculation following Lemma~\ref{ladder}
identifies the homotopy in the square with the relative
mate of \cite[Construction~3.7]{DW}. This gives (A2.5)
by \cite[Example~3.11]{DW}. Interchanging \(B,C\) and
the two cuts gives (A2.6). We use the rank-two axioms
directly even when the active block is the whole input.
\end{proof}

\begin{rem}\label{coincident}
For \(s\ge2\) the natural coordinate formula for \(Q((s,1),(s,1))\)
is \(0^{s-2}z(o\lor i)\). The strict inequalities in
\cite[Definition~3.14(4)]{DW} prevent us from starting the
extension at the pair \((1,1)\). Taking \(a=c=m=1\) in
\cite[Example~3.15]{DW} nevertheless gives \(Q(12,12)=Q(11,11)\times\{0,1\}\).
Since the last coordinate is free, the coordinate map is \((o\lor
i,z)\). This is the second square of (R) on \(X_{12}\).
Reflecting the cut positions gives \((z,o\lor i)\), the first
square on \(X_{21}\). Here the subscripts denote compositions.
The four-strand cases appear in \cite[Example~3.18]{DW}.

For \(s\ge3\) we need not decide how to interpret this
extension. We use \eqref{distinct} only to compare the
results of taking two fibers. The next example distinguishes
this test from the condition at coincident cuts.

On four strands, where \(s=3\), condition (D) concerns the cubes
\(Q((3,1),(2,2))\) and \(Q((2,2),(1,3))\). Their cut lists, in the order
(output, input, auxiliary), are \((2,3,1)\) and \((1,2,3)\). The first
part of the input and the last part of the output have sizes \(3,2\)
in the first case and \(2,3\) in the second. Item~5 of \cite[Example~3.18]{DW}
lists the two self-pairs for \(13\) and \(31\). We use the vanishing
axiom for \emph{all} pairs for which the first input part differs
from the last output part, as required by \cite[Definition~3.17]{DW}.
The verification in \cite[Proposition~5.17]{DW} uses the same
quantifier for the Soergel example, but applies only to those diagrams.

\end{rem}

\begin{example}[Two different tests on four strands]\label{fourstrandtests}
The list in \cite[Example~3.18]{DW} alone does
not imply (D). Conversely, Definition~\ref{admissible}
allows a nonzero defect at a self-pair. In
both examples the open category is nonzero.

Let \(\cC=\Perf(k)\) for a field \(k\). Denote the three single-cut
vertices by \(Y_h=X_{\{h\}}\), in the order of the compositions
\(13,22,31\). Set \(X_\emp=\cC^2\), take all two-cut vertices
to be zero, and set \(X_{\{1,2,3\}}=\cC\). For the arrows
\(D_h\) out of \(X_\emp\) we make the following two choices.
\[
\begin{array}{c|ccc|ccc}
 &Y_1&Y_2&Y_3&D_1&D_2&D_3\\ \hline
 \text{first diagram}&\cC&\cC&\cC&P&S&P\\
 \text{second diagram}&\cC&0&\cC&P&0&S
\end{array}
\qquad
\begin{array}{ll}
 P(x,y)=x, &P^R(x)=(x,0),\\
 S(x,y)=x\oplus y, &S^R(x)=(x,x).
\end{array}
\]
All other nonidentity maps are zero. To specify the coherences,
take the direct sum of the diagram supported on the first
two levels and the one supported at the open vertex.

In both diagrams the two three-strand faces and the
separated two-pair face fix the cuts \(1,3,2\), respectively.
Each square has corners \(Y_h,0,0,\cC\), with zero categories
at the two incomparable vertices. The elementary twists
into the open vertex are \(\Omega\). On the three-strand
faces the crossing defects are equivalences between zero
categories. The two far mates and the squares of (R)
are trivial on the respective faces. Every elementary
refinement with target zero also has invertible twist.

For the full diagram, first consider the self-pair for
\(22\). Its three cut bits are \((z,o\lor i,z)\) by
\cite[Definition~3.14(1),(3)]{DW}. The two self-pairs in
\cite[Example~3.18(5)]{DW} have cut bits \((o\lor i,z,0)\)
and \((0,z,o\lor i)\). In all three squares the right column
vanishes. For \(22\) even the arrow from \(Y_2\) to the open
vertex factors through zero. In the two distinct-cut tests
the right column and the lower left entry also factor through
zero. This leaves the following left columns and total
fibers, with the input and output labeled by compositions.
\[
\begin{array}{c|c|c}
 \text{input, output}&\text{left column}&\text{total fiber}\\ \hline
 (13,13),(22,22),(31,31)&D_hD_h^R\to\id_{Y_h}
       &\fib(\varepsilon_{D_h})\quad(h=1,2,3)\\
 (31,22)&D_2D_3^R\to0&D_2D_3^R\\
 (22,13)&D_1D_2^R\to0&D_1D_2^R
\end{array}
\]
The ordinary mates for the extreme twists
\(T_{13},T_{31}\) both have target zero, so their
respective fibers are \(D_3D_1^R,D_1D_3^R\).

In the first diagram both extreme twists are
\(\fib(PP^R\to0)\simeq\id_\cC\). At \(x\) the left column for \(T_{22}\) is
the fold \(x\oplus x\to x\). Its fiber is \(x\) via the natural
map \((1,-1):x\to x\oplus x\). The self-pair squares for
\(13,31\) both have zero right columns and left columns
\(PP^R\xto{\sim}\id\). This verifies all five items of
\cite[Example~3.18]{DW}. Only the upper left entry survives in each
of the two squares in (D). Their total fibers are, respectively,
\[
  SP^R\simeq\id_\cC,\qquad PS^R\simeq\id_\cC .
\]
Both vanishing tests therefore fail. The elementary generators
still act on the open vertex by \(\Omega\), so the exponent
sum \(\Br_4\to\mathbb Z\) gives an action in this example.

In the second diagram each test in (D) has a zero endpoint.
The extreme twists \(PS^R\) and \(SP^R\) are both equivalences,
so the diagram is admissible. In the self-pair square for
\(31\) the left column is the fold \(SS^R\to\id\) and the right
column vanishes. The total fiber is therefore \(\id_\cC\).
For a higher-rank example, see Example~\ref{strictlyweaker}.
\end{example}

\subsection{Ladders}
A path in a poset is a zigzag of fixed shape, possibly with identity
steps. A ladder is a pointwise inequality between paths. We evaluate
each forward step by the diagram arrow and each backward step by its
right adjoint. Evaluating a ladder can involve pasting several mates,
some of them noninvertible. Even with fixed endpoints, the resulting
comparison can be a counit.

When the endpoints vary, each change of endpoints gives a square.
Keeping these squares as lax naturality cells, together with the
pasting homotopies, lets us take the fiber of the whole family.
We test the resulting cells for invertibility in Section~\ref{transport}.

\paragraph{The category of squares.} For a poset \(P\), we
use the lax functor two-category \(\Lax(P,\cM)\) of
\cite[Definitions~6.4 and~6.6]{Ruit}. Its objects are functors,
and a transformation \(D:A\to B\) has cells of the form
\[
 B(e)D_x\ra D_y A(e) \qquad (e:x\to y).
\]
A transformation is strong if all these cells are
equivalences. Write \(\cL_P(A,B)=\Hom_{\Lax(P,\cM)}(A,B)\).
To take fibers of modifications we need a
model for this entire \(\infty\)-category.

Write \(S_\bullet=\operatorname{Sq}(\cM)\) for the double
\(\infty\)-category of squares, viewed as a simplicial object in
\(\infty\)-categories in the horizontal direction. Here \(S_0\) is
the underlying \(\infty\)-category of \(\cM\), and \(S_1\) has
horizontal arrows as objects and squares as morphisms. The endpoint
functors \(S_1\to S_0^2\) give a natural pullback description
\begin{equation}\label{laxpull}
 \cL_P(A,B)\simeq
 \Fun(P,S_1)\times_{\Fun(P,S_0^2)}\{(A,B)\}.
\end{equation}
Indeed, for an ordinary indexing category the vertical cotensor is
\(h\mapsto\Fun(P,S_h)\) by \cite[Remark~3.51]{Ruit}. Passing to the
horizontal fragment fixes the vertical boundaries at the specified
objects by \cite[Remark~3.17]{Ruit}. This gives \eqref{laxpull} in
every simplicial degree of the Hom. In particular, a string of \(n\)
modifications corresponds to a diagram on \(P\times\langle n\rangle\)
in \(S_1\) whose two endpoint diagrams are pulled back from \(P\).

The fiber of \(S_1\to S_0^2\) at \((x,y)\) is
\(\Hom_{\cM}(x,y)\) by \cite[Proposition~3.58]{Ruit}. For constant
endpoints \eqref{laxpull} therefore gives
\[
 \cL_P(\mathrm{const}_x,\mathrm{const}_y)
 \simeq \Fun(P,\Hom_{\cM}(x,y)).
\]
More generally, for \(\pi:P\times J\to P\) the exponential law and
preservation of pullbacks by \(\Fun(J,-)\) give
\begin{equation}\label{fixedparam}
 \cL_{P\times J}(\pi^*A,\pi^*B)
 \simeq\Fun(J,\cL_P(A,B)).
\end{equation}
Both identifications respect horizontal composition. In
horizontal degree \(h\), the Segal map of \(S_\bullet\) describes
strings of \(h\) arrows together with their composites on all
subintervals. Applying \(\Fun(P\times J,-)\) and fixing the
\(h+1\) endpoint diagrams gives the same comparison as applying
\(\Fun(J,-)\) to the corresponding strings over \(P\).

\begin{lem}\label{ladder}
Let \(X:U\to\cM\) be a diagram on a poset, and suppose that
every diagram arrow admits a right adjoint. For fixed endpoints
\(a,b\), evaluation defines a functor from the poset of paths
of the given shape to \(\Hom_{\cM}(X_a,X_b)\). When the
endpoints vary, a ladder from \(C\) to \(C'\) gives a cell
\[
 X(b\to b')C\ra C'X(a\to a')
\]
coherently under composition. These assignments respect subdivision
of a forward step, composition of consecutive backward steps and
locally exact changes of the ambient category.
\end{lem}
\begin{proof}
\emph{The simultaneous diagram.} Let \(D\) be the category freely
generated by the oriented line of the path shape, with vertices
numbered \(0,\ldots,n\) in order of travel. For \(P=\Fun(D,U)\)
or any of its subposets, evaluation gives a single diagram
\[
 P\times D\longrightarrow U\longrightarrow\cM .
\]
Currying in the cartesian internal Hom gives diagrams \(A_i\) on
\(P\) and a strong transformation for each oriented step. Indeed,
\cite[Proposition~6.5]{Ruit} identifies the vertical fragment of the
cotensor with the cartesian functor two-category and the horizontal
companions with the strong transformations. For a forward step write
\(d_i:A_{i-1}\to A_i\) for this transformation. For a backward step
we have a transformation \(l_i:A_i\to A_{i-1}\). Since it is strong
and pointwise a left adjoint, it has a right adjoint \(d_i=l_i^R\)
in \(\Lax(P,\cM)\) by \cite[Theorem~6.7 and Corollary~6.9]{Ruit}.

Thus one adjunction covers all of \(P\). If a square for \(l_i\) is
\(f'u\simeq vf\), the corresponding cell of \(d_i\) is
\[
 u f^R\xto{\eta_{f'}} (f')^R f'u f^R
       \simeq(f')^R v f f^R\xto{(f')^R v\varepsilon_f}(f')^R v .
\]
The unit and counit are modifications. Under \(f'\dashv(f')^R\)
the cell corresponds to the given square whiskered by
\(f^R\) and then composed with \(v\varepsilon_f\).

\smallskip\noindent\emph{Pasting.}
Compose the string \(d_1,\ldots,d_n\) in \(\Lax(P,\cM)\).
For two consecutive steps the cell on \(e:x\to y\) is
\[
 A_2(e)d_{2,x}d_{1,x}\longrightarrow
 d_{2,y}A_1(e)d_{1,x}\longrightarrow
 d_{2,y}d_{1,y}A_0(e).
\]
In \eqref{laxpull} this is the long horizontal edge of a diagram
\(P\to S_2\). In general, restriction along the spine gives an equivalence
\[
 \Fun(P,S_n)\simeq
 \Fun(P,S_1)\times_{\Fun(P,S_0)}\cdots
       \times_{\Fun(P,S_0)}\Fun(P,S_1).
\]
Passing to cores, we obtain a contractible homotopy fiber at the
specified string. A lift restricts to composites and composition
simplices on every subinterval. Evaluating its long edge on
chains in \(P\) retains the pasting homotopies. The constant-endpoint
formula gives the asserted functor for fixed endpoints.

\smallskip\noindent\emph{Change of parameters and of shape.}
Restriction along \(P'\to P\) preserves the adjunction of
\(l_i\). For a fixed left adjoint the space of right
adjoint data, including the counit, is contractible by
\cite[Example~4.5, Corollary~4.16 and Remark~4.19]{Ruit}
applied to the squares of the lax functor two-category.
For a diagram of restrictions, take limits of this
equivalence over the left adjoints and of the preceding
spine equivalence, both applied objectwise. The argument also
applies to postcomposition with a locally exact functor.

For a subdivided forward step, the evaluation diagram supplies the composition
simplex. For two successive backward steps we compose the adjoints in reverse
order and use the composite counit. The same contractible space of adjunction
data compares this composite with the right adjoint of the composite step.
In a nested subdivision the counits paste by composition in the lax functor
two-category. Shortening the string therefore selects a face of the same
composition diagram. Repeated identities use the identity adjunction.
The argument also covers simultaneous changes on disjoint subintervals.
\end{proof}

A unit and a counit along a repeated step give the
triangular comparison and its homotopy. Two factorizations
of a pointwise inequality give homotopic comparisons
because their composition simplices share a long
edge. Neither argument requires invertible mates.

\paragraph{The homotopy in the Beck--Chevalley square.}
To compare our construction with \cite[Constructions~3.2,
3.5 and~3.7]{DW} in \(\St\), start with three formal
directions \(o,i,z\) and denote union by juxtaposition.
For each path \(i\to h\leftarrow l\to k\leftarrow o\),
list the three intermediate vertices in order of
travel. The columns are indexed by \(e=\emp,\{z\}\).
\begin{equation}\label{paddedbc}
\begin{array}{c|ccc}
 &h&l&k\\ \hline
 \text{upper}&ie&e&oe\\
 \text{lower}&ioe&oe&oe .
\end{array}
\end{equation}
These four paths form a square in the path poset.
To describe its homotopy as a modification, regard
the corners \(A,B,C,D\) of the refinement square as
diagrams on the \(z\)-edge, with input \(B\) and
output \(C\). In the lax functor two-category form
\[
 \beta:JI^R\xrightarrow{\eta_G}G^RGJI^R
       \simeq G^RFII^R\xrightarrow{G^RF\varepsilon_I}G^RF .
\]
To identify the modification in \eqref{paddedbc}, omit
the two exterior steps. The rows of intermediate vertices
are then diagrams on the \(z\)-edge, with vertical map
\[
\begin{tikzcd}[column sep=large,row sep=small]
 B\ar[d,"F"'] & A\ar[l,"I"']\ar[r,"J"]\ar[d,"J"] & C\ar[d,equal]\\
 D & C\ar[l,"G"]\ar[r,equal] & C .
\end{tikzcd}
\]
The only backward step in the two rows changes from \(I\) to \(G\). Taking
the mate of the left square over the entire \(z\)-edge gives the cell
\(\beta\). The two exterior steps fix the input and output at \(z=0\).

Write \(b:B_0\to B_1\) and \(c:C_0\to C_1\) for the two \(z\)-arrows. The
modification compares the two cells over \(z\), with vertical sides
\(c\beta_0\) and \(\beta_1 b\). Transposing this modification under
\(c\dashv c^R\) gives a square whose vertical sides are \(\beta_0\) and
\(c^R\beta_1 b\). On the paths, this transposition adds the first forward
step and the last backward step in the second column of \eqref{bcpaths}.

Under unstraightening over the \(z\)-edge, a lax cell \(cD_0\to
D_1b\) describes the action of the corresponding functor on the
coCartesian edge over \(z\). Every arrow over \(z\) factors through
this coCartesian lift followed by an arrow in the target fiber. Adding
an arrow parameter gives the corresponding square for a modification.
The counit of the right adjoint over the base is the fiberwise
counit, so its cell is the one computed in Lemma~\ref{ladder}. Thus
the modification above is the relative mate of Construction~3.7.

Left Kan extension of an input from the initial vertex gives its
constant arrow. Inflation takes the coCartesian lift along \(b\),
and deflation takes the transpose along \(c\) using a cartesian
lift. Together these operations give the displayed square with
its commutation homotopy. Since we use the same adjunctions
over the whole edge, the construction also applies after
pullback along a map that identifies some vertices of the cube.

\subsection{Finite limits with moving endpoints}\label{moving}

In Section~\ref{transport} the set of available deletion coordinates
can shrink along an arrow of the parameter poset. We work on a
single cube by assigning zero to each unavailable entry.
The orientation of the lax cells permits this extension because
the comparison along an arrow from an allowed node to a forbidden
one has target zero.

\begin{lem}\label{laxlimits}
The two-category \(\Lax(P,\cM)\) is locally stable. Finite limits and
colimits in \(\cL_P(A,B)\) are computed at the nodes of \(P\), and
restriction in \(P\) preserves them. For a downward closed full subposet
\(j:P_0\hookrightarrow P\), restriction to \(P_0\) has a fully faithful
right adjoint on these Homs, given by extension by zero.
\end{lem}
\begin{proof}
\emph{One edge, including modifications.}
Take \(P=\langle1\rangle\). Write \(a:A_0\to A_1\), \(b:B_0\to B_1\)
for the endpoint arrows and put \(\cH_{ij}=\Hom_{\cM}(A_i,B_j)\).
There is a pullback of \(\infty\)-categories
\begin{equation}\label{edgecomma}
 \cL_{\langle1\rangle}(A,B)
 \simeq
 (\cH_{00}\times\cH_{11})\times_{\cH_{01}\times\cH_{01}}
                      \Fun(\langle1\rangle,\cH_{01}),
\end{equation}
with maps \((d_0,d_1)\mapsto(bd_0,d_1a)\) and evaluation at the two
ends of an arrow.

In the double category of squares, each vertical arrow \(f\)
has \(f\) itself as its horizontal companion. Write
\(u_f,c_f\) for the companion squares on the left and right,
respectively \cite[Definition~4.1 and Example~4.5]{Ruit}.
\[
 \begin{tikzcd}[row sep=small,column sep=large]
 x\ar[r,equal]\ar[d,equal]&x\ar[d,"f"]&
 x\ar[r,"f"]\ar[d,"f"']&y\ar[d,equal]\\
 x\ar[r,"f"']&y&y\ar[r,equal]&y
 \end{tikzcd}
\]
Paste \(u_a\) on the left of the square with top \(d_0\), bottom \(d_1\),
and sides \(a,b\), and paste \(c_b\) on the right. The resulting square has
identity vertical sides and thus defines an arrow \(bd_0\to d_1a\) in
\(\cH_{01}\). Conversely, above such an arrow paste the horizontal composite
of the identity on \(d_0\) with \(u_b\). Below it paste \(c_a\) followed
horizontally by the identity on \(d_1\). This recovers the original four sides.

To check cancellation with all four boundaries fixed, write
\(\Sigma\) for the original square and \(1^v_d\) for the
vertical identity on the horizontal arrow \(d\). Passing
to the arrow in \(\cH_{01}\) and back gives the grid on
the left, where \(\Box\) denotes a blank identity square.
\[
\begin{array}{c|c|c}
 \Box&1^v_{d_0}&u_b\\ \hline
 u_a&\Sigma&c_b\\ \hline
 c_a&1^v_{d_1}&\Box
\end{array}
\qquad\longrightarrow\qquad
\begin{array}{c|c|c}
 1^h_a&\Sigma&1^h_b
\end{array}
\qquad\longrightarrow\qquad \Sigma .
\]
Pasting down the outer columns gives the horizontal
identities \(1^h_a,1^h_b\) by the companion identities.
For the reverse composite, start with an arrow \(\theta:bd_0\to
d_1a\) with identity sides. In the top row the added
right square \(c_b\) pastes with \(u_b\). In the bottom
row \(u_a\) pastes with \(c_a\). These rows reduce to
\(1^v_{bd_0}\) and \(1^v_{d_1a}\), leaving \(\theta\).
Both calculations use interchange, which holds because
horizontal composition is a functor of vertical categories.

To track modifications, let \(K\) be a parameter
category. A \(K\)-diagram on the left of \eqref{edgecomma}
is a diagram \(K\times\langle1\rangle\to S_1\) whose
sides are the pullbacks of \(a,b\), as one sees by
applying \(\Fun(K,-)\) to \eqref{laxpull}. The
simplicial object \(h\mapsto\Fun(K,S_h)\) again
satisfies the Segal condition because \(\Fun(K,-)\)
preserves limits. In this object use the constant
companion squares for \(a,b\). The horizontal
pasting has identity sides over all of \(K\), giving
\[
 d_j:K\to\cH_{jj}\quad (j=0,1),\qquad
 \theta:K\times\langle1\rangle\to\cH_{01},\qquad
 \theta|_0\simeq bd_0,\quad\theta|_1\simeq d_1a .
\]
These are precisely the data of a \(K\)-diagram in the pullback.
For example, over an arrow of \(K\) with components
\(\lambda_j:d_j\to d'_j\) we retain the square
\[
\begin{tikzcd}[row sep=large,column sep=large]
 bd_0\ar[r,"\theta"]\ar[d,"b\lambda_0"']&
 d_1a\ar[d,"\lambda_1a"]\\
 bd'_0\ar[r,"\theta'"']&d'_1a .
\end{tikzcd}
\]
Both pastings and the cancellation grid apply in this
simplicial object even when the \(d_j\) vary. Indeed,
horizontal pasting inverts a Segal equivalence and
then takes the long edge. Applying \(\Fun(K,-)\) to
this equivalence and to the companion identities
makes the cancellations compatible with restriction
in \(K\). Taking cores for all \(K=\langle n\rangle\)
gives inverse maps of complete Segal nerves, proving
\eqref{edgecomma} for the full morphism category.

\smallskip\noindent\emph{Chains.}
For a chain \(\xi=(x_0\to\cdots\to x_k)\), allowing repetitions, put
\(\cL_\xi=\cL_{\langle k\rangle}(A\xi,B\xi)\). By \eqref{laxpull} and
the spine equivalences for diagrams in \(S_1\) and \(S_0^2\), we obtain
this category by taking the iterated pullback of \eqref{edgecomma}
for consecutive edges over the Homs at shared nodes. Testing with an
arbitrary family of strings gives the same spine equivalence in
functor categories. For \(k=0\) we obtain the Hom at the single node.

In the Gray cylinder the crossing moves in order from
\(x_0\) through \(x_k\) \cite[Construction~3.56 and
Remarks~6.2--6.3]{Ruit}. In \(\Hom_{\cM}(A(x_0),B(x_k))\)
the successive vertices of the corresponding list are
\[
 B(x_j\to x_k)D_{x_j} A(x_0\to x_j),\qquad 0\le j\le k .
\]
The edges are the cells in \eqref{edgecomma} whiskered to these
endpoints. For \(n\) modifications, the spine equivalence gives
a \(\langle k\rangle\times\langle n\rangle\)-diagram. Skipping
an interior vertex pastes adjacent squares. Changing an endpoint
compares the shorter list after whiskering by the omitted
exterior arrows. Both rules follow from composition in \(S_1\)
and the companion identities at shared sides. The chain model
retains the lists on \emph{all} subintervals, so we need no
faithfulness assumption on whiskering into the longest Hom.

Let \(\mathcal I(P)\) be the category of chains and monotone maps of
chains over \(P\), with the empty chain allowed and
\(\cL_{\mathrm{empty}}=*\). Then
\begin{equation}\label{chainlimit}
 \cL_P(A,B)\simeq\lim_{\xi\in\mathcal I(P)^{\op}}\cL_\xi .
\end{equation}
Indeed, \(P\) is the colimit of its simplices in
\(\infty\)-categories. The nerve of a poset, viewed as a
discrete simplicial space, is already a complete Segal
space. The formula follows by expressing a presheaf as a
colimit of representables and applying the localization
to complete Segal spaces. The empty chain contributes
the initial category. Apply \eqref{laxpull} and use that
\(\Fun(-,S_i)\) takes colimits to limits. The chosen pair
of endpoints restricts to a cone of pairs on the chains,
so taking the fiber at this pair commutes with the limit.
In particular, the transition for an inner face restricts
diagrams in \(S_1\). These restrictions supply the
coherence for nested faces without requiring a choice
of composition law on triples in \eqref{edgecomma}.

\smallskip\noindent\emph{Finite operations.}
All categories on the right of \eqref{edgecomma} are stable, and
the two functors to the common base are exact. We compute finite
limits and colimits in the factors of the pullback and, in the
arrow category, at the two endpoints. Thus we can test limit and
colimit cones at the nodes. The iterated pullbacks give the same
criterion for each \(\cL_\xi\). Restriction along any chain map
preserves this criterion, even when it composes several edges.

To obtain finite limits in \eqref{chainlimit}, use the equivalence
on each chain from limit cones to diagrams of the given finite
shape. Restriction preserves limit cones, so taking the limit
of these equivalences gives cones on compatible families. The
same argument applies to colimits. Stability follows by testing
zero objects and bicartesian squares at each node, and separate
exactness follows from that of composition in \(\cM\).

\smallskip\noindent\emph{Extension by zero.}
In each \(\cL_\xi\) consider the full subcategory of transformations
that vanish outside \(P_0\). The part \(\xi_0\) of \(\xi\) lying in
\(P_0\) is an initial segment. Restriction identifies this subcategory
with \(\cL_{\xi_0}\). Indeed, appending a vertex outside \(P_0\) forces
its value to be zero, and the new cell has target \(0a\simeq0\). The
space of choices is contractible. For a map from a test transformation
into the extension, the new component and its compatibility with
the new cell are likewise determined up to contractible choice. In
\eqref{edgecomma} this follows from the mapping-space identity
\[
 \Map_{\Fun(\langle1\rangle,\cH_{01})}(u\to v,w\to0)
 \simeq\Map_{\cH_{01}}(u,w).
\]
It follows by induction that mapping into the extension is computed
on the initial segment, including when that segment is empty.

Taking the initial segment is right adjoint to \(\mathcal
I(P_0)\hookrightarrow\mathcal I(P)\) since every map from
a chain in \(P_0\) factors uniquely through that segment.
On opposite categories this functor is initial for limits.
Restriction to initial segments is natural in all chain
maps, even those that skip the last allowed vertex. Write
\(t(\xi)=\xi_0\). Restriction identifies the diagram of full
subcategories of zero extensions with the pullback along
\(t^{\op}\) of the chain diagram for \(P_0\). Its limit is
therefore \(\cL_{P_0}(A|_{P_0},B|_{P_0})\). The same
initiality argument applies to the diagram of mapping spaces
from a test object to an extension. Applying \eqref{chainlimit}
first to the full subcategories and then to these mapping
spaces gives the extension and proves the adjunction.

In a whiskered list the extension postcomposes the allowed part to the last output
and appends terminal zeroes. Pullback along any map of posets therefore preserves
the extension and its counit when we replace \(P_0\) by its inverse image.
\end{proof}

\paragraph{The strong subcategory.}\label{strongcompanion}
The comparison with the cartesian internal Hom
\(\Fun_{\rm str}(\mathcal A,\cM)\) applies to any
source two-category \(\mathcal A\), even one with
noninvertible two-cells. It comes from the double functor
\[
 \operatorname{Sq}\big(\Fun_{\rm str}(\mathcal A,\cM)\big)
 \longrightarrow [\mathcal A,\operatorname{Sq}(\cM)] .
\]
To construct it, take the product of the source with the
vertical inclusion \(\mathcal A_v\). Use the natural map
\(\mathcal A_v\to\operatorname{Sq}(\mathcal A)\) and the fact
that squares preserve products. Then apply squares to the
cartesian evaluation map and curry in the vertical variable. On
vertical fragments the resulting functor is the identity under
the equivalences of \cite[Propositions~3.50, 3.58 and 6.5]{Ruit},
since its adjoint is evaluation. On horizontal fragments it
therefore sends each strong transformation to the companion of
the corresponding vertical arrow. By \cite[Theorem~4.13,
Corollary~4.15 and Proposition~6.5]{Ruit} its essential image
consists of all lax transformations whose cells are invertible.

To prove full faithfulness on each Hom, fix two vertical arrows
\(u,v\) with the same endpoints and their companions \(\widehat
u,\widehat v\). By convention, the space of modifications
\(u\to v\) in the vertical fragment consists of squares with
identity horizontal boundaries, \(u\) on the right and \(v\)
on the left \cite[Definition~3.18]{Ruit}. Paste the companion
unit for \(v\) on the left and the companion counit for \(u\)
on the right. Cancellation as in \eqref{edgecomma} identifies
this space with the space of modifications \(\widehat
u\to\widehat v\) in the horizontal fragment. The displayed
double functor preserves companion squares and their pastings,
so it commutes with this identification. Full faithfulness
on vertical fragments therefore implies full faithfulness
on horizontal fragments. In particular, units and counits
between strong transformations in the lax category lift to
the cartesian internal Hom together with their identities.

For \(\mathcal A=P\) we obtain a full subcategory in each
\(\cL_P(A,B)\) closed under finite limits and colimits,
since both preserve objectwise equivalences of cells.

\paragraph{Evaluation at a varying parameter.}\label{diagonaleval}
We use parameterized evaluation when the
exterior blocks of a path vary. Let \(P',P,R\)
be posets, \((p,e):P'\to P\times R\) a map,
and \(T:\cM\to\Fun_{\rm str}(R,\cM')\) a
locally exact two-functor. The following
composite is a locally exact two-functor.
\[
\begin{aligned}
 \Lax(P,\cM)
 &\longrightarrow
 \Lax(P',\Fun_{\rm str}(R,\cM'))\times\Lax(P',R)\\
 &\longrightarrow \Lax(P',\cM').
\end{aligned}
\]
The first arrow is \((T_*p^*(-),e)\), with the identity
transformation on the fixed diagram \(e\). For the second,
use preservation of products by squares, cotensors, and
horizontal fragments, then apply cartesian evaluation.
All three constructions preserve products by their
descriptions as right adjoints in \cite[\S\S3,6]{Ruit}. We
claim exactness only for the composite. At \(x\in P'\) it
evaluates \(T(-)\) at \(e(x)\) after restriction to
\(p(x)\), so Lemma~\ref{laxlimits} proves exactness on Homs.

On \(x\to y\) we paste the cell for \(p(x)\to p(y)\) with
the strong comparison for \(e(x)\to e(y)\). Hence the
composite preserves strong transformations. As a two-functor
it also preserves adjunctions and their mate diagrams. By
the characterization in Lemma~\ref{laxlimits} it carries
an extension by zero to the extension over the inverse
image of the allowed region. For deletion parameters \(J\),
use \(p\times\id_J\) and pull \(e\) back from \(P'\). Under
\eqref{fixedparam} the functor then acts entrywise on
\(J\)-diagrams and commutes with total fibers of finite
cubes. These statements also hold along chains of restrictions,
since cartesian currying identifies repeated evaluation
with evaluation on the product of the parameter posets.

\begin{lem}\label{retractpull}
Suppose \(r:V\to W\) has a section \(s\) with \(rs=\id_W\), and there
is a transformation \(sr\to\id_V\) over \(\id_W\). For diagrams
\(A,B:W\to\cM\) the pullback
\[
 r^*:\cL_W(A,B)\ra\cL_V(r^*A,r^*B)
\]
is fully faithful. Its essential image consists of the objects whose
diagrams in \(S_1\) carry the components of this transformation to
equivalences.
\end{lem}
\begin{proof}
In \eqref{laxpull}, restriction along \(s\) is a left inverse to pullback.
The given transformation induces a natural transformation \(r^*s^*\to\id\)
over the fixed endpoint diagrams. On every object pulled back along
\(r\), its component is the identity. Naturality therefore shows that
restriction along \(s\) is also a right inverse on the mapping spaces
between such objects. The criterion for the essential image follows
because we can test equivalences pointwise in \(\Fun(V,S_1)\).
\end{proof}

\section{Graded semigroups and paths}\label{paths}

When a strand crosses two successive blocks, its position at the
break is prescribed. Merging the blocks turns the break into an
interior point where the path can vary freely. We model the path
on a line with a vertex at every integer, so a merger changes
only the cell labels.

\subsection{Words}
The two maps from \((1,1)\) to \((1)\) select different letters
and thus distinguish the two ends of a crossing. More generally,
a merger records the positions of all the intervals it uses.

The objects of \(\cW\) are finite words of positive integers,
including the empty word. A map \(\aaW\to\bbW\) selects a
contiguous subword and partitions it into nonempty contiguous
intervals of the prescribed output weights, recording their
positions. Equivalently, it is a strictly increasing injection
from the boundaries of \(\bbW\) to those of \(\aaW\) that preserves
distances measured in cumulative weight. A map to the empty
word selects a single boundary. We compose maps by composing
the boundary inclusions. Write \(|\aaW|\) for the total weight.

A positive graded semigroup of spaces is a diagram \(B:\cW\to\cS\)
with \(B(\emp)\simeq *\) for which the projections give equivalences
\[
 B(a_1,\ldots,a_h)\xto{\sim}\prod_{i=1}^h B_{a_i},
 \qquad B_d=B((d)).
\]
Write \(\mu_{\aaW}\) for the full multiplication. We use the full
subcategory of such diagrams, with mapping spaces \(\Map_{\sg}\).
To truncate at weight \(n\), restrict to the full subcategory of words of
total weight at most \(n\). We may also specify a point \(u\in B_1\).

\subsection{A functorial model of the path construction}\label{pathmodel}
For \(B,u\) define \(p:PB\to B\) so that
\begin{equation}\label{PB}
 (PB)_r\simeq\{(x,\eta)\mid x\in B_r,\ 
 \eta:[0,r]\to B_{r+1},\ \eta(0)=xu,\ \eta(r)=ux\}.
\end{equation}
Endpoint equalities denote homotopy pullbacks. On
products the paths run successively from right to
left. To handle mergers in which a boundary
disappears, we keep track of the cells of the interval.

Place the word \(\aaW\) on the interval from \(0\) to \(r=|\aaW|\),
subdivided into integer vertices and open unit edges. Let \(T_r\)
be the incidence category with arrows from vertices to incident
edges. We traverse the interval from \(r\) to \(0\). Each cell
\(\tau\) determines a word \(w_\tau\) with one marked letter. At a
word boundary insert a marked \(1\). Inside a letter, including at
an interior integer vertex, increase its weight by one and mark it.
The unmarked words \(l_\tau,r_\tau\) on either side are subwords of
\(\aaW\). At a boundary we prescribe the value \(u\) for the mark.

Fix an ordinary value \(x\in B(\aaW)\). Over each cell we choose a point of
\(B(w_\tau)\) and identify its two side projections with the corresponding
projections of \(x\). At a word boundary we also identify the marked
projection with \(u\). Allowing \(x\) to vary gives the space
\begin{equation}\label{cellvalue}
 H(\aaW,\tau)=
 B(\aaW)\mathop{\times}_{B(l_\tau)\times B(r_\tau)\times U_\tau}
 B(w_\tau),
\end{equation}
where \(U_\tau=B_1\) at a word boundary and \(U_\tau=*\) elsewhere. At a
boundary the map from the ordinary factor to \(U_\tau\) is constant at
\(u\). We may omit projections to empty side words.

Each incidence \(v\to e\) induces a quotient \(w_v\to w_e\) that either
merges a singleton with the appropriate neighbor or acts by the identity.
Restricting the two side words gives the maps in \eqref{cellvalue}. For a
word map \(\aaW\to\bbW\), embed the shorter line as the selected interval.
At each cell of this interval the new marked word is a quotient of the old
one. Its unmarked sides come from restricting and grouping the old sides.
Every new word boundary was already a boundary of the original word. Thus
the maps on the three terms of the pullback are compatible even when a
merger absorbs a marked singleton.

To make the pullbacks functorial, consider an arrow of pairs
\((\aaW,\tau)\to(\bbW,\tau')\). It consists of a word map and
an incidence from \(\tau\) to the embedded \(\tau'\). Translate
the target by the weight of the discarded prefix so that
both words use the same spatial coordinates. Let \(C\) be
the set of source boundaries, including both ends, and
\(C'\subseteq C\) the set of target boundaries. Represent a
cell by its position \(p\), using the midpoint for an edge.
The marked boundaries and the map forgetting the extra unit are
\begin{equation}\label{markedboundaries}
 \widehat C_p=\{c\in C:c\le p\}\cup\{c+1:c\in C,\ c\ge p\},
 \qquad q_p:\widehat C_p\to C .
\end{equation}
The map \(q_p\) sends either representative of \(c\) to \(c\).
Both representatives occur at a boundary. An incidence changes
the position by at most half a unit, and any nonzero change starts
at an integer. Every target representative therefore occurs in
the source with the same image. The following square commutes.
\[
\begin{tikzcd}[column sep=large]
 \widehat C'_{p'}\ar[r,hook]\ar[d,"q_{p'}"']&
 \widehat C_p\ar[d,"q_p"]\\
 C'\ar[r,hook]& C .
\end{tikzcd}
\]
Reading the top inclusion as a word map in the reverse direction
gives the marked quotient. The vertical maps record positions
and may repeat a value. In particular, a separate singleton
has empty input. A target consisting of a single boundary has
two marked boundaries, so its marked word has just one letter.

On either side of the mark the top inclusion restricts to the
quotient of the corresponding side words. If a side disappears,
replace it by the terminal space. A singleton at a target
break must already occur in the source, in which case the
map on \(B_1\) is the identity. Otherwise the constraint on
the target mark is terminal. This defines the maps between
the three terms of \eqref{cellvalue}. For instance, projecting
to the surviving left side selects the same boundary injection
before and after the marked quotient. On a flag the same
argument applies to the nested subsets in each row of the
square. Applying \(B\) to the composable maps, with the
fixed point \(u\) on the surviving singletons, gives a diagram
of cospans whose limit in the cospan variable is \(H\).

To describe natural transformations into \(PB\), we use the projection
\(\pi:\cB_{\cW}\to\cW\) from the category of pairs to words. The embedding
for a map \(f\) translates positions by the length of the discarded prefix.
Thus \(\pi\) is the cartesian fibration classified by \(\aaW\mapsto
T_{|\aaW|}\), with the embeddings acting contravariantly.

Define \(PB=\Ran_\pi H\). In the comma category \((\aaW\downarrow\pi)\),
the inclusion of the fiber has a right adjoint that sends \((f,\tau)\) to
the embedded cell \(f^*\tau\). Indeed, the cartesian lift is terminal among
factorizations through the fiber. Hence
\[
 PB(\aaW)\simeq\lim_{\tau\in T_{|\aaW|}}H(\aaW,\tau).
\]
The argument applies unchanged after pulling \(\pi\) back along any functor
to words, giving the required base change formula. Since the nerve of every
line is contractible, even in length zero, the ordinary components define
\(p\). The construction is functorial in \(B,u\). It uses only weights
through \(n+1\) on words of weight at most \(n\).

\begin{lem}\label{pathlemma}
The diagram \(PB\) is a graded semigroup with values \eqref{PB}.
Along a full multiplication its path is the concatenation of the
individual paths, with all other factors held at their ordinary values.
For a map \(g\) preserving the chosen point, \(Pg\) applies \(g_{r+1}\)
to the path and uses the naturality of \(g\) on the marked quotients
for the endpoint and multiplication comparisons.
\end{lem}
\begin{proof}
Fix \(x\). By the Segal equivalence the space over a word boundary is
contractible. Within a letter of weight \(d\) the free factor is
\(B_{d+1}\), and both incidence maps at each internal integer act on that
factor by the identity. The prescribed values at the ends of the letter are
\(x_i u\) and \(u x_i\) in order of traversal. The limit over
this segment is the subdivided path space. To identify it
relative to the endpoints, resolve each closed unit interval
by its two vertices mapping to the edge. For a space \(V\)
and fixed values \(v,w\), the limit of \(*\xrightarrow{v}V\xleftarrow{w}*\)
is \(\Path_{v,w}V\). At a free interior vertex, take the
pullback of the adjacent path spaces along the two evaluation
maps. Iterating this construction gives maps from the entire
interval with both endpoint identifications. Here
\(V=B_{d+1}\). At a word boundary the adjacent limits glue
over a contractible space, so their product computes the
limit. The projections are precisely the restrictions to
the individual letters. Varying \(x\) proves the Segal
assertion. The empty word gives a single contractible factor.

The marked quotient multiplies the active factor with the ordinary side
factors. At a break the product includes a separate \(u\). This gives the
concatenation formula. Applying \(g\) to the diagram of cospans gives the
endpoint and multiplication comparisons, together with their naturality.
\end{proof}

\begin{example}[A boundary becomes an interior point]\label{markedexample}
Consider the merger \((2,1)\to(3)\). During the first unit of time
the mark crosses the last letter of the source. We underline the
marked letter and measure position \(p\) from the left. At the old
break and the two edges incident to it, the merger acts as follows.
\[
\begin{tikzcd}[column sep=large,row sep=large]
 (2,\underline{2})\ar[d] &
 (2,\underline{1},1)\ar[l]\ar[r]\ar[d]&
 (\underline{3},1)\ar[d]\\
 (\underline{4})&
 (\underline{4})\ar[l,equal]\ar[r,equal]&
 (\underline{4})
\end{tikzcd}
\]
The columns correspond to \(2<p<3,\ p=2,\ 1<p<2\),
respectively. For ordinary entries \(x\in B_2\) and \(y\in
B_1\), the top middle entry \((x,u,y)\) maps to \((x,uy)\)
and \((xu,y)\). The bottom middle entry records their
common product together with the associativity comparison.
Thus the interior vertex retains the homotopy at the break
even though its value in \(B_4\) is now free to vary.
\end{example}

\subsection{An extension calculation}
For \(r>1\) let
\begin{equation}\label{latch}
 L_r B=\colim_{\emp\ne E\subseteq[r-1]}^{\text{reverse inclusion}}
             \prod_{d\in\dd(E)} B_d,\qquad \ell_B:L_rB\to B_r .
\end{equation}
Here \(\dd(E)\) is the word cut out by \(E\). Positions distinguish
repeated parts, and the structure maps merge adjacent parts. Set
\(L_1B=\emp\).

\begin{lem}\label{attach}
For a map \(g_{<r}:A_{<r}\to B_{<r}\) of truncated graded semigroups
the space of extensions through \(r\) is
\[
 \big\{g_r:A_r\to B_r,\quad g_r\ell_A\simeq \ell_B L_rg_{<r}\big\}.
\]
\end{lem}
\begin{proof}
First restrict to nonempty words. At every truncation the
comma category of maps from the empty word to nonempty
words is empty. Right Kan extension therefore restores the
terminal value and, by full faithfulness, all maps of
diagrams with their parameters. Here and in the next step
we use the dual of \cite[Proposition~4.3.2.15]{HTT} for
a full inclusion and diagrams valued in \(\cS\). The
projection \((1,1)\to\emp\) selecting the middle boundary
shows why we first omit the empty word. It factors through
either one-letter restriction, and these two factorizations
are isolated among the nonempty proper restrictions.

Adjoin the words of weight \(r\) with at least two letters.
The enlarged diagram is the right Kan extension from lower
weights. To see this, consider a map from a new word to a
nonempty word of lower weight. Its support is the interval
from the first selected boundary to the last. This interval
is proper because the weight drops and nonempty because we
removed the empty word. The map factors through a nonempty
proper restriction exactly when that restriction contains the
support. The boundary positions determine the factorization
uniquely. Thus taking the support is right adjoint to the
inclusion of these restrictions into the comma category, with
no choice between adjacent letters at an interior boundary.

The restrictions are therefore initial for computing the right Kan extension.
On their poset, ordered by reverse inclusion, the diagram of products
over letter positions is itself a right Kan extension from single positions.
Its limit is the product over all positions. This also determines maps
of diagrams and their higher parameters on the enlarged subcategory.

Finally adjoin the single letter \((r)\). Among nonempty words
its only nonidentity maps are incoming and form the indexing
category of \eqref{latch}. Up to degeneracies, every nonconstant
simplex ending at \((r)\) is a flag of proper words followed by
their full multiplication. We therefore attach the cone on this
poset along its base. With the base map fixed, a map between
the resulting diagrams consists of \(g_r\) and an identification
of the two cocones in \(B_r\). By the colimit property, this
identification is the specified path of maps out of \(L_r A\),
with all parameters retained. For \(r=1\) the base is empty.
\end{proof}

\section{The universal insertion property}\label{universal}

Suppose a map from the Salvetti complexes is defined through
weight \(r\). An extension to the next weight calls for a family
of paths over \(K_r\) and a homotopy identifying its boundary
with the prescribed map on proper products. We identify the
attaching space and compute the space of extensions with this
homotopy included.

\subsection{The geometry of insertion}
Let \(K_r\simeq B\Br_r\) be the quotient Salvetti complex of finite
type, with \(K_1=*\). We use the model by dual Coxeter cells \cite[\S4.4]{EW},
together with the quotient description and the finite type \(K(\pi,1)\)
theorem of \cite[Theorems~2.5 and~2.11]{Cal}. The faces of the
permutohedron \(\Pi_r\) correspond to ordered set partitions of \([r]\).
The face indexed by \(B_1|\cdots|B_h\) is a product of permutohedra.

In the quotient we identify faces with the same ordered list of
block sizes by renumbering each block in increasing order. In type
\(\mathbb A\) this amounts to choosing the minimal coset representative
\cite[Theorem~1 and Proposition~2.1]{MSV}. Sorting each block
removes precisely its internal inversions and gives the unique
minimum in the coset of the subgroup that permutes positions within
blocks. These identifications agree on smaller faces because
increasing renumbering restricts to increasing renumbering on each
subblock. Thus \(K_r\) has one cell of dimension \(r-h\) for each
word of \(h\) parts of total weight \(r\). Positive edges increase
the inversion number measured from the increasing chamber.

Given a set \(E\) of separators, take the face on consecutive
blocks of the prescribed sizes. Its map to the quotient factors
through \(\prod_{d\in\dd(E)}K_d\). Indeed, increasing renumbering
identifies two subfaces precisely when their lists of sizes agree
within each prescribed block. The map from the product of the
quotients is therefore injective. By compactness it identifies
this product with the subcomplex \(K[E]\) of cells whose cuts
contain \(E\). Taking consecutive blocks twice gives the same
map as using the combined list once. Together with the projections
to subwords, these maps define the graded semigroup \(K\).

We have \(K[E]\cap K[F]=K[E\cup F]\). Order the cut sets by
reverse inclusion. At \(E\), the union of the images of strict
predecessors is a subcomplex of \(K[E]\). Starting with the
largest cut sets and proceeding downwards, we build the colimit
by pushouts along these subcomplex inclusions. Each pushout is
therefore a homotopy pushout. In particular, the union of
proper products computes \(L_rK\) and is the complement of the
open top cell. Denote the unique point of \(K_1\) by \(u_K\).

\begin{prop}\label{geometry}
Insertion of the largest label gives a map of graded semigroups
\(\sigma:K\to PK\) over \(K\). Write \(I_r=[0,r]\),
\(D_r=K_r\times I_r\) and
\[
 \partial_*D_r=(K_r\times\partial I_r)\cup(L_rK\times I_r).
\]
Its path coordinate \(\chi_r\) fits into a homotopy pushout
\begin{equation}\label{squaregeom}
\begin{tikzcd}
 \partial_*D_r\ar[r,"\lambda_r"]\ar[d,hook]& L_{r+1}K\ar[d,hook]\\
 D_r\ar[r,"\chi_r"']& K_{r+1}.
\end{tikzcd}
\end{equation}
\end{prop}
\begin{proof}
On the open face \(B_1|\cdots|B_h\) of \(\Pi_r\), divide time into segments
of lengths \(|B_h|,\ldots,|B_1|\), in that order. During each segment
insert the new label \(r+1\) into the active block. At a break insert it as
a singleton. For example, with block sizes \(2|1\), the new label belongs
to the right block during the first unit of time and to the left block
during the remaining two. At time one the sizes are \(2|1|1\), with the new
singleton in the middle. Figure~\ref{hexagon} shows the first nontrivial
insertion.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=3.2cm,y=1.38cm,>=stealth,
  route/.style={->,line width=.75pt,shorten <=1.7pt,shorten >=1.7pt}]
 \fill[ink!4] (0,0) rectangle (2,1);
 \foreach \x/\y/\a in {0/0/123,1/0/132,2/0/312,0/1/213,1/1/231,2/1/321}{
   \fill (\x,\y) circle (1.45pt);
   \ifnum\y=0 \node[below=1.5pt] at (\x,\y) {$\a$};
   \else \node[above=1.5pt] at (\x,\y) {$\a$};\fi
 }
 \draw[route,ink] (0,0)--node[below] {$\sigma_2$} (1,0);
 \draw[route,ink] (1,0)--node[below] {$\sigma_1$} (2,0);
 \draw[route,ink] (2,0)--node[right] {$\sigma_2$} (2,1);
 \draw[route] (0,0)--node[left] {$\sigma_1$} (0,1);
 \draw[route] (0,1)--node[above] {$\sigma_2$} (1,1);
 \draw[route] (1,1)--node[above] {$\sigma_1$} (2,1);
 \node at (1,.5) {$\Pi_2\times I_2$};
\end{tikzpicture}
\caption{Insertion of label \(3\) before taking the quotient. Time
increases to the right. The two boundary paths from \(123\) to \(321\) give
the two sides of the braid relation. The middle vertices subdivide the
horizontal edges, leaving a single open two-cell.}
\label{hexagon}
\end{figure}

Let \(F_B\) be the closed face indexed by
\(B=B_1|\cdots|B_h\) and put \(s_j=\sum_{k>j}|B_k|\).
The cell with active block \(j\) has closure
\[
 F_B\times[s_j,s_j+|B_j|].
\]
For a separate mark the closure is \(F_B\) times the corresponding
break point. Conversely, delete \(r+1\) from an enlarged partition.
If its block survives, it specifies the active segment. Otherwise
drop the empty block and use its former position to locate the break.

When the active block splits, the segments for its subblocks
partition the old segment in reverse order. Their endpoints
give exactly the refinements in which the new label stands
alone within that block. Splitting any other block leaves
the segment unchanged. A separate mark remains separate
under every refinement. Thus one cell lies in the closure
of another precisely when the enlarged partition of the first
refines that of the second. Over the relative interior of
\(F_B\) the open segments and break points partition the time
interval, so each point belongs to exactly one open cell. The
closed cells are balls. The product boundary of each ball
consists of side faces over proper refinements and, for an
active segment, two end caps. By the subdivision rule, smaller
cells cover the entire boundary. The decomposition has the
weak topology because the closed balls form a finite closed
cover. This gives a regular cell structure on \(\Pi_r\times
I_r\) with the face poset of \(\Pi_{r+1}\). In particular,
the segment over the open top face remains undivided at all
interior integers. We use the unit edges of Section~\ref{pathmodel}
to compare time parameters for different words.

We construct a homeomorphism compatible with products by induction on
\(r\). On each proper product face apply the previously constructed
insertion to the active factor, offsetting the local time by the sum of the
block sizes to its right. Leave the other coordinates unchanged. At a break
these prescriptions give the inclusion of a singleton face, and on
intersections they agree by induction. On the end caps use the two
singleton inclusions. The description of the faces now gives a boundary
homeomorphism. Coning extends it across the remaining closed ball, and the
Alexander trick shows that the space of extensions relative to the boundary
is contractible. Indeed, fixing one extension identifies the space
of extensions with the self-homeomorphisms of a ball that fix its
boundary pointwise. Shrink the support into the ball of radius
\(t\) by rescaling inside it and using the identity outside. At
\(t=0\) the family extends continuously by the identity. For \(r=1\)
the two caps specify the oriented interval from \(12\) to \(21\).

Renumbering each block in increasing order keeps the new
label largest, so the construction descends to a map
\(\chi_r\) on the quotient. To construct the section on
\emph{all} words, write \(\bar\tau\) for the closed time
cell, with time \(r-p\) at position \(p\). On the category
of pairs from Section~\ref{pathmodel} consider the diagram
\[
 (\aaW,\tau)\longmapsto K(\aaW)\times\bar\tau .
\]
Along a word map, subtract the weight of the discarded suffix from the
time coordinate, then use the inclusion of closed cells for the incidence.
The offsets add under composition, and projection to \(\pi^*K\) is
an objectwise equivalence since each closed cell is contractible.

Keep the ordinary point of \(K(\aaW)\). For the marked
value, apply insertion to the active factor at its local
time or insert \(u_K\) at a separate mark. This gives a
map to \(H\) in \eqref{cellvalue} for \(B=K\). The product
rule handles mergers, the end caps give the incidences
at word boundaries, and restriction drops unused factors.
For the empty target only the singleton at the chosen
boundary remains. These identities hold on chains in the
quotient model. Inverting the projection and applying
\(\pi^*\dashv\Ran_\pi\) gives \(\sigma\) over \(K\).

On \(D_r\setminus\partial_*D_r\) the insertion map parametrizes the unique
open top cell of \(K_{r+1}\) bijectively. The rest maps into \(L_{r+1}K\).
The induced map from the ordinary pushout to \(K_{r+1}\) is a continuous
bijection from a compact space to a Hausdorff space, hence a homeomorphism.
Since the left inclusion is a cofibration, \eqref{squaregeom} is a homotopy
pushout even when distinct parts of \(\partial_*D_r\) have the same image.
\end{proof}

\subsection{Remembering the boundary homotopy}
Take \(r=3\). Before passage to the quotient the new cell comes from a
hexagon times an interval, with the old three-strand braid cell at each end.

Over an edge with block sizes \(2|1\) the first unit of time
sweeps out the product of two independent crossings. The remaining
two units give the three-strand insertion on the left with the
rightmost strand fixed. An edge of type \(1|2\) reverses the
order. At a shared vertex both descriptions give the same three
successive crossings. The extension in weight four must therefore
retain the homotopies on the sides, including their restrictions
to the intersections with the end caps. Figure~\ref{fourthstrand}
shows the two mergers from the common vertex.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=3cm,y=1cm,font=\small]
 \foreach \x in {0,1,2,3}{
  \draw[ink!35,densely dashed] (\x,-.18)--(\x,2.88);
  \node[above] at (\x,2.88) {\(\x\)};}
 \node[left,ink] at (-.14,3.14) {time};
 \foreach \y/\w in {2.30/{2|1},1.15/{1|1|1},0/{1|2}}{
  \node[left] at (-.14,\y) {\(\w\)};
  \draw[ink,semithick] (0,\y)--(3,\y);
  \foreach \x in {0,3} \fill[ink] (\x,\y) circle (2.1pt);}
 \foreach \x/\y in {1/2.30,1/1.15,2/1.15,2/0}
    \fill[ink] (\x,\y) circle (2.1pt);
 \foreach \x/\y in {2/2.30,1/0}
    \draw[accent,fill=white,semithick] (\x,\y) circle (2.25pt);
 \node[above=1pt] at (.5,2.30) {\((2,\underline{2})\)};
 \node[above=3pt,fill=white,inner sep=2pt] at (2,2.30) {\((\underline{3},1)\)};
 \node[above=1pt] at (.5,1.15) {\((1,1,\underline{2})\)};
 \node[above=1pt] at (1.5,1.15) {\((1,\underline{2},1)\)};
 \node[above=1pt] at (2.5,1.15) {\((\underline{2},1,1)\)};
 \node[above=3pt,fill=white,inner sep=2pt] at (1,0) {\((1,\underline{3})\)};
 \node[above=1pt] at (2.5,0) {\((\underline{2},2)\)};
\end{tikzpicture}
\caption{Insertion of label \(4\) over two incident edges of
\(\Pi_3\) and their common vertex (middle row). Underlining
indicates the active letter. A solid dot denotes a separate
mark and a hollow dot a break absorbed by a merger. At time
\(1\) the upper edge still has a separate mark, while the
lower edge is halfway through a three-strand insertion.}
\label{fourthstrand}
\end{figure}

Fix \(f_{\le r}:K_{\le r}\to B_{\le r}\) and an identification
\(f_1(u_K)\simeq u\). Suppose \(B\) is given through weight \(r+1\). Let
\(\cF_{r+1}\) be the homotopy fiber at \(f_{\le r}\) of the map restricting
semigroup maps from weight \(r+1\) to weight \(r\). For \(0\le i\le r\) put
\[
 W_i=\hofib_{f_{\le i}}\left(
 \Map_{\sg}(K_{\le i},(PB)_{\le i})\xto{p}
 \Map_{\sg}(K_{\le i},B_{\le i})\right).
\]
In particular \(W_0=*\). There is a specified point
\(q_{r-1}=(P f_{\le r})\sigma_{\le r-1}\in W_{r-1}\).

\begin{thm}\label{extension}
The following map is an equivalence.
\begin{equation}\label{extmap}
 \cF_{r+1}\ra\hofib_{q_{r-1}}(W_r\to W_{r-1}),
 \qquad \widetilde f\longmapsto(P\widetilde f)\sigma_{\le r}.
\end{equation}
\end{thm}
\begin{proof}
Put \(b=\ell_B L_{r+1}f_{\le r}\). By Lemma~\ref{attach} and
\eqref{squaregeom}, the left side is
\begin{equation}\label{relative}
 \hofib_{b\lambda_r}\left(\Map(D_r,B_{r+1})\to
                     \Map(\partial_*D_r,B_{r+1})\right).
\end{equation}
A point of this fiber includes a homotopy identifying its boundary
restriction with \(b\lambda_r\).

To recover this fiber from the path construction,
decompose the boundary into the two end caps and the side.
\[
\begin{tikzcd}[column sep=large,row sep=large]
 L_rK\times\{0\} \ar[r,hook]\ar[d,hook] &
 L_rK\times I_r\ar[d,hook] &
 L_rK\times\{r\} \ar[l,hook']\ar[d,hook]\\
 K_r\times\{0\} \ar[r,hook] &
 D_r &
 K_r\times\{r\} \ar[l,hook']
\end{tikzcd}
\]
Omitting the bottom middle term gives a diagram with
colimit \(\partial_*D_r\). The outer vertical arrows
account for the ordinary part of a lift at the two end caps.

To compute the right side, let \(Z(U)\) be the space of families of
paths as in \eqref{PB} over \(U\subseteq K_r\) with ordinary part
\(f_r|_U\). Denote by \(e_U\) the map on \(U\times\partial I_r\) whose
components in time order are \((f_r|_U)u\) and \(u(f_r|_U)\). Then
\[
 Z(U)\simeq\hofib_{e_U}\big(
 \Map(U\times I_r,B_{r+1})\to
 \Map(U\times\partial I_r,B_{r+1})\big).
\]
In particular, a point of \(Z(L_rK)\) includes a homotopy
on each of the two intersections with the end caps. Apply
Lemma~\ref{attach} to maps into \(PB\) and into \(B\).
Taking the fiber of the induced map of pullbacks gives
\begin{equation}\label{Wformula}
 W_r\simeq Z(K_r)\times_{Z(L_rK)} W_{r-1}.
\end{equation}
Multiplication sends a lower lift to a map \(L_rK\to(PB)_r\)
with projection \(\ell_B L_rf_{<r}\). For \(\Map(L_rK,p_r)\),
transport this map along the specified cone of \(f_{\le
r}\) to the fiber over the ordinary value \(f_r\ell_K\).
This defines the map \(W_{r-1}\to Z(L_rK)\). A path
in this fiber from the transported map to the
restriction of a lift over \(K_r\) consists of the
cone required in \(PB\) together with its identification
over the cone in \(B\). Thus the pullback in
\eqref{Wformula} retains the homotopies at both corners.

Put \(Y=B_{r+1}\) and write \([V,Y]=\Map(V,Y)\) in the next display.
An extension restricts to a point of the boundary mapping space
\[
 [\partial_*D_r,Y]\simeq
 [K_r\times\partial I_r,Y]\!
 \times_{[L_rK\times\partial I_r,Y]}
 [L_rK\times I_r,Y].
\]
The fiber of the first projection over \(e_{K_r}\) is
\(Z(L_rK)\). For the corresponding restriction from
\([D_r,Y]\), the fiber over \(e_{K_r}\) is \(Z(K_r)\).
Taking the fiber of the induced restriction at the
image of \(q_{r-1}\) gives the right side of \eqref{extmap}.
We must identify the resulting boundary point with
\(b\lambda_r\) in the \emph{displayed pullback}.

\smallskip\noindent\emph{One diagram for the whole side.}
Let \(\cP_r\) be the poset of proper words in \eqref{latch},
with mergers as arrows. The side is indexed by \(\cP_r\times
T_r\). For a cell \(\tau\), let \(\bar\tau\subset
I_r\) be its closed time cell, where time \(r-t\)
corresponds to position \(t\). Consider the two functors
\[
 (\dd,\tau)\longmapsto K(\dd)\times\bar\tau,\qquad
 (\dd,\tau)\longmapsto K(w_\tau(\dd)).
\]
The first functor has colimit \(L_rK\times I_r\), since the closed
edges glue at their endpoints along cofibrations and products with a
space preserve colimits. The second factors through the proper words
of weight \(r+1\). We define a map \(\kappa\) from the first functor
to the second. Inside letter \(j\) apply \(\chi_{d_j}\) after
subtracting the time spent in the letters to its right. At a separate
mark insert \(u_K\). On a closed edge include both endpoint values.

For a merger \(\dd\to\dd'\) and an incidence \(v\to e\), the two
factorizations of their product give the square
\[
\begin{tikzcd}
 w_v(\dd)\ar[r]\ar[d]&w_e(\dd)\ar[d]\\
 w_v(\dd')\ar[r]&w_e(\dd').
\end{tikzcd}
\]
If the merger absorbs \(v\), the lower map is the identity on the affected
block. The two composites agree because they retain the same boundaries.
For \(\kappa\) this agreement follows by restricting \(\chi\) to a product
face, including its value at the break. In the quotient model of
Proposition~\ref{geometry} the two restrictions are equal. Together with
the pure mergers and pure incidences, these squares make \(\kappa\) a map
of diagrams. Composing with the latching cocone gives the side of
\(\lambda_r\).

Let \(f^+\) denote the right Kan extension to words
of weight \(r+1\) with at least two letters, as
in the proof of Lemma~\ref{attach}. The map on the
side in \eqref{relative} is the colimit cocone
\begin{equation}\label{sidecone}
 K(\dd)\times\bar\tau\xto{\kappa}K(w_\tau(\dd))
 \xto{f^+} B(w_\tau(\dd))\xto{\mu_B}B_{r+1}.
\end{equation}
For an active letter \(d_j\) it reads
\begin{equation}\label{side}
 \mu_B(f_{d_1},\ldots,f_{d_j+1}\chi_{d_j},\ldots,f_{d_h}).
\end{equation}

\smallskip\noindent\emph{Comparison before taking the colimit.}
To compute the image of \(q_{r-1}\) under multiplication in
\eqref{Wformula}, extend the lower lift to the proper words
of weight \(r\) by the right Kan extension of Lemma~\ref{attach}.
Each letter has weight \(d\le r-1\), so its path uses only
\(f_{d+1}\) and lower weights. A separate singleton uses
only \(f_1\). Hence we need no lift on the letter \((r)\)
at this stage. Retain the marked word as in \eqref{cellvalue}.
Its ordinary coordinates come from \(f\). For the marked
coordinate apply \(Pf\) to the insertion, using the given
weight-one identification at a separate mark. We claim
that this map, with its naturality data, agrees with the
middle arrow of \eqref{sidecone} composed with \(\kappa\).

To verify this on a chain, project the final marked word to one
letter and pull its interval back through the boundary injections.
Since the final word is proper, the resulting chain of restrictions
and mergers has weight at most \(r\). On a side interval the
comparison is the naturality simplex of \(f\) on this chain. On
the interval containing the mark, evaluate the naturality simplex
of \(f\) on the marked chain at the local insertions, as in the
cospan definition of \(Pf\). If the final mark is separate, the
chain on this factor is constant at \(1\). The square above applies
when the first incidence and a merger occur in the same step.

By the right Kan extension description of \(f^+\), its space of comparisons
is the space of these compatible projections. Deleting a step composes the
restrictions, and repeating a step inserts identities. We therefore have a
comparison of diagrams. Applying the multiplication cocone of \(B\) gives
\eqref{sidecone} on both sides.

\smallskip\noindent\emph{The two corners and the map of fibers.}
At either extreme vertex we may adjoin \((r)\) to \(\cP_r\). The
marked word remains proper, either \((r,1)\) or \((1,r)\). In
time order the maps induced by \(b\lambda_r\) on the caps are
\(f_r f_1(u_K)\) and \(f_1(u_K) f_r\), where juxtaposition denotes
multiplication in \(B\). The chosen identification \(\xi:f_1(u_K)\simeq
u\) gives paths to \(e_{K_r}\), namely \(f_r\xi\) and \(\xi
f_r\). Thus the caps use only the ordinary value of \(f_r\).
For chains ending at either extreme vertex, the preceding
argument gives the cone \(f_r\ell_K\simeq\ell_B L_r f\) tensored
on the appropriate side with the specified weight-one identification.
These are precisely the two transports of ordinary values in
\eqref{Wformula}. The comparison on the side therefore
identifies the homotopies at both corners. Agreement of the
corner values alone would not give a point of the required fiber.

The union defining \(\partial_*D_r\) is a homotopy pushout along
\(L_rK\times\partial I_r\). Mapping out of this pushout and
applying the corner identifications gives the fiber of
\eqref{Wformula} in the form \eqref{relative}. When \(r=1\) the
side is empty and only the endpoints are prescribed. The two
cap homotopies then act on different factors of the same product
\(f_1(u_K)f_1(u_K)\). At the initial endpoint the homotopy acts
on the second factor and at the final endpoint on the first.

An extension \(\widetilde f\) induces the map \(\widetilde
f_{r+1}\chi_r\) on \(D_r\). Its boundary homotopy is
the cone of \(\widetilde f\) evaluated on \(\kappa\)
and the caps. The cospan construction for \(\widetilde
f\) uses the same cone for the last merger to \((r+1)\).
Thus the comparison of fibers is \eqref{extmap}.
\end{proof}

A fixed boundary may admit several fillings. The section fixes
the starting point of a path in \(W_r\), while the freely varying
endpoint specifies the next extension. This freedom accounts for
the contractibility of the space of pairs below.

\begin{cor}\label{contract}
Fix a map of graded semigroups \(S:B\to PB\) with a specified
\(pS\simeq\id_B\). The space of pairs
\[
 f:K\to B,\qquad H:Sf\simeq(Pf)\sigma\quad\text{over }f,
\]
including a specified identification \(f_1(u_K)=u\), is contractible.
\end{cor}
\begin{proof}
Suppose we have constructed \(f_{\le r},H_{\le r-1}\). Put \(w=S f_{\le
r}\in W_r\) and let \(\rho:W_r\to W_{r-1}\) be restriction. The given
homotopy is a path from \(\rho w\) to \(q_{r-1}\). Write \(P_x V\) for the
space of paths in \(V\) starting at \(x\) with free endpoint. By
Theorem~\ref{extension}, the space of choices at the next stage is
\[
 \hofib_{H_{\le r-1}}\big(P_w W_r\to P_{\rho w} W_{r-1}\big).
\]
By \eqref{extmap}, the endpoint of a lift and the identification
of its projection determine the extension. The lift itself gives
the new homotopy. Conversely, these data recover the lift. Shrinking
time contracts both path spaces to their constant paths, so each
such homotopy fiber is contractible. Here the endpoint of the
lift is free to vary. Prescribing it in advance would leave a
path space with both endpoints fixed, to which this contraction
would no longer apply. At the first stage the space of choices
is \(\{(x,\xi):x\in B_1,\ \xi:x\simeq u\}\simeq *\), with empty
homotopy in weight zero. Every finite chain of words occurs in
some finite truncation, so the result follows by taking the limit.
\end{proof}

\section{Operations on composition diagrams}\label{operations}

Cut a diagram into two blocks of lengths \(a,b\). Each refinement
of the first block leaves a diagram on the second, and arrows
between refinements induce maps of these diagrams. To perform
a crossing in the first block while the second varies, we form
right adjoints and fibers in the two-category of diagrams on the
second block. With this choice of ambient two-category, restriction
and composition give the product used in Corollary~\ref{contract}.

Let \(\cD\) denote the \(\infty\)-category of locally
stable \((\infty,2)\)-categories and locally exact functors. A two-functor
is locally exact if it is exact on each Hom. The mapping spaces of \(\cD\)
retain only equivalences of two-functors and higher invertible comparisons.
Put \(\cE=\Fun(\cD,\cD)\), monoidal under composition, and
\(\one=\id_{\cD}\). We use the cartesian internal Hom of two-categories for
strong transformations. A strong transformation has invertible naturality
squares, but its modifications need not be invertible.

A map of input diagrams must respect refinement arrows and their
right adjoints. For example, an elementary crossing is the fiber
of a counit, so transporting it across a square requires a
comparison of the two counits. The mate of the naturality square
compares the right adjoints. Even for a strong square, where the
forward comparison is invertible, this mate can have a nonzero
defect. We therefore impose an extra condition on input morphisms
and allow all modifications between them.

\begin{defn}\label{Q}
Let \(Q_d\cM\) have as objects the admissible diagrams
\(\Comp(d)\to\cM\). A morphism \(u:X\to Y\) is a strong
transformation for which every mate
\begin{equation}\label{inputmate}
 u_i X(e)^R\ra Y(e)^R u_j,\qquad e:i\to j ,
\end{equation}
is invertible. In each Hom category we take the full subcategory on these
morphisms, so we retain all modifications. We have \(Q_1=\one\).
\end{defn}

\begin{lem}\label{block}
The construction \(Q_d\) is an endofunctor of \(\cD\).
For \(E\subseteq[r-1]\) with \(\dd(E)=(d_1,\ldots,d_h)\) there are maps
\begin{equation}\label{delta}
 \delta_E:Q_r\ra Q_E^\times=Q_{d_1}\circ\cdots\circ Q_{d_h}
\end{equation}
in \(\cE\), coherently compatible with further subdivision.
\end{lem}
\begin{proof}
\emph{The Hom condition.} Fix \(X,Y\). In the chain description
of Section~\ref{moving}, a transformation is strong precisely when
every comparison arrow in the list is invertible. This condition
is closed under pointwise finite limits and colimits. For each
\(e:i\to j\), evaluation gives two naturally equivalent exact
functors from this category of transformations to \(\Hom(X_i,Y_j)\),
with values \(u_j X(e)\) and \(Y(e)u_i\). To form the mate, use
the comparison in the direction \(Y(e)u_i\to u_j X(e)\).
Whiskering this arrow and composing with the unit and counit gives
\[
 u_i X(e)^R\longrightarrow Y(e)^RY(e)u_i X(e)^R
 \simeq Y(e)^R u_j X(e)X(e)^R\longrightarrow Y(e)^R u_j .
\]
This map is natural even for noninvertible modifications. Its source and
target are exact functors to \(\Hom(X_j,Y_i)\), so its cofiber is exact as
well. The Hom in Definition~\ref{Q} is the intersection of the kernels of
these cofiber functors. It contains zero and is closed under fibers and
cofibers, hence is stable. Transposing against the outer counit shows that
the mate of a pasted square is the pasting of the mates. Thus the specified
Homs contain identities and are closed under composition. Evaluation shows
that composition is separately exact.

Postcomposition with a locally exact functor preserves the displayed
formula and carries the tests (F), (T), (D), and (R) to the corresponding
tests on the image. Equivalences between postcomposition functors also
restrict. Indeed, if the two transverse edges of a square are equivalences,
transporting the adjunction across them shows that the mate is invertible.
The restrictions are therefore invariant under equivalence both on objects
and in each Hom.

Before imposing these conditions, put \(\widetilde
Q_d\cM=\Fun_{\rm str}(\Comp(d),\cM)\). This two-category
is locally stable by Section~\ref{moving} and varies
functorially by postcomposition. We can restrict the functor
without choosing any new comparisons. In a complete twofold
Segal nerve the space in degree \((p,n)\) records \(p\)
successive Homs with an \(n\)-simplex in each. Retain the
union of components with admissible vertices and allowed
one-morphisms at every vertex of these \(n\)-simplices.
This defines a subobject in each degree. Vertical faces
preserve it because the Homs are full on the allowed
morphisms, and horizontal faces preserve it because these
morphisms are closed under composition. The same description
on spines gives the Segal identities. Completeness
follows because we retain all equivalences between admitted
objects, both in the Homs and at the object level.

These unions of components form a subfunctor on \(\cD\).
Indeed, suppose the transition maps of a diagram of spaces
preserve a chosen union of components at each vertex. Pulling
back the resulting subdiagram of sets of components gives
the required subdiagram of spaces. Apply this construction
in each nerve degree. The pointwise calculation above shows
that the restricted postcomposition functors are locally
exact, so \(Q_d\) is a functor on \(\cD\). The inclusion
\(Q_d\to\widetilde Q_d\) is a monomorphism. Its fibers are
empty or contractible in every nerve degree, and this property
passes to limits. Hence any diagram that factors through
the inclusion has a contractible space of lifts, including
the identification with the original diagram. In particular,
the subfunctor requires no choice of adjunction data.

\smallskip\noindent\emph{Separating two blocks.}

Fix the separator between two blocks and view the restriction as
a horizontal diagram of vertical diagrams. For a horizontal
refinement \(u\) and a vertical refinement \(e\), applying (F)
in both directions gives the two invertible mates on the right.
\[
\begin{tikzcd}[column sep=large]
 X_i\ar[r,"u_i"]\ar[d,"X(e)"'] &Y_i\ar[d,"Y(e)"]\\
 X_j\ar[r,"u_j"']&Y_j
\end{tikzcd}
\qquad
\begin{aligned}
 u_i X(e)^R &\xrightarrow{\sim} Y(e)^R u_j ,\\
 X(e)u_i^R &\xrightarrow{\sim} u_j^R Y(e).
\end{aligned}
\]
The first mate makes \(u\) a morphism of vertical diagrams in the sense
of Definition~\ref{Q}. The second is the naturality cell of its right
adjoint in the lax functor two-category \cite[Theorem~6.7 and
Corollary~6.9]{Ruit}. Since this cell is invertible, the adjoint is strong.

To verify \eqref{inputmate} for the adjoint itself, consider \(u_i^R Y(e)^R\to
X(e)^R u_j^R\). Write \(A=X(e), B=Y(e)\) and
\(\lambda:Bu_i\simeq u_jA\) for the original square. The
second mate above is \(m:Au_i^R\to u_j^R B\). The required
map is the transpose under \(A\dashv A^R\) of
\[
 Au_i^RB^R\xrightarrow{mB^R}u_j^RBB^R
        \xrightarrow{u_j^R\varepsilon_B}u_j^R .
\]
Transposing again under \(u_j\dashv u_j^R\) and
using the defining property of \(m\) gives
\[
 u_jAu_i^RB^R\xrightarrow{\lambda^{-1}}
 Bu_i u_i^RB^R\xrightarrow{B\varepsilon_{u_i}B^R}
 BB^R\xrightarrow{\varepsilon_B}\id .
\]
This is the composite counit transported along \(\lambda^{-1}\).
The required map therefore compares the right adjoints of
two equivalent composites and is invertible. Since the full
Homs contain the unit and counit as modifications, we
obtain an adjunction in the category of vertical diagrams.

In this category we compute twists and defects pointwise. We
also detect equivalences of strong diagrams pointwise, and their
inverses satisfy \eqref{inputmate} by conjugation. Thus the
horizontal diagram is admissible. For a morphism between inputs,
each vertical component satisfies \eqref{inputmate} because
the vertical edges are refinements of the original diagram.
The horizontal naturality squares are modifications in these
full Homs. At every vertical vertex the same input condition
on the horizontal edges makes the horizontal mates invertible.
Evaluation at the vertical vertices detects equivalences of
modifications by \eqref{edgecomma} and \eqref{chainlimit}.
This proves the assertion for morphisms. All modifications
restrict by fullness, and the pointwise calculation of finite
cones shows that the two-block restriction is locally exact.

\smallskip\noindent\emph{Flags of separators.}
For a list \(\dd\) of total weight \(r\), define
\[
 i_{\dd}:\prod_j\Comp(d_j)\longrightarrow\Comp(r),\qquad
 (V_j)\longmapsto E\cup\bigcup_j(s_j+V_j),
 \quad s_j=\sum_{l<j}d_l .
\]
If each \(d_j\) is refined by a list \(\dd_j\), then addition of offsets
gives \(i_{\dd}(\prod i_{\dd_j})=i_{\dd_1\cdots\dd_h}\). Repeating a level
inserts identities. For a flag, take the product indices at each level and
the indicated maps between levels. Pullback along the whole string is
functorial, so composing two successive maps amounts to taking a face.

To use these product indices for the nested categories \(Q\), first omit
the conditions on diagrams. Uncurrying by evaluation in the given order
identifies the iterated diagram category with the diagram category on the
product. Restoring the conditions selects the subcategory defined by the
tests on objects and arrows at each stage. The two-block calculation
verifies these tests for a binary split, including the tests on arrows
between inputs. Since the remaining diagram categories are locally stable,
we may use them as ambient categories and proceed by induction over
successive splits.

We must lift the comparisons, including those between
different parenthesizations. For any list the inclusion
\[
 Q_{d_1}\cdots Q_{d_h}\cM\longrightarrow
  \widetilde Q_{d_1}\cdots\widetilde Q_{d_h}\cM
 \simeq \Fun_{\rm str}\left(\prod_j\Comp(d_j),\cM\right)
\]
is again a monomorphism. Remove the restrictions from the outside
in. After the first step, each inclusion is obtained by applying
a cartesian internal Hom to a monomorphism. This preserves
monomorphisms because it preserves pullbacks. By the pointwise
calculation, the inclusions also detect exactness on each Hom. The
same lifting criterion thus applies to locally exact functors
and, by passage to limits, to natural families of such functors.

For example, the two routes in
\[
\begin{tikzcd}[row sep=large,column sep=huge]
 Q_{a+b+c}\ar[r]\ar[d]&Q_{a+b}Q_c\ar[d]\\
 Q_aQ_{b+c}\ar[r]&Q_aQ_bQ_c
\end{tikzcd}
\]
uncurry to restriction along the same map, which sends
\((U,V,W)\) to the union of \(U,\{a\},a+V,\{a+b\},a+b+W\).
In the unrestricted categories cartesian currying
compares both routes with this restriction. By the
monomorphism just proved, the space of lifts of this
comparison is contractible. More generally, at the last
product index of a flag, all intermediate restrictions
uncurry to pullbacks along the maps of product indices
in that flag. Evaluation identifies the currying
comparisons on every subflag. Applying the lifting
criterion to the resulting simplices together with their
faces gives \eqref{delta} coherently for all flags.
Inserting a block of length one adds a point factor to
the product index and gives the unit identifications.
\end{proof}

\subsection{Substitution on lists}\label{lists}
Consider ordered lists with maps that select a consecutive sublist
and divide it into consecutive fibers indexed by the target. We allow
empty fibers to insert unit objects. A weakly increasing map of finite
ordinals records the boundaries of the fibers. More precisely, a shape
from length \(h\) to length \(k\) is a monotone map \(\theta:\langle
k\rangle\to\langle h\rangle\) with corresponding intervals
\(\theta_j=(\theta(j-1),\theta(j)]\). The word category of
Section~\ref{paths} maps to the category of shapes using only injective
boundary maps. Over this category of shapes consider the \(\infty\)-category
of lists in \(\cE^{\op}\). Its fiber over a list of length \(h\) is
\((\cE^{\op})^h\). Pushforward tensors the entries of each fiber in
order and assigns the unit to an empty fiber. We obtain this category
of lists by pulling back the coCartesian fibration for the monoidal
category \(\cE^{\op}\), with unchanged tensor order, along the functor
from \(\Delta^{\op}\) to the associative operad of \cite[Definition~4.1.1.10
and Construction~4.1.2.9]{HA}. In that construction the \(j\)-th
non-basepoint receives exactly the indices in \((\theta(j-1),\theta(j)]\)
in their original order. For a fixed shape \(\theta\), the
space of arrows from \(P\) to \(R\) over that shape is
\begin{equation}\label{listmap}
 \prod_j\Map_{\cE}\left(R_j,\bigotimes_{i\in\theta_j}P_i\right).
\end{equation}
Factoring through the coCartesian arrow gives this formula. To compose,
tensor the maps over each new fiber and precompose in \(\cE\) with the map
at its root. This discards unused factors.

The lists \(Q(\aaW)=(Q_{a_i})_i\) lift the word category to this category
of lists. For a word map, apply \eqref{delta} to each output separately.
Along a string of word maps, the intervals contributing to a given output
are nested. Their product indices form the flag in the proof of
Lemma~\ref{block}. Taking the product of the comparisons over the surviving
outputs and projecting away discarded intervals gives the lift on the
string. Inner faces add offsets. Outer faces restrict the flag and project,
and a repeated level inserts the identity. The same rules apply to a string
ending at a chosen boundary of an empty word.

By \eqref{listmap}, maps over varying shapes form a diagram when the inputs
vary contravariantly, the outputs vary covariantly, and the new shape is
the corresponding composite. Indeed, the mapping-space functor on lists
maps to the mapping-space functor on shapes. Pull back this map along the
specified shapes.

Composition with a variable tuple of maps \(P_i\to\one\) in \(\cE\) gives a
map from \eqref{listmap} to operations on the output, parametrized by the
input operations. In the opposite category this is composition from the
list of units. The unit identifications lift all shapes to lists of units.

For a chain of substitutions we retain the successive arrows of the string
of lists and evaluate its long edge. Restriction from a simplex to its
spine is an equivalence on diagrams in an \(\infty\)-category, so
composition with the input edges retained is functorial in their
parameters. The faces of the string give the comparisons for substrings. In
particular, the interchange maps apply to nonconstant families of
operations.

Define the graded semigroup of operations by
\begin{equation}\label{oper}
 A_d=\Map_{\cE}(Q_d,\one),\qquad
 \mu_{\dd}(\alpha_1,\ldots,\alpha_h)
     =(\alpha_1\otimes\cdots\otimes\alpha_h)\delta_E,\qquad
 u=\id_{\one}.
\end{equation}
The tensor here is horizontal composition. The
chosen point \(u\) of weight one inserts a
strand. The unit \(\one\) for composition in
\(\cE\) is also the tensor of an empty list.

Pull the category of lists back to \(\cW\). The list
of units and the list of block functors define sections
\(U,Q\), respectively, and each \(U(f)\) is coCartesian.
At a word \(w\) take the space of arrows \(U(w)\to
Q(w)\) over \(\id_w\). For \(f:w\to v\) the square
below specifies the transport of \(\alpha\).
\[
\begin{tikzcd}[row sep=large,column sep=huge]
 U(w)\ar[r,"{\alpha}"]\ar[d,"U(f)"']&
 Q(w)\ar[d,"Q(f)"]\\
 U(v)\ar[r,dashed,"\alpha'"']&Q(v).
\end{tikzcd}
\]
Indeed, precomposition with \(U(f)\) gives an equivalence
\[
 \Map_{\id_v}(U(v),Q(v))\xto{\sim}\Map_f(U(w),Q(v)).
\]
Thus \(\alpha'\) together with the filling of the square
is a lift of \(Q(f)\alpha\) through this equivalence.

To retain the higher simplices, let \(\cL\to\cW\) denote
the pulled-back category of lists and form the pullback of
\[
 \Fun(\langle1\rangle,\cL)\longrightarrow
 (\cL\times\cL)\times_{\cW\times\cW}\Fun(\langle1\rangle,\cW)
\]
along the functor \(w\mapsto(U(w),Q(w),\id_w)\). An object
over \(w\) is an arrow of \(\cL\) in the fiber at \(w\).
A morphism over \(f\) is a square as above, with sides
prescribed by the sections. The fibers of the resulting
category are spaces. Over \(f\) the mapping space from
\(\alpha\) to \(\alpha'\) consists of paths in
\(\Map_f(U(w),Q(v))\) from \(Q(f)\alpha\) to \(\alpha'
U(f)\). Thus \(f\) admits a lift with source \(\alpha\),
and this lift is coCartesian. Indeed, for any \(g:v\to
v'\) the same precomposition identifies \(\Map_g(U(v),Q(v'))\)
with \(\Map_{gf}(U(w),Q(v'))\). Under this equivalence
the given square identifies the endpoints of the paths,
which verifies the mapping-space criterion for
coCartesian edges. We obtain the left fibration classifying
\(A\), with transport along arbitrary strings.

By \eqref{listmap}, the fiber over \(w=(a_1,\ldots,a_h)\)
is \(\prod_i A_{a_i}\), a point when \(h=0\). Transport
to a singleton position is projection, and a merger acts
by \eqref{oper} on its interval. This proves the Segal
condition. For \(a|b\) the two orders of evaluation
give the two routes around the square on the right.
\[
\begin{tikzcd}[column sep=huge,row sep=large]
 Q_{a+b}\cM\ar[r,"\delta_{\{a\}}"]&
 Q_a(Q_b\cM)\ar[r,"\alpha_{Q_b\cM}"]\ar[d,"Q_a(\beta_{\cM})"']&
 Q_b\cM\ar[d,"\beta_{\cM}"]\\
 & Q_a\cM\ar[r,"\alpha_{\cM}"'] &\cM .
\end{tikzcd}
\]
Along the upper route we perform the first operation
in the two-category of diagrams on the second block.
The naturality square of \(\alpha\) at the locally
exact arrow \(\beta_{\cM}\) compares the two routes.
This comparison varies over the whole space of choices
of \(\beta\). By local exactness and preservation
of adjunctions, it also transports the counits and
fibers that define crossings in the other block.

\subsection{Universal evaluation}
Paths in \(A_d\) record equivalences of operations.
The arrows whose fibers define twists, such as counits,
need not be invertible. We retain them as modifications
until we have constructed the equivalences. For
\(H,J\in\cE\) consider the limit of two-categories
\begin{equation}\label{univend}
 \cT(H,J)=
 \lim_{(g:\cM\to\cV)\in\Tw(\cD)}
      \Fun_{\mathrm{le}}(H\cM,J\cV).
\end{equation}
Here \(\Fun_{\mathrm{le}}\) is the full sub-two-category
of the cartesian internal Hom on the locally exact functors.
We orient twisted arrows from smaller intervals to larger
ones, so our indexing category is the one denoted by
\(\Tw(\cD)^{\op}\) in \cite[Warning~2.4 and
Definition~2.6]{GHN}. A transition from \(g\) to \(g'\) given by
\[
 \cM'\xto{a}\cM\xto{g}\cV\xto{b}\cV',
 \qquad g'\simeq bga ,
\]
sends \(D\) to \(J(b)D H(a)\) and acts by the same whiskerings on
strong transformations and modifications. Evaluation at a single
\(g\) thus involves all the two-cells of \(H\cM\). We extend the
pointwise calculation of Section~\ref{moving} to such sources.

For two parallel arrows joined by a noninvertible two-cell,
naturality along the arrows gives two equivalences. A modification
must respect the square over the two-cell as well. Testing against
a second string of two-cells retains this square and its higher
analogues.

\begin{lem}\label{strongpointwise}
For any \((\infty,2)\)-category \(\mathcal A\) and locally stable
\(\cB\), the cartesian internal Hom
\(\Fun_{\rm str}(\mathcal A,\cB)\) is locally stable. In its Homs,
finite limits and colimits are computed and detected at the objects
of \(\mathcal A\). Arbitrary precomposition and locally exact
postcomposition preserve these operations. A strong transformation is
an equivalence if and only if all its components are equivalences.
\end{lem}
\begin{proof}
\emph{The cell carrying a string of two-cells.} Write
\(L_m=\langle m\rangle\) for the ordinal from \(0\)
to \(m\). For a finite poset \(W\), let \(D(W)\) be
the two-category with objects \(0,1\), Hom from
\(0\) to \(1\) given by \(W\), and only identity
arrows otherwise. First suppose \(\mathcal A=D(L_m)\).
Fix two functors \(X,Y\) from this cell and put
\[
 \cH_{ij}=\Hom_{\cB}(X_i,Y_j),\qquad
 K=\Fun(L_m,\cH_{01}).
\]
There is a pullback of \(\infty\)-categories
\begin{equation}\label{strongcell}
 \Hom_{\Fun_{\rm str}(D(L_m),\cB)}(X,Y)
 \simeq
 (\cH_{00}\times\cH_{11})\times_{K\times K}K .
\end{equation}
The first map sends \((d_0,d_1)\) to the pair of diagrams
\((Y(-)d_0,d_1X(-))\), and the second map is the diagonal. Thus a comparison
consists of an equivalence between the two \(L_m\)-diagrams. Already
for \(m=1\) this includes the square over the two-cell in the source.

To verify \eqref{strongcell} on modifications, consider degree
\(n\) of the complete Segal nerve. By cartesian adjunction
the left side in this degree classifies functors out of
\(D(L_m)\times D(L_n)\) with top and bottom fixed at \(X,Y\).
Each side of the square below carries its category of arrows.
\[
\begin{tikzcd}[row sep=large,column sep=huge]
 (0,0)\ar[r,"L_m"]\ar[d,"L_n"']
      \ar[dr,dashed,"{L_m\times L_n}" description] &(1,0)\ar[d,"L_n"]\\
 (0,1)\ar[r,"L_m"'] &(1,1)
\end{tikzcd}
\]
The two full triangles form a pushout over the dashed
diagonal \(D(L_m\times L_n)\). To see this, use the twofold
nerve of \cite[Construction~3.9 and Remark~3.10]{Ruit}.
In each bidegree the objects of a test cell \([p;q,\ldots,q]\)
map to a chain in the square, so \((1,0)\) and \((0,1)\)
cannot both occur. The image therefore lies in one
triangle. Since that triangle is full on its three objects,
the strings of two-cells in the test cell also factor
through it. A map into both triangles lands on the
diagonal, which carries the entire product \(L_m\times
L_n\) of arrow categories. The two-categories are gaunt,
so the union along inclusions of sets computes the homotopy
pushout in each bidegree. Localizing the presheaves
preserves this pushout in \((\infty,2)\)-categories.

Each triangle is freely composable on its two short sides.
For the triangle \([2;m,n]\) put \(k=\max(m,n)\). Include
\(L_m,L_n\) in \(L_k\) as initial segments and retract by
truncating at \(m,n\), respectively. On the long side take
the product of the two maps. This exhibits the spine comparison
as a retract of the horizontal Segal equivalence for \([2;k,k]\).
For the other triangle reverse the pair. On the common
diagonal a functor with fixed endpoints is a diagram \(L_m\times
L_n\to\cH_{01}\). Indeed, a nonconstant chain of objects in
the nerve of \(D(W)\) passes from \(0\) to \(1\) exactly
once. In vertical degree \(q\) the only free entry is a
\(q\)-simplex of \(W\) at that step. Writing \(\boxtimes\)
for the exterior product of simplicial spaces, we obtain
\[
 N_2D(W)=
 (\Delta^1\boxtimes NW)
 \mathop{\amalg}_{\partial\Delta^1\boxtimes NW}
 (\partial\Delta^1\boxtimes *) .
\]
Since the first attaching map is a monomorphism, this is
also a homotopy pushout. Mapping out with endpoints fixed
gives a map of nerves from \(W\) to the indicated Hom.

A pair of triangles therefore gives \(L_n\)-diagrams \(d_0,d_1\)
in \(\cH_{00},\cH_{11}\) together with an equivalence between the
two composite diagrams on \(L_m\times L_n\). More explicitly,
the two restrictions to the long side are
\[
 (s,t)\longmapsto Y(s)d_0(t),\qquad
 (s,t)\longmapsto d_1(t)X(s).
\]
Gluing the triangles amounts to taking a homotopy pullback
over \(\Fun(L_m\times L_n,\cH_{01})^\simeq\), so it identifies
these diagrams by a path in that space. Equivalently, one
chooses a common diagram and an equivalence to it from each
of the two displayed diagrams. This gives the diagonal in
\eqref{strongcell}. For \(m=n=1\) the comparison is an
equivalence between two squares. In particular, it records
how a modification respects the homotopy over a noninvertible
two-cell of the source. These data describe the space in degree
\(n\) on the right of \eqref{strongcell}, since \(\Fun(L_n,-)\)
and passage to cores preserve pullbacks. Restriction of the
triangles and their diagonal commutes with every map of
ordinals in the \(n\)-variable. The formula thus holds for
the entire Hom, with arbitrary arrows in both \(d_i\).

\smallskip\noindent\emph{Pointwise cones and passage to the source.}
In \eqref{strongcell} both maps to \(K\times K\) are exact. For the first
map this follows from separate exactness of whiskering and the pointwise
calculation of finite limits and colimits in \(K\). The pullback is
stable. We can compute and test finite cones on the two components \(d_i\),
since their images determine the \(K\)-component up to equivalence.

We can also detect equivalences of modifications at
the two vertices. The projections to the two Homs and
to \(K\) jointly detect equivalences in the pullback.
To test the last projection, we may use either of
the two naturally equivalent composite diagrams.

For a general source \(\mathcal A\), we use its presentation as a colimit of
the cells \([p;m,\ldots,m]\). Express the twofold nerve as the colimit of
representables indexed by its simplices with their spaces of parameters.
Under localization to complete twofold Segal spaces the representable in
bidegree \((p,m)\) gives the indicated cell by \cite[Remark~3.10]{Ruit}. By
the horizontal Segal condition, this cell is the composite of \(p\) copies
of \(D(L_m)\) along their common vertices, with a single vertex for \(p=0\).

The cartesian internal Hom takes colimits in its source to limits.
Taking the Hom at fixed endpoints also commutes with limits. Thus on
each cell we obtain an iterated pullback of \eqref{strongcell} over
the Homs at its vertices. Every restriction of cells preserves
pointwise cones, including a restriction that composes several arrows.

For each finite shape, restriction from limit cones to diagrams is an
equivalence on each such Hom. These equivalences commute with restriction
to cells. Their limit therefore gives the cones and their universal property
on the Hom for \(\mathcal A\). The same argument applies to colimits.

We can now check zero objects, bicartesian squares and
separate exactness of composition at the vertices. Since
the projections of a limit detect equivalences, evaluation
at the vertices also detects equivalences of modifications.
Precomposition restricts the pointwise calculation,
and locally exact postcomposition preserves it.

Finally, suppose every component of a strong transformation
is an equivalence. By \cite[Corollary~6.9]{Ruit} the
transformation has a right adjoint in the lax functor
two-category. This adjoint is strong, since taking a
mate across equivalences amounts to conjugating the
inverse naturality equivalence. By the
\hyperref[strongcompanion]{companion calculation} in
Section~\ref{moving} for arbitrary sources, the unit and
counit are modifications in the strong Hom. Both are
pointwise invertible, hence invertible by the preceding
test for modifications. Thus the original transformation
is an equivalence. The converse follows by evaluation.
\end{proof}

\paragraph{The end and its core.} Restricting to locally
exact functors changes only the objects in
Lemma~\ref{strongpointwise}. The transition maps in
\eqref{univend} are locally exact. For fixed endpoints
the Hom in the end is the limit of the Homs at \(g\).
Indeed, for objects \(B,C\) of the end the transition
sends an arrow \(u:B^g\to C^g\) to the whiskering
\(J(b)uH(a)\). The cone equivalences identify its source
and target with \(B^{g'},C^{g'}\). This transition is
exact by Lemma~\ref{strongpointwise} and exactness of
composition with the equivalences. Taking the fiber
of the arrow object at \((B,C)\) commutes with limits,
which gives the asserted limit formula. The same
argument with cones proves local stability, and the
Homs retain all modifications. Taking cores commutes
with limits. The factor at \(g\) has core
\(\Map_{\cD}(H\cM,J\cV)\), since a path between locally
exact functors is a strong equivalence with its invertible
higher comparisons. Thus the diagram of cores is the
mapping space bifunctor on \(\cD\) pulled back along
the two endpoints of a twisted arrow and \(H,J\). The
end formula \cite[Proposition~5.1]{GHN} now gives
\[
 \cT(H,J)^\simeq\simeq\Map_{\cE}(H,J),\qquad
 \cT(Q_d,\one)^\simeq\simeq A_d .
\]

\paragraph{The universal diagram.}
In \(\cT(Q_{r+1},\one)\) we have a composition diagram, again
denoted by \(X\). At \(g:\cM\to\cV\) and \(Y\in Q_{r+1}\cM\)
its vertices and refinements are
\[
 X_U^g(Y)=g(Y_U),\qquad X^g(e)_Y=g(Y(e)).
\]
Evaluation is locally exact by the Hom calculation in
Lemma~\ref{block}. For \(g'\simeq bga\) the transition \(b
X_U^g Q_{r+1}(a)\) agrees with \(X_U^{g'}\) by evaluation of
\(Q_{r+1}(a)\) at \(U\). This comparison applies to the whole
composition diagram and uses the same evaluation along
chains of transitions, giving the required cone in the end.

For fixed \(g\) the refinement \(X^g(e)\) is strong by naturality
of evaluation. Its components have right adjoints \(g(Y(e)^R)\),
so by \cite[Corollary~6.9]{Ruit} the refinement has a right adjoint
in the lax functor two-category. At \(u:Y\to Y'\) the naturality
cell of this adjoint is \(g\) applied to \eqref{inputmate} and
is therefore invertible. Hence the adjoint is strong. The same
\hyperref[strongcompanion]{comparison of Homs} identifies the
unit and counit as modifications of strong transformations.

Every transition preserves the adjunction. To pass
to the limit, let \(\mathsf{Adj}\) be the free
adjunction with left arrow \(l\). We may construct
it by applying the left adjoint of the squares
functor to the free conjunction, as in
\cite[Remark~4.19]{Ruit}. For a two-category \(\cV'\)
and an arrow \(f\) consider the fiber over \(f\) of
\[
 \Fun_{\rm str}(\mathsf{Adj},\cV')^\simeq\longrightarrow
 \Fun_{\rm str}(\langle1\rangle,\cV')^\simeq,\qquad
 D\longmapsto D(l).
\]
If \(f\) admits a right adjoint, this fiber is contractible
by \cite[Example~4.5, Corollary~4.16 and Remark~4.19]{Ruit}.
Both mapping spaces preserve limits in \(\cV'\). The
fiber for \(X(e)\) in the end is therefore the limit of
the fibers for \(X^g(e)\), with transition maps supplied
by the given cone of left arrows. These fibers form a
diagram equivalent to the constant point, giving the
adjunction in the end together with its unit and counit.

At \(g,Y\) each mate and each defect is the image under \(g\) of the
corresponding construction in \(Y\). By Lemma~\ref{strongpointwise} and
the projections of the end, these evaluations detect the required
equivalences and bicartesian squares. Hence \(X\) is admissible. We can
therefore construct the transport in this two-category, then pass to
the space of operations once we know the transport is an equivalence.

\paragraph{Currying equivalences of operations.} Write \(\cV^\natural\)
for the underlying \(\infty\)-category of a two-category, retaining
all one-morphisms. For a list of blocks with cuts \(E\), identify
\(C_E\), the poset of refinements of \(E\), with the product of the
composition posets of the blocks. Uncurrying identifies the source
of the following map with a union of components of its target.
\begin{equation}\label{coreinclusion}
 \Map_{\cE}(H,Q_E^\times)
 \lhook\joinrel\longrightarrow
 \Fun\big(C_E,\cT(H,\one)^\natural\big)^\simeq .
\end{equation}
In particular, given a simplex of equivalences on
the right, we can extend any specified lifts of
its vertices to a lift of the whole simplex. The
intermediate paths used to construct such an
equivalence may contain noninvertible arrows.

To prove the assertion, first replace every \(Q\) on the
left by \(\widetilde Q\). In the factor of \eqref{univend}
at \(g:\cM\to\cV\), cartesian currying identifies
\[
 \Fun_{\rm le}\big(H\cM,\Fun_{\rm str}(C_E,\cV)\big)
 \simeq
 \Fun_{\rm str}\big(C_E,\Fun_{\rm le}(H\cM,\cV)\big).
\]
Indeed, we can test local exactness in the \(H\cM\) variable
at the vertices of \(C_E\) by Lemma~\ref{strongpointwise}.
The equivalence is natural for both whiskerings in the
end. Taking the limit and then the core gives the right
side of \eqref{coreinclusion}, since \(C_E\) is an ordinary
poset and the underlying category retains every one-morphism.
Restoring the conditions on \(Q\) gives a monomorphism
by the proof of Lemma~\ref{block}. A monomorphism of
spaces identifies its domain with a union of components.
Concretely, an equivalence of uncurried diagrams passes
the mate test one variable at a time by conjugation, and
each required Hom is full on modifications. Currying
commutes with restriction along the product indices, so
the inclusion is compatible with further subdivision.

\section{Descent along the cut poset}\label{descent}

At a split we can refine the input and cross the two parts in
succession, or cross the whole block and refine the output.
The two routes pass through different vertices, and the cubes
that compute the crossings have different dimensions. We introduce
a poset on which changing the output and changing the input are
separate steps. Between them we compare two cubes of the same
dimension. The descent lemma shows that passage to this poset
preserves the full space of comparisons, including its higher
simplices.

Fix \(r\ge1\) and \(E\subseteq[r-1]\). Write \(C_E\) for the poset
of cut sets containing \(E\), ordered by inclusion. Define
\begin{align}
 P_E&=\{(j,H,T,k)\mid E\subseteq j\subseteq H\subseteq T
                                  \subseteq k\subseteq[r-1]\},\label{PE}\\
 (j,H,T,k)&\le(j',H',T',k')
 \quad\Longleftrightarrow\quad
 j\subseteq j',\ H\subseteq H',\ T\supseteq T',\ k\subseteq k'.\notag
\end{align}
Thus \(T\) can shrink as the output \(k\) grows, leaving fewer directions
in the deletion cube. Order \(D_E=\{r\}\cup E\cup\{0\}\) from right to
left, so \(c\to d\) means \(c\ge d\). Define a functor \(D_E\times P_E\to
C_E\) by
\[
 v_c(j,H,T,k)=(j\cap[1,c])\cup(k\cap[c+1,r-1]).
\]
In particular \(v_r=j\) and \(v_0=k\).

The sets \(j,k\) record the input and output cuts. The
blocks determined by \(H\) are the ones we cross, and \(T\)
specifies the available deletion directions. At each free
position the four membership bits form the poset below.
In successive states from left to right, one more bit
changes from zero to one, starting with the rightmost bit.
\[
\begin{tikzcd}[column sep=large]
 0000\ar[r,"\text{output}"] & 0001 &
 0011\ar[l,"\text{project}"']\ar[r,"\text{split}"] &
 0111\ar[r,"\text{input}"] &1111
\end{tikzcd}
\]
The states \(0011,0111\) have the same deletion directions
but different blocks. The leftward arrow into \(0001\)
projects away an extra direction. Later we prove this projection
invertible so that we can traverse it backwards. Descent
itself requires no invertibility test on the schober.

At a stop \(c\) the strand has already crossed the positions
to its right, so these positions use the output \(k\). The
others still use the input \(j\). Moving from \(c\) to
\(d\le c\) switches only the cuts in \((d,c]\) from the
first bit to the last. Since \(j\subseteq k\), this gives
a single arrow \(v_c(x)\to v_d(x)\) for every \(x\). We
therefore retain the slot label in the following lemma.

\begin{lem}[Descent]\label{desc}
For an \(\infty\)-category \(\cV\), diagrams \(X,Y:C_E\to\cV\)
and slots \(c,d\in D_E\) with \(c\ge d\), the map
\begin{equation}\label{endmap}
 \Nat_{C_E}(X,Y)\ra\Nat_{P_E}(Xv_c,Yv_d)
\end{equation}
given by restriction along \(v_c\) followed by \(Y(v_c\to v_d)\)
is an equivalence of spaces. Equivalently, the functor
\begin{equation}\label{fully}
 D_E\times\Fun(C_E,\cV)\ra D_E\times\Fun(P_E,\cV),
 \qquad(c,X)\longmapsto(c,Xv_c)
\end{equation}
is fully faithful. Both statements hold with auxiliary diagram parameters.
\end{lem}
\begin{proof}
With the twisted arrow convention of \eqref{univend}, a
morphism \([x,y]\to[x',y']\) enlarges an interval, so
\(x'\le x\le y\le y'\). In the end formula for the source
of \eqref{endmap} the diagram has value \(\Map_{\cV}(X(a),Y(b))\)
on \([a,b]\). For the target the corresponding value
is \(\Map_{\cV}(Xv_c(x),Yv_d(y))\) on \([x,y]\). The
second diagram is the pullback of the first along
\[
 h:\Tw(P_E)\to\Tw(C_E),\qquad [x,y]\longmapsto[v_c(x),v_d(y)] .
\]
Indeed, evaluating \(\alpha:X\to Y\) at this interval
uses the common diagonal of the naturality square
\[
\begin{tikzcd}[row sep=large,column sep=large]
 Xv_c(x)\ar[r,"\alpha"]\ar[d]&Yv_c(x)\ar[d]\\
 Xv_d(y)\ar[r,"\alpha"']&Yv_d(y).
\end{tikzcd}
\]
The right edge factors through \(Yv_d(x)\), giving
restriction followed by postcomposition as in \eqref{endmap}.
This factorization comes from the functor \(D_E\times
P_E\to C_E\), so it respects flags of intervals. Thus
\eqref{endmap} is the restriction map on limits.

For \([a,b]\) the comma category \(h\downarrow[a,b]\) consists
of intervals satisfying \(a\subseteq v_c(x)\) and
\(v_d(y)\subseteq b\). It is \(\Tw(P_{a,b})\), where \(P_{a,b}\)
imposes both inequalities on a single point. Indeed, by
monotonicity the first inequality propagates from \(x\) to
\(y\) and the second from \(y\) to \(x\), with no change
in the order on intervals. We can check these conditions
one cut at a time. A fixed cut has only the state \(1111\).
At a free cut, number the five states from \(0\) to \(4\)
in the order drawn above. Since \(c\ge d\), the pair
\((v_c,v_d)\) evaluates to \((j,j)\), \((j,k)\), or \((k,k)\)
at that position. The allowed states for each pair are
\[
\begin{array}{c|ccc}
(a,b)&(j,j)&(j,k)&(k,k)\\ \hline
(0,0)&0,1,2,3&0&0\\
(0,1)&0,1,2,3,4&0,1,2,3,4&0,1,2,3,4\\
(1,1)&4&4&1,2,3,4 .
\end{array}
\]
The first column records the membership bits of \(a,b\) at this
cut. For instance, if \((v_c,v_d)=(j,k)\), absence in \(b\)
forces the last bit to be \(0\), hence the state \(0000\), while
presence in \(a\) forces \(1111\). Each entry is a nonempty
subpath. On each maximal segment with a consistent orientation,
the interval poset has a terminal object. Successive segments
meet at one point. Every nested chain of intervals lies in a
single segment because its largest interval does. Gluing the
contractible nerves of these segments successively along points
gives a contractible nerve for the twisted arrow category of
the subpath. Twisted arrows commute with products, so the
initial form of Quillen's Theorem A, i.e.\ the dual of
\cite[Theorem~4.1.3.1]{HTT}, shows that \(h\) is initial. This
proves \eqref{endmap}. Evaluation defines \eqref{fully}, and all
remaining mapping spaces are empty on both sides. Taking a
functor category as target gives the assertion with parameters.
\end{proof}

\paragraph{Descent of a family of slots.} For a
parameter category \(L\) with a slot label \(q:L\to
D_E\), apply \(\Fun(L,-)\) to \eqref{fully} and
fix the first projection at \(q\). After uncurrying,
the resulting functor is pullback along
\[
 L\times P_E\longrightarrow L\times C_E,\qquad
 (l,x)\longmapsto(l,v_{q(l)}(x)).
\]
This functor is fully faithful. Its essential image consists
of the diagrams whose slice at each \(l\) is equivalent
to a pullback along \(v_{q(l)}\). Indeed, a fully faithful
functor identifies its domain with a full subcategory,
so it suffices to check membership at the vertices of a
diagram. This criterion still holds in the fiber over
\(q\). Thus a diagram with varying slot labels lifts
together with all its parameter simplices, including the
nonconstant ones. The space of lifts with identification
is contractible. To prescribe lifts on a subdiagram, take
the same fiber of the restriction maps on both sides.

For \(E\subseteq E'\) the inclusion \(P_{E'}\to P_E\) fixes
each new coordinate at \(1111\) and commutes with \(v_c\) for
all common slots. The same formula applies to the internal
cuts of a translated interval with fixed endpoints. At each
retained slot we read the exterior cuts on the left from \(j\)
and those on the right from \(k\). Restriction of sets gives
the same identities for nested intervals. Consequently,
whenever these pullbacks form a diagram of functors, restricting
their targets to their essential images gives a diagram of
equivalences. Taking its limit descends compatible families
without choosing separate inverses to \eqref{endmap}.

After forgetting the slot labels, we can test invertibility
of a descended edge in \(\Fun(C_E,\cV)\) at the points
\(x_U=(U,U,U,U)\), since \(v_c(x_U)=U\) for every slot. We use
these points only for evaluation after lifting. The assignment
\(U\mapsto x_U\) need not be monotone, as the incomparable
states \(0000\) and \(1111\) in the one-cut poset show.

\section{The local comparison and its transpose}\label{transfer}

For a block of size \(s\) the direct crossing and the two
successive crossings after subdivision pass through different
categories. Refining the output of the direct crossing and the
input of the subdivided one gives the local naturality square
used in Lemma~\ref{strong}.

Work in a block of length \(s+1\), write \(s=a+b\) with \(a,b\ge1\),
and suppress fixed exterior cuts. In cut sets, juxtaposition denotes
union and we identify a cut with its singleton. Put
\[
 q=1,\quad v=a,\quad w=a+1,\quad p=s .
\]
The two routes appear below, with the
corresponding composition beneath each cut set.
\[
\begin{tikzcd}[row sep=large,column sep=huge]
 \underset{(s,1)}{X_p}\ar[r,"\rho"]\ar[d,"{T_{s,1}}"'] &
 \underset{(a,b,1)}{X_{vp}}\ar[r,"T_{\rm r}"] &
 \underset{(a,1,b)}{X_{vw}}\ar[d,"T_{\rm l}"]\\
 \underset{(1,s)}{X_q}\ar[rr,"\rho'"'] && \underset{(1,a,b)}{X_{qw}}
\end{tikzcd}
\]
Here \(\rho,\rho'\) split the block, and \(T_{\rm r},T_{\rm l}\)
cross its right and left parts, respectively. We construct a
comparison \(\rho'T_{s,1}\to T_{\rm l}T_{\rm r}\rho\) by
specifying the maps of paths that induce it. Invertibility of
this comparison makes the lax cell for the subdivision strong.

The product on the right uses one fiber for each part. To
index the single twist by the same square, we add a second
deletion direction \(w\) so that the face containing it
has zero fiber. For \(I\subseteq\{q,w\}\) put \(i=I\cap\{q\}\)
and \(j=I\cap\{w\}\). We write paths from \(p\) to
\(qw\) in operator order, reading from right to left in
\[
 qw\leftarrow l_1\to h_1\leftarrow l_2\to h_2\leftarrow p .
\]
\begin{equation}\label{NG}
\begin{array}{c|cccc}
 &l_1&h_1&l_2&h_2\\ \hline
 \Nn&I&I&I&Ip\\
 \Gg&Iw&Ivw&Iv&Ivp\\
 \mathsf B&Iw&Ivw&jv&jvp
\end{array}
\end{equation}
Each row defines a square on the deletion directions \(q,w\).
The middle row receives pointwise inclusions
\(\Nn\to\Gg\leftarrow\mathsf B\). It records both parts of the
crossing and allows the cut \(q\) to enter the steps on the right.

In the product of twists the variable \(i\) occurs only in the left
crossing. In the long crossing it already occurs at the first low
point we encounter. For \(i=q\) and \(v\ne q\) the inclusion
\(I\subseteq jv\) fails. The middle row restores this inclusion by
adjoining \(i\) to the right crossing. The resulting comparison with
the product is a far mate, which we can test before taking either
fiber. To treat the other map, consider any comparison of squares
\(D\to D'\). By separate exactness and commutation of limits we have
\[
 \fib(\tfib D\to\tfib D')\simeq
          \tfib\big((i,j)\mapsto\fib(D_{ij}\to D'_{ij})\big).
\]
Thus it suffices for the comparison fiber to vanish after taking
a fiber in one of the two remaining directions. If this test fails
on a face, we can still test the whole map by transposition.

The comparison from \(\Nn\) depends on the sizes of the two
parts. For \(b>1\) the cuts \(w,p\) are distinct, so we
can test separately the two faces obtained by fixing \(q\).
For \(a=b=1\) the coincidence \(w=p\) gives the first
square of (R). When \(a>1\) and \(b=1\), the cuts again
coincide, but now one of the two facewise tests can fail.
In this case we need the comparison on the entire square.

\begin{prop}\label{split}
For an admissible diagram, both inclusions in \eqref{NG} induce
equivalences on total fibers. They identify the refinement of \(T_{s,1}\)
to the output \(qw\) with the composite that first refines the input to
\(vp\) and then transports across the right part followed by the left.
\end{prop}
\begin{proof}
\emph{The two shorter crossings.}
In \(\mathsf B\) subdivide the initial forward step through \(vp\)
and the middle forward step through \(vw\). The resulting path starts
with \(\rho\) and continues, in order of travel, through
\[
\begin{array}{c|l}
 \text{right part}&vp\to jvp\leftarrow jv\to vw\\
 \text{left part}&vw\to ivw\leftarrow iw\to qw .
\end{array}
\]
Indeed \(jv\subseteq vw\subseteq Ivw=ivw\) and \(Iw=iw\). The
first path varies only with \(j\) and the second only with
\(i\). Their fibers give \(T_{\rm r}\) and \(T_{\rm l}\), with
the counit description for parts of size one. Separate exactness
gives \(\tfib\mathsf B\simeq T_{\rm l}T_{\rm r}\rho\).

In \(\mathsf B\to\Gg\) only the pair \((l_2,h_2)\) can
change, from \((jv,jvp)\) to \((ijv,ijvp)\). If \(q=v\),
the cut is already present. Otherwise \(v\) separates \(q\)
from \(p\), so (F) makes the mate for this backward step
invertible. If \(p\in j\), the step itself is an identity
in each row. Thus the comparison is pointwise invertible.

\smallskip\noindent\emph{The long crossing.}
On the face of \(\Nn\) containing \(w\), the \(q\)-edge is an equivalence.
Indeed, if \(w=p\) the backward step is an identity, and otherwise \(w\)
separates \(q,p\). Projection therefore identifies the total fiber with the
fiber of the other \(q\)-edge, namely the refinement of \(T_{s,1}\).

\smallskip\noindent\emph{The comparison of the two models.}
For \(\Nn\to\Gg\), fix \(i\) and factor out the common input
\(p\to ip\) and output \(iw\to qw\). In the comparison direction and the
\(w\)-direction the remaining paths, in order of travel, are
\begin{equation}\label{fixedi}
\begin{array}{c|cc}
 &\Nn&\Gg\\ \hline
 w\notin I&(ip,i,iw)&(ip,ivp,iv,ivw,iw)\\
 w\in I&(ip,iwp,iw)&(ip,ivwp,iw).
\end{array}
\end{equation}
To identify the homotopy, pad all four paths to the same shape.
Read \((h_2,l_2,h_1,l_1)\) between the factored endpoints.
In the upper left corner increase \((ip,i,i,i)\) to
\((ip,i,iw,iw)\). The new tuple lies below both adjacent tuples.
This change evaluates to an equivalence because it moves
\(i\to iw\) past identity steps. The last low point is now
\(iw\) throughout. Dropping this repetition leaves the triples
\[
\begin{array}{c|cc}
 &\Nn&\Gg\\ \hline
 w\notin I&(ip,i,iw)&(ivp,iv,ivw)\\
 w\in I&(iwp,iw,iw)&(ivwp,ivw,ivw).
\end{array}
\]
To compare this table with \eqref{paddedbc}, use the map on
the formal three-cube
\[
 (o,e,z)\longmapsto i\cup
       \{w:o=1\}\cup\{p:e=1\}\cup\{v:z=1\}.
\]
A false condition gives the empty set. The coordinates record
the output, input and auxiliary bits, respectively. In the
right column, for instance, the map from the path through
\(iv\) to the one through \(ivwp\) is the mate for \(w,p\)
with \(iv\) fixed, whiskered by the refinement \(ip\to ivp\)
and the right adjoint of \(iw\to ivw\). The bottom comparison
inserts the unit for \(iwp\to ivwp\). The change of padding
defines a map of squares, so Lemma~\ref{ladder} also
compares their commutation homotopies. This calculation
still applies if the coordinate map identifies vertices.

Suppose \(b>1\). We count positions
from the start of the active block.
\[
\begin{array}{c|c|c|c}
 i&\text{active length}&(\text{output},\text{input},\text{auxiliary})
                                &\text{split sizes}\\ \hline
 \emp&s+1&(a+1,s,a)&a,b\\
 q\quad(a>1)&s&(a,s-1,a-1)&a-1,b
\end{array}
\]
Fixing \(q\) removes the first strand and shifts the three
remaining indices by \(-1\). Thus both rows use the first
test of (D) with the original value of \(b\). If \(i=q\) and
\(a=1\), then \(v\) is already fixed, so the two columns of
triples coincide. In each case taking the vertical fiber
along \(w\) gives an equivalence on this \(i\)-face. The
exterior steps we omitted act by the same exact whiskerings
on the two columns. We can now take the fiber along \(q\).

When \(a=b=1\), we have \(v=q,\ w=p\). At \(i=\emp\) the
coordinate map becomes \((o,e,z)\mapsto(z,o\lor e)\), giving
exactly (A2.5) in (R). At \(i=q\) the auxiliary bit is again
redundant. For \(b=1,\ s\ge3\), the next lemma applies directly
to the two-variable comparison.
\end{proof}

\subsection{The coincident input and output cut}
Suppose \(b=1\) and \(s\ge3\). The input and output cuts of
\eqref{fixedi} now coincide at \(w=p\). For \(i=\emp\) the
corresponding defect lies outside the scope of (D) and can
be nonzero by Example~\ref{strictlyweaker}. We need invertibility
only \emph{after} taking both fibers. We can then transpose
the comparison, replacing the two distinguished cuts
\(p,p\) by \(q,v\) and using \(p\) as the auxiliary cut.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
 \foreach \x/\lab in {0/{\text{fixed }q\text{-bit}},6.7/{\text{after transposition}}}{
    \draw[ink,semithick] (\x,0)--++(4.5,0);
    \foreach \j/\mark in {.55/q,2.7/v,3.8/p}{
      \draw[ink] (\x+\j,-.11)--++(0,.22);
      \node[below,ink] at (\x+\j,-.12) {\(\mark\)};
    }
    \node[above] at (\x+2.25,1.05) {\(\lab\)};
 }
 \node[accent,above] at (3.8,.47) {\(o,i\)};
 \node[above] at (2.7,.47) {\(z\)};
 \node[above] at (10.5,.47) {\(z\)};
 \node[accent,above] at (7.25,.47) {\(o\)};
 \node[accent,above] at (9.4,.47) {\(i\)};
 \foreach \x in {3.8,7.25,9.4}
    \draw[->,accent,thick] (\x,.48)--(\x,.13);
 \foreach \x in {2.7,10.5}
    \draw[->,ink] (\x,.48)--(\x,.13);
 \draw[->,ink,thick] (4.95,.15)--(6.23,.15);
\end{tikzpicture}
\caption{When \(w=p\), the original test identifies
the two distinguished cuts. On the right the
test for the mate has three distinct cuts.
The arrow takes the mate of the map of total
fibers. No individual face is transposed.}
\label{transposedcuts}
\end{figure}

\paragraph{A rule for repeated vertices.} We use the following
consequence of Lemma~\ref{ladder}. Suppose both paths of a
ladder with fixed ends descend from \(y\) to \(x\) and all
forward steps are identities. If \(f\) is the refinement from
\(x\) to \(y\), the comparison identifies the two composite
right adjoints of \(f\) by their counits. To see this, postcompose
the comparison by \(f\) and then by the counit for the target
descent. Starting at the output end, apply at each backward
step the defining identity for the mate of \(f'u\simeq vf\)
\[
 u f^R\xrightarrow{\beta}(f')^R v,
 \qquad
 (\varepsilon_{f'}v)(f'\beta)
     \simeq (v\varepsilon_f)\,(f'u f^R\simeq vf f^R).
\]
In this formula \(f,f'\) denote the two individual steps.
Pasting the refinement squares cancels the intermediate
vertical arrows and leaves the composite counit for the
source descent. The rule follows by adjunction, even when
individual mates along the ladder are noninvertible. For
ascending paths with identity backward steps the analogous
assertion follows by composing refinements. Both arguments
apply to a parameter diagram in its lax functor two-category.

\begin{lem}[Transposition]\label{transpose}
For \(q=1<v=s-1<p=s\), the total fiber map
\(\tfib\Nn\to\tfib\Gg\) in \eqref{NG} is invertible under (F),
(T) and the second condition in (D).
\end{lem}
\begin{proof}
\emph{The square with input \(vp\).} Denote the output
refinement \(\rho'\) by \(G:X_q\to X_{qp}\). We label the
refinements on the two faces through \(X_{vp}\) as follows.
\[
\begin{tikzcd}[column sep=large,row sep=large]
 X_p\ar[r,"M"]\ar[d,"F"']&X_{vp}\ar[d,"U"]&
 X_v\ar[l,"J"']\ar[d,"A"]\\
 X_{qp}\ar[r,"V"']&X_{qvp}&X_{qv}\ar[l,"J'"] .
\end{tikzcd}
\]
Here \(M=\rho\). The left square defines the twist across the
left part, and the right square has the fixed separator \(v\).
Write
\[
 \alpha=T_{s,1},\qquad
 \gamma=\fib(FM^R\to V^RU),\qquad B=\gamma\,\fib(JJ^R\to1).
\]
Thus \(\gamma:X_{vp}\to X_{qp}\) twists the first \(s\) strands
with \(p\) fixed, and \(J\) splits a pair with \(v\) fixed.
By (T), both \(\alpha:X_p\to X_q\) and \(B:X_{vp}\to X_{qp}\)
are equivalences.

For each of \(\mathsf B,\Gg\), subdivide the first forward
step through \(vp\) and retain the path starting at \(vp\).
Write \(\widehat{\mathsf B},\widehat{\Gg}\) for the resulting
squares. These subdivisions are natural in \(I\) and in
the comparison by Lemma~\ref{ladder}. We claim that
\[
 \tfib\widehat{\mathsf B}\simeq B,\qquad
 \tfib\widehat{\mathsf B}\xrightarrow{\sim}\tfib\widehat{\Gg}.
\]
We must verify both assertions at the new input. Even for
an admissible diagram, precomposition by \(M\) need not
reflect equivalences, as Example~\ref{nonconservative} shows.

The right and left paths in the proof of Proposition~\ref{split}
now start at \(vp\) and \(vw\), respectively. Their
deletion arrows are \(JJ^R\to1\) and \(FM^R\to V^RU\),
so the first claim follows from separate exactness. For
the second, the paths agree when \(i=\emp\). When
\(j=p\), the backward steps that change are identities,
so we compare subdivisions of the same forward step.
At the remaining vertex \((i,j)=(q,\emp)\) the map is
\[
 V^R U J J^R
    \simeq V^R J' A J^R
    \longrightarrow V^R J'(J')^R U .
\]
The first identification uses \(UJ\simeq J'A\), and the arrow
is \(V^R J'\) applied to the mate \(AJ^R\to(J')^R U\).
It is invertible by (F) at \(v\). This proves the claim on the
entire square with input \(vp\).

\smallskip\noindent\emph{Why transposition detects invertibility.}
We henceforth identify \(\tfib\widehat{\Gg}\) with \(B\)
by the preceding comparison. Composing with \(M\) recovers the
identification of \(\tfib\Gg\) used in Proposition~\ref{split}.
Write \(\theta:G\alpha\to BM\) for the total fiber map
of \(\Nn\to\Gg\). Its mate is
\begin{equation}\label{theta}
 \theta^\flat:\alpha M^R
 \xto{\eta_G}G^RG\alpha M^R
 \xto{G^R\theta M^R}G^RBMM^R
 \xto{G^RB\varepsilon_M}G^RB .
\end{equation}
To see why this particular mate detects invertibility, take the
right adjoint transformation \(\theta^R:M^R B^R\to\alpha^R
G^R\) between the right adjoints of the two full composites. In
terms of this transformation, \eqref{theta} is the composite
\[
 \alpha M^R
 \xto{\alpha M^R\eta_B}\alpha M^R B^R B
 \xto{\alpha\theta^R B}\alpha\alpha^R G^R B
 \xto{\varepsilon_\alpha G^R B}G^R B .
\]
Writing \(P=G\alpha,\ Q=BM\), we have
the following formula for \(\theta^R\).
\[
 Q^R\xrightarrow{\eta_P Q^R}P^RPQ^R
 \xrightarrow{P^R\theta Q^R}P^RQQ^R
 \xrightarrow{P^R\varepsilon_Q}P^R .
\]
Substitute \(\eta_P=(\alpha^R\eta_G\alpha)\eta_\alpha\)
and \(\varepsilon_Q=\varepsilon_B(B\varepsilon_M B^R)\).
Moving the outer counit of \(\alpha\) past the whiskered
cells cancels \(\eta_\alpha\), and moving the outer unit
of \(B\) inward cancels \(\varepsilon_B\). This leaves
\eqref{theta}. Both outer arrows in the preceding expression
for \(\theta^\flat\) are equivalences, as is whiskering
on the left by \(\alpha\) and on the right by \(B\).

Passing to the right adjoint transformation reverses composition, and
passing to the left adjoint transformation inverts this operation.
Hence \(\theta\) is invertible if and only if \(\theta^\flat\) is.

\smallskip\noindent\emph{Realizing the mate by paths.}
Write the six intermediate vertices of a path
from \(vp\) to \(q\) in order of travel.
\[
 vp\leftarrow l_0\to h_1\leftarrow l_1\to h_2
       \leftarrow l_2\to h_3\leftarrow q .
\]
Put \(I=i\cup j\), \(i\subseteq q,\ j\subseteq p\). The four squares below
form an increasing chain of ladders.
\begin{equation}\label{matepath}
\begin{array}{c|cccccc}
 &l_0&h_1&l_1&h_2&l_2&h_3\\ \hline
 N'&p&Ip&I&I&I&qj\\
 N^+&p&Ip&I&I&I&qp\\
 G^+&p&Ivp&Iv&Ivp&Ip&qp\\
 G'&vp&Ivp&Iv&Ivp&Ip&qp .
\end{array}
\end{equation}
The middle map is \(G^R(\Nn\to\Gg)M^R\). To identify the
other two maps, take the \(i\)-fiber first. On \(j=p\)
the two rows \(N',N^+\) coincide. The step \(Ip\leftarrow
I\) is an identity, and changing \(i\) only subdivides
the forward step \(p\to qp\). Thus both \(i\)-fibers
vanish. On \(j=\emp\) both rows pass through \(q\) before
the last backward step once we subdivide \(I\to qp\)
through \(q\) in \(N^+\). Changing the last high point
from \(q\) to \(qp\) gives \(1\to G^RG\) along the whole
edge. Projection to \(j=\emp\) therefore identifies the
first map on total fibers with \(\eta_G\alpha M^R\).

The last map replaces \(vp\leftarrow
p\to Ivp\) by \(vp\leftarrow vp\to Ivp\), applying
\(MM^R\to1\) before \(vp\to Ivp\). These identifications
are natural on their faces. In particular, \(G'\) evaluates
to \(G^R\widehat{\Gg}\), and the comparison from \(G^+\)
is induced by the counit of \(M\) on this same square.
Separate exactness now gives the entire chain
\[
 \alpha M^R\longrightarrow G^RG\alpha M^R
 \longrightarrow G^RBMM^R\longrightarrow G^RB .
\]
The middle identification uses the equivalence at
\(vp\) whiskered by \(MM^R\). Naturality for
\(\varepsilon_M\) gives compatibility with the last map.
Hence \(\tfib(N'\to G')\) is exactly \eqref{theta}.

\smallskip\noindent\emph{A second factorization.}
The same inclusion of squares admits two factorizations.
The upper route below realizes the unit, the original
comparison and the counit. Along the lower route we
can apply (F) and the distinct-cut test in (D).
\[
\begin{tikzcd}[row sep=small,column sep=large]
 &N^+\ar[r]&G^+\ar[dr]&\\
 N'\ar[ur]\ar[dr]&&&G'\\
 &D\ar[urr]&&
\end{tikzcd}
\]
In the order \((i,j)=00,10,01,11\) define the square
\[
\begin{array}{c|cccccc}
 D_{00}&p&p&\emp&\emp&\emp&q\\
 D_{10}&vp&qvp&qv&qv&q&q\\
 D_{01}&p&p&p&p&p&qp\\
 D_{11}&vp&qvp&qvp&qvp&qp&qp .
\end{array}
\]
We have inclusions \(N'\le D\le G'\). At \(i=\emp\) the
first comparison is the identity. At \(i=q\) both \(j\)-edges
are equivalences. In \(N'\) the two paths give \(G^RFM^R\).
In \(D\) they factor the descent from \(qvp\) to \(q\)
through \(qv\) or \(qp\) after the common step \(U\). In
\(N'\) only the position of the descent from \(qp\) to
\(q\) changes. The rule for repeated vertices applies
to both, so we need no far mate on the face with \(q\)
fixed. Taking \(j\)-fibers gives an equivalence for each
\(i\), and hence \(\tfib(N'\to D)\) is invertible.

The map \(D\to G'\) is pointwise invertible on the
face \(j=p\). The corner \(i=q\) is unchanged. At
\(i=\emp\) the map moves \(M^R\) across repeated
vertices, applying \(G^RF\) to the composite
\[
 M^R\xto{\eta_M M^R} M^R M M^R
         \xto{M^R\varepsilon_M} M^R ,
\]
which is the identity by the triangle identity.
It remains to show that the square on \(j=\emp\)
\[
 P=\begin{pmatrix}D_{00}&G'_{00}\\D_{10}&G'_{10}\end{pmatrix}
\]
is bicartesian. In this square the horizontal arrows compare
the two models and the vertical arrows add \(q\).

\smallskip\noindent\emph{Reduction to the distinct-cut test.}
We replace \(P\) by a square in which every path starts
with the backward step \(vp\leftarrow v\). Both changes
of representatives below give maps of squares, so they
compare the homotopies as well as the four edges.

Replace the first two entries \((p,p)\) in the upper left path
by \((vp,vp)\), leaving all other entries unchanged, to obtain
\(P^+\). The map \(P\to P^+\) is pointwise invertible by composition
of right adjoints on the way to \(\emp\).
There is a second map \(P^0\to P^+\), where the paths of \(P^0\),
in row order, are
\begin{equation}\label{pzero}
\begin{array}{c|cccccc}
 &l_0&h_1&l_1&h_2&l_2&h_3\\ \hline
 00&v&v&\emp&\emp&\emp&q\\
 01&v&v&v&vp&p&qp\\
 10&v&qv&qv&qv&q&q\\
 11&v&qv&qv&qvp&qp&qp .
\end{array}
\end{equation}
At \(00\), the initial descent \(vp\leftarrow v\leftarrow\emp\)
contracts to \(vp\leftarrow\emp\). At \(01\) the changing
prefix, ending at \(v\), evaluates to
\[
 J^R\longrightarrow J^RJJ^R\longrightarrow J^R .
\]
The arrows are \(\eta_J J^R\) and \(J^R\varepsilon_J\),
so the triangle identity applies. At both lower
vertices we replace \(vp\leftarrow v\to qv\) by
\(vp\to qvp\leftarrow qv\). The resulting map
\(AJ^R\to(J')^R U\) is the mate used to compute
\(\tfib\widehat{\Gg}\). It is invertible by (F) at \(v\).
Thus the second map is also an equivalence of squares.

The subscripts on \(P^0\) indicate the row and
column in \(P\). Factoring out the common input
\(J^R\) in \eqref{pzero} leaves the paths
\[
\begin{array}{c|l}
00&v\leftarrow\emp\to q\\
01&v\to vp\leftarrow p\to qp\leftarrow q\\
10&v\to qv\leftarrow q\\
11&v\to qvp\leftarrow q .
\end{array}
\]
To check the ladders, increase the five remaining entries \((h_1,l_1,h_2,l_2,h_3)\)
of \eqref{pzero} to the values in the corresponding rows below.
\[
\begin{array}{c|ccccc}
 00&v&v&v&\emp&q\\
 01&vp&vp&vp&p&qp\\
 10&qv&qv&qv&q&q\\
 11&qvp&qvp&qvp&qp&qp .
\end{array}
\]
This gives a pointwise inequality of squares. At \(00\) it moves the
backward step from \(v\) to \(\emp\) past two identities. At \(01\) and
\(11\) it moves the first forward step past two identities, and at \(10\)
it changes nothing. The composition and triangle comparisons of
Lemma~\ref{ladder} therefore make each map an equivalence after evaluation.

The new rows have the form \((h,h,h,l,k)\). The triples
\((h,l,k)\) are
\[
 \begin{pmatrix}
 (v,\emp,q)&(vp,p,qp)\\
 (qv,q,q)&(qvp,qp,qp)
 \end{pmatrix}.
\]
This is \eqref{paddedbc} with input \(v=s-1\), output \(q=1\)
and auxiliary cut \(p=s\). Repeating \(h\) subdivides the
entire square by identities, so its homotopy agrees with
that of \(\BC(Z(1,s-1;s))\) in \eqref{distinct}, whiskered
on the input side by \(J^R\). By (D) and exactness of
whiskering, \(P^0\) and hence \(P\) are bicartesian. Taking
fibers first along \(i\) on each \(j\)-face and then
along \(j\) shows that \(\tfib(D\to G')\) is invertible.

Both chains of ladders factor the same inequality \(N'\le G'\),
so Lemma~\ref{ladder} identifies their composites. It follows
that \eqref{theta} and hence \(\theta\) are invertible.
\end{proof}

\begin{rem}
Transposition serves only to test invertibility. The subsequent
diagrams use the original ladder \(\Nn\to\Gg\), so no compatible
choice of inverse mates over a family of subdivisions is required.
\end{rem}

\subsection{The scope of the comparison}
\begin{example}\label{strictlyweaker}
The local hypotheses allow a nonzero coincident-cut defect. To see this,
fix \(s\ge4\), let \(\cC=\Perf(k)\) for a field \(k\), and take the
following nonzero vertices and maps on \(s+1\) strands.
\[
 X_\emp=\cC\oplus\cC,\qquad X_s=X_1=\cC,\qquad
 X_\emp\to X_s:(x,y)\mapsto x\oplus y,\qquad
 X_\emp\to X_1:(x,y)\mapsto x .
\]
All other categories and the maps to them are zero. In any proper
block restriction only the initial vertex can be nonzero. The far
squares with two genuine refinements have zero intermediate
targets. Both tests in (D) have a zero endpoint since one of the
two distinguished cuts lies strictly between \(1\) and \(s\).
Composing the sum functor with the right adjoint of the projection
gives the identity, as does composing the projection with the
diagonal. Since the two-cut vertex vanishes, these composites
are the two extreme twists. Hence the diagram is admissible.

The auxiliary face of the cube in Remark~\ref{coincident} is zero.
The defect of the cube is the nonzero functor \(x\mapsto\fib(x\oplus
x\to x)\), where the arrow is the counit of the sum functor, hence
the fold map. Its fiber is \(x\) by the split sequence with first
arrow \((1,-1)\) and section \((1,0)\). This distinguishes the
two local conditions even though the open category is zero.
\end{example}

\begin{example}[The role of the three-strand test]\label{rankfailure}
To see what can fail when both rank-two squares are omitted, let
\(\cC=\Perf(k)\) for a field \(k\) and consider the following
square, with \emph{compositions} as subscripts.
\[
\begin{tikzcd}[column sep=large]
 X_3=\cC\ar[r,equal]\ar[d,equal]&X_{21}=\cC\ar[d,"\Delta"]\\
 X_{12}=\cC\ar[r,"\Delta"']&X_{111}=\cC\oplus\cC ,
\end{tikzcd}
 \qquad \Delta(x)=(x,x).
\]
Here \(\Delta^R(y,z)=y\oplus z\). The two projections are the
components of the counit, so both elementary twists exchange the
summands. Both mates of the displayed square are the diagonal
\(x\to x\oplus x\), whose fiber is \(\Omega x\). Thus (T) holds.
There are no nontrivial instances of (F) or (D) on three strands.

In (A2.5) the left vertical arrow is the identity. The
right vertical arrow applies the counit of \(\Delta\)
between the two exterior factors in
\(\Delta^R\Delta\Delta^R\Delta\to\Delta^R\Delta\). At \(k\)
it is a map \(k^{\oplus4}\to k^{\oplus2}\), so it cannot
be an equivalence. The square therefore fails to be
bicartesian, and the same argument applies to (A2.6). The
two sides of the comparison in Proposition~\ref{split} for
\(a=b=1\) are \(\Delta\Omega\) and \(\Delta\), which already
disagree on \(k[0]\). Thus (R) fails, although the two
equal elementary twists still admit a braid action. The
proof of Proposition~\ref{split} uses (A2.5) on three
strands. The reflected square (A2.6) enters the identification
of the second prism in Proposition~\ref{calibrate}.

\smallskip\noindent\emph{Separating the two squares.}
To test whether either condition implies the other, consider the square
\[
\begin{tikzcd}[column sep=large]
 X_3=\cC^2\ar[r,"P"]\ar[d,"S"']&X_{21}=\cC\ar[d,"0"]\\
 X_{12}=\cC\ar[r,"0"']&X_{111}=\cC ,
\end{tikzcd}
 \qquad
 \begin{aligned}
  P(x,y)&=x, & P^R(x)&=(x,0),\\
  S(x,y)&=x\oplus y, & S^R(x)&=(x,x).
 \end{aligned}
\]
Use the canonical identification of the zero composites. Both
elementary twists are \(\Omega\). Since the mates have zero target,
the two defects at distinct cuts are \(SP^R\simeq\id\) and
\(PS^R\simeq\id\). In each square of (R) the right column vanishes,
so the total fiber is the fiber of the left column. For (A2.5) the
left column is \(PP^R\xto{\sim}\id\). For (A2.6) it is the fold
\(SS^R\to\id\), whose fiber at \(x\) identifies with \(x\) via \((1,-1)\).

Exchanging \(P,S\) reverses the outcomes. Thus the two tests are
independent under the other three-strand hypotheses. For either
assignment of \(P,S\), the twists still give a braid action through the
exponent sum \(\Br_3\to\mathbb Z\), with \(1\) acting by \(\Omega\).
\end{example}

\begin{example}[Precomposition at a subdivision]\label{nonconservative}
In Lemma~\ref{transpose} we recomputed the comparison
with input \(vp\). In the following admissible diagram,
precomposition by \(M\) loses all information about maps
with that input. Subscripts again denote cut sets.

Take \(s=3\), \((q,v,p)=(1,2,3)\), and let \(\cC=\Perf(k)\)
for a field \(k\). Put \(X_S=0\) for \(|S|\le1\).
Let \(X_{vp}=X_{qp}=X_{qv}=\cC\) and \(X_{qvp}=\cC^4\).
The three arrows to the finest vertex have the following values,
with all other nonidentity arrows zero.
\[
 \begin{array}{c|c|c}
 \text{source}&\text{image of }x&\text{support}\\\hline
 X_{vp}&(x,x,0,0)&\{1,2\}\\
 X_{qp}&(0,x,x,0)&\{2,3\}\\
 X_{qv}&(0,0,x,x)&\{3,4\}
 \end{array}
\]
The right adjoint of each arrow sums the two indicated
components. The fiber of its counit exchanges those components
and applies \(\Omega\) to each of the others. For an arrow
from the zero category the counit fiber is \(\Omega\).

With \(v\) fixed, the two supports are disjoint, so both mates
in (F) are maps between zero functors. With \(p\) or \(q\)
fixed, the supports meet in one component. The two cross
composites formed with a right adjoint are then identities on
\(\cC\). The twist in (T) for this block is
\(\fib(0\to\id_{\cC})=\Omega\). Each of the two squares
in (R) has the form
\[
\begin{tikzcd}[column sep=large]
 0\ar[r]\ar[d]&\id_{\cC}\ar[d,"\iota"]\\
 \id_{\cC}\ar[r,"\Delta"']&\id_{\cC}\oplus\id_{\cC}.
\end{tikzcd}
\]
Indeed, write \(D_1,D_2\) for the two support embeddings.
In the square at the source of \(D_1\) the right column is
\[
 D_1^RD_2D_2^RD_1\longrightarrow D_1^RD_1 .
\]
The counit of \(D_2\) selects the common component in
the support of \(D_1\), giving \(\iota\). The lower
horizontal arrow is the unit of \(D_1\), the diagonal
\(\Delta\). Interchanging \(D_1,D_2\) gives the other
square. With the common component first, the map
\((\iota,\Delta)\) from the coproduct has matrix
\(\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)\),
so the square is bicartesian. On the entire block the tests
(T) and (D) have zero endpoints. This proves admissibility.

Here \(M:0\to\cC\). The map \(0\to\id_{\cC}\) of
endofunctors of \(X_{vp}=\cC\) becomes invertible after
precomposition with \(M\), although it fails to be
invertible on \(k[0]\). The calculation at \(vp\) in
Lemma~\ref{transpose} requires only that the mate at the
separator \(v\) be invertible, as it is in this example.
\end{example}

\section{Transport on the entire composition diagram}\label{transport}

Applying the local comparison edge by edge would leave a homotopy
to choose for each square of splits. To construct these homotopies
simultaneously, we arrange all crossings on a single line of
\(r\) steps. Each new separator changes the labels
by inclusions. The resulting diagram supplies the homotopies
and their higher simplices, and the local calculation proves
invertibility of its comparison maps.

In the universal diagram \(X\) of \eqref{univend}, insert a singleton at a
slot \(c\in D_E\), just after position \(c\). This gives a diagram on
\(C_E\) defined by
\begin{align*}
 X_c^{\mathrm{ins}}(U)&=X_{\iota_c U},\\
 \iota_c U&=\big((U\cap[1,c])\cup
       \{h+1:h\in U,\ h>c\}\cup\{c,c+1\}\big)\cap[1,r].
\end{align*}
Set \(s_j=j\cup\{r\}\) and \(t_k=\{1\}\cup(k+1)\), where \(k+1=\{h+1:h\in
k\}\). Evaluation at the two extreme slots gives \(X_{s_j}\) and
\(X_{t_k}\). The superscript distinguishes an insertion slot from a cut of
the original diagram.

\subsection{The parameterized ladder}
For the blocks of \(H\), reserve one place for each original
position \(m\), even when the corresponding step is an identity.
As the strand crosses position \(m\), the old separators on
its left keep their indices and those on its right shift by
one. This gives the set \(B_m\) below. For a deletion set
\(I\), add the same cuts \(I\) at every low point. Splitting
a block then gives a pointwise inclusion of paths. A high
point can differ from its low point only at a block end.

Stopping at a separator requires each side to be independent of
deletions on the other. On the left we return to the input cuts
\(j\). On the right we fill in the shifted output cuts from \(k\).
The intermediate decoration \(*\) changes only the right side,
so both endpoint decorations map to it by inclusions.

Let \(Z_E=(0\to *\leftarrow1)^E\). Write \(z=(R,L)\) with
\(L\subseteq R\subseteq E\), ordered by increasing \(R\) and
decreasing \(L\). The coordinates in \(L\) are \(1\), those in
\(R\setminus L\) are \(*\), and the rest are \(0\).
For \(x=(j,H,T,k)\in P_E\) and \(I\subseteq t_T\) define, for
\(1\le m\le r\),
\begin{equation}\label{formula}
\begin{aligned}
 B_m&=(H\cap[1,m-1])\cup\{h+1:h\in H,\ h\ge m\},\\
 d_m&=\max(\{0\}\cup\{\ell\in L:\ell<m\}),\\
 b_m&=\min(\{r\}\cup\{\ell\in R:\ell\ge m\}),\\
 W_m&=\big((I\cup B_m)\setminus[1,d_m]\big)
       \cup(j\cap[1,d_m])\cup\{h+1:h\in k,\ h\ge b_m\},\\
 U_m&=W_m\cup\big(\{m\}\cap(H\cup\{r\})\big).
\end{aligned}
\end{equation}
We take the total fiber of the following family of paths, written in order
of travel.
\begin{align}
 C_{x,z}(I)&:\quad s_j\to U_r\leftarrow W_r\to U_{r-1}
            \leftarrow W_{r-1}\to\cdots\to U_1\leftarrow W_1\to t_k,
            \label{longpath}\\
 D_{x,z}&=\tfib_{I\subseteq t_T} C_{x,z}(I).\label{Dx}
\end{align}
In \eqref{Dx} we evaluate the paths before taking fibers.
For \(r=1\) there is just one pair \(U_1,W_1\).

\paragraph{Why these are paths and ladders.} Write
\(S_{<m}=S\cap[1,m-1]\) and use analogous notation for
the other inequalities. At the two ends we have \(B_r=H\)
and \(B_1=H+1\). Thus \(W_r\supseteq j\) and
\(U_r\supseteq s_j\), while \(d_1=0\) gives \(W_1\subseteq
I\cup(k+1)\subseteq t_k\). At a junction we have
\[
 B_{m+1}\subseteq B_m\cup(\{m\}\cap H),\qquad
 d_m\le d_{m+1},\qquad b_m\le b_{m+1}.
\]
The first and third terms defining \(W_{m+1}\) therefore
lie in \(U_m\). The middle term can change only if \(m\in
L\), in which case \(d_{m+1}=m\). A member of \(j\cap(d_m,m]\)
either equals \(m\), which \(U_m\) supplies, or belongs
to \(H_{<m}\subseteq B_m\) and lies above \(d_m\). This
proves the remaining inclusion \(W_{m+1}\subseteq U_m\).

For fixed decoration the vertices increase with \(j,H,k,I\). The
set \(T\) determines only which deletion sets \(I\) occur. For
\(z\le z'\) we have \(d'_m\le d_m\) and \(b'_m\le b_m\). Every
cut lost from the middle term \(j_{\le d_m}\) lies in \(H_{<m}\)
above \(d'_m\), so the first term recovers it. Thus all vertices
vary monotonically on the poset of allowed parameters.

\paragraph{Coordinates in a block.}
If \(h'<h\) are consecutive in \(H\cup\{0,r\}\), write
\[
 [\ell,u]=[h'+1,h],\qquad s=u-\ell+1 .
\]
This interval consists of \emph{positions}. Its deletion coordinate is
\(\ell\in t_H\). In the enlarged word the enclosing cuts, when present, are
\(\ell-1\) and \(u+1\). The global cut \(u\) corresponds to the local cut
\(s\), and \(\ell\) to the local cut \(1\). Thus a local cut \(i\) has
global position \(\ell-1+i\). For example, when \(r=6,\ H=\{2,5\}\) the
block \([3,5]\) has enclosing cuts \(2,6\) and deletion coordinate \(3\) in
global numbering. The set \(B_m\) is constant on the block. At zero
decoration we have \(W_m=I\cup B_m\), so only \(m=u\) can give \(U_m\ne
W_m\).

The extra coordinates in \(t_T\setminus t_H\) let
us compare different choices of \(H\) on the same cube. Changing the
decoration modifies the path outside the moving block so that it can factor
at a cut.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.04cm,y=1cm,>=Stealth,font=\small]
 \foreach \y/\num in {1.7/6,0/7}{
   \foreach \m in {1,...,\num}{
     \fill[ink!6] (\m-.94,\y-.27) rectangle (\m-.06,\y+.27);}
 }
 \node[anchor=east] at (-.22,1.7) {old blocks};
 \node[anchor=east] at (-.22,0) {moving block};
 \foreach \m in {1,...,6}{
    \node at (\m-.5,1.7) {\(\m\)};
    \pgfmathtruncatemacro{\shiftpos}{\m+(\m>5)}
    \node at (\shiftpos-.5,0) {\(\m\)};}
 \draw[ink,thick] (2,1.30)--(2,2.1) (5,1.30)--(5,2.1)
                    (2,-.4)--(2,.4) (6,-.4)--(6,.4);
 \draw[ink,dashed,->] (2,1.24)--(2,.46);
 \draw[ink,dashed,->] (5,1.24)--(6,.46);
 \fill[accent] (5.5,0) circle (.10);
 \draw[accent,very thick,->] (5.49,-.56)--(2.5,-.56);
 \node[below,accent] at (4,-.61) {cross positions \(3,4,5\)};
 \draw[accent,thick] (3,-.31)--(3,.31) (5,-.31)--(5,.31);
 \node[above,accent] at (3,.32) {\(\ell=3\)};
 \node[above,accent] at (5,.32) {\(u=5\)};
\end{tikzpicture}
\caption{Local and global indices for \(H=\{2,5\}\).
The lower row shows the extra strand at the input of the middle
crossing. The enclosing cuts are now \(2,6\). The local output
and input cuts \(1,3\) are the two interior marks at \(3,5\).}
\label{blockcoordinates}
\end{figure}

\begin{lem}\label{strong}
The maps \eqref{Dx} form a strong transformation on \(P_E\)
from \(X_r^{\mathrm{ins}}v_r\) to \(X_0^{\mathrm{ins}}v_0\),
parameterized by \(Z_E\) with invertible modifications.
Its descent to \(C_E\) is an equivalence.
\end{lem}
\begin{proof}
\emph{The lax transformation.}
For \((x,z)\le(x',z')\), first project to \(I\subseteq t_{T'}\) and then
apply the pointwise inclusions of paths. These follow from \eqref{formula},
using \(j\subseteq H\) wherever the constant region on the left shrinks.
The resulting cell has the form
\begin{equation}\label{laxcell}
 X(t_k\to t_{k'})D_{x,z}\ra D_{x',z'}X(s_j\to s_{j'}).
\end{equation}
To construct these cells simultaneously, write \(P=P_E\times Z_E\),
\(A(x,z)=X_{s_j}\), and \(B(x,z)=X_{t_k}\) for the duration of this proof,
and put \(J=2^{[r]}\). The subposet
\[
 M=\{(x,z,I)\in P\times J : I\subseteq t_T\}
\]
is downward closed. Along an arrow, the deletion set \(I\) can only
grow and \(T\) can only shrink. Pull \(A,B\) back from \(P\),
suppressing the projections. By Lemma~\ref{ladder} the simultaneous
ladder on \(M\) is an object of \(\cL_M(A,B)\). Write \(j_M\) for the
inclusion of \(M\). Lemma~\ref{laxlimits} and \eqref{fixedparam} give
\[
 \cL_M(A,B)\xto{(j_M)_*}
 \cL_{P\times J}(A,B)\simeq
 \Fun(J,\cL_P(A,B)).
\]
On a chain whose last allowed vertex is \(i\), evaluate the ladder
through \(i\), postcompose to the last output, and append terminal
zero objects. Deleting \(i\) gives the shorter list by the same
rule, with the appropriate whiskering if the output changes.

The equivalence on the right uses the constancy of both endpoint diagrams
along \(J\). In the model \eqref{laxpull}, an inclusion \(I\subseteq
I'\) therefore gives a modification over \(P\), and a chain of inclusions
gives a simplex of modifications. Take the total fiber of this
\(J\)-diagram in \(\cL_P(A,B)\). Lemma~\ref{laxlimits} computes the
fiber at each node and retains the cells for changes of endpoints.

At a fixed parameter, each disallowed direction contributes the fiber of
\(y\to0\) with its canonical projection to \(y\). When a parameter arrow
makes one direction disallowed, the comparison in the common Hom comes from
the square
\[
\begin{tikzcd}
 y_0\ar[r]\ar[d]&y_1\ar[d]\\
 y'_0\ar[r]&0 .
\end{tikzcd}
\]
The induced map on fibers is projection to \(y_0\) followed by the left
edge. Iterating over \(t_T\setminus t_{T'}\) gives the prescribed
projection followed by the pointwise ladder. Keeping the projections to all
vertices of the fixed cube makes the comparison independent of the order.
The construction of \eqref{laxcell} thus applies to chains along which all
coordinates change at once.

\smallskip\noindent\emph{A test at one backward step.}
At every stage where \(H\) remains fixed,
an inclusion of paths gives the square
\[
\begin{tikzcd}[row sep=large,column sep=large]
 W_m\ar[r,hook]\ar[d,hook]&U_m\ar[d,hook]\\
 W'_m\ar[r,hook]& U_m\cup W'_m=U'_m .
\end{tikzcd}
\]
If \(W_m=U_m\) or \(W'_m=W_m\), the mate is invertible.
Otherwise the top arrow adds only \(m\). It suffices that
each new cut \(c\in W'_m\setminus W_m\) be separated from
\(m\) by a member of \(W_m\). Indeed, add the cuts one at
a time. At each step the old separator is still present,
so (F) applies, and the mates paste by Lemma~\ref{ladder}.
We use this test only when the displayed union formula
holds, since the formula can fail at a new block endpoint.

\smallskip\noindent\emph{Changes of decoration.}
First consider a cover that adds \(e\) to \(R\). Only the
stages \(m\le e<b_m\) can change, and there \(b'_m=e\). The
new cuts come from \(k\cap[e,b_m)\) by shifting one place
to the right. Since \(e\in E\subseteq H\), the cut \(e+1\)
already belongs to \(B_m\) and lies above \(d_m\). Thus
every genuinely new cut \(c\) satisfies \(m<e+1<c\). The
other kind of cover removes \(e\) from \(L\). The affected
stages have \(d_m=e<m\) and \(d'_m<e\). Any newly released
cut belongs to \((I\cup B_m)\cap(d'_m,e]\). Since \(e\in
j_{\le d_m}\) is already present, such a cut satisfies
\(c<e<m\). In both cases the middle cut belongs to \(W_m\),
so the test gives equivalences before we take total fibers.

Every decoration, including the zero decoration, maps to \((E,\emp)\)
naturally on \(P_E\). For an arrow in \(P_E\), mapping its decorations to
this common value gives a square with invertible transverse sides. Mapping
the zero decoration to the same value gives a second such square. The
transformation just constructed supplies both commutation homotopies. By
two-out-of-three it suffices to check \eqref{laxcell} at zero decoration.

\smallskip\noindent\emph{Changes of the four cut sets.}
We may increase \(k\), decrease \(T\), increase \(H\), and finally increase
\(j\), in that order, since \(H\subseteq H'\subseteq T'\). At zero
decoration only the endpoints depend on \(j,k\), so changing either of
these sets amounts to composing forward maps.

To remove a direction \(w\in t_T\setminus t_H\), let \([\ell,u]\)
be its \(H\)-block, with \(\ell<w\le u\). On the face containing
\(w\), consider the edges in direction \(\ell\). Stages
\(m<\ell\) already contain \(\ell\), the translate of the
old cut \(\ell-1\). For \(\ell\le m<u\) the backward step is
an identity. If \(m\ge u\), then \(m\ge w\), and equality
forces \(m\in I\), again giving an identity step. In all
remaining cases \(\ell<w<m\) and \(w\in W_m\). The test
therefore makes every \(\ell\)-edge an equivalence. Their
fibers form the zero diagram. Taking the \(w\)-fiber last
identifies the total fiber projection with \(\fib(y\to0)\to y\).

\smallskip\noindent\emph{The split inside the long path.}
Add a single cut to \(H\) to obtain \(H'\). By the preceding
paragraph we can project both cubes to \(t_{H'}\). Number the
positions in the divided block locally from \(1\) to \(s=a+b\),
with the new cut at \(a\), and put \(w=a+1\). As in
Figure~\ref{blockcoordinates}, the corresponding global cuts
are \(\ell-1+a\) and \(\ell+a\). Read the pointwise inclusions
from top to bottom in the table below. Each column gives
the cut set used to compute the low and high points in that
region, with the same \(I\subseteq t_{H'}\) throughout.
\[
\begin{array}{c|ccc}
 &m<\ell & \ell\le m\le u &m>u\\ \hline
 \text{initial}&H&H&H\\
 \text{add the shifted cut on the left}&H'&H&H\\
 \text{split the block}&H'&H'&H\\
 \text{add the old-index cut on the right}&H'&H'&H'
\end{array}
\]
All rows have the same endpoints. At a junction where the left
column uses \(H'\) and the right column uses \(H\), the new incoming
high point on the left contains the old one. The forward step
from the low point on the right is therefore still defined.

In a block strictly to the left, the backward step occurs at a cut at most
\(\ell-1\). The shifted boundary \(\ell\) is already present and separates
that step from the new cut farther to the right. In a block strictly to the
right, the backward step occurs beyond \(u\). The cut \(u\) is present and
separates the step from the smaller unshifted cut. Thus (F) gives
invertibility of both exterior changes, including when the new cut already
belongs to \(I\).

To describe the central comparison as a map of squares,
write \(c=\ell-1+a\) in global coordinates. The new cut
in \(B_m\) is \(c\) for \(m>c\) and \(c+1\) for \(m\le
c\). Since \(H\) has no cut strictly between \(\ell-1\)
and \(u\), the set \(I\cap[\ell,u]\) is a subset of
\(\{\ell,c+1\}\). Translate this subset by \(1-\ell\)
to obtain \(I_0\subseteq\{q,w\}\), where
\((q,v,w,p)=(1,a,a+1,s)\). Fix \(I_{\rm out}=I\setminus[\ell,u]\).
The middle two rows have the common exterior set
\[
 A_{\rm out}=I_{\rm out}\cup(H\cap[1,\ell-1])
                    \cup\{h+1:h\in H,\ h\ge u\}.
\]
Each vertex in the central block is the union of \(A_{\rm out}\)
and the translate of the corresponding local entry below. Each
pair lists the high point first and the low point second.
\[
\begin{array}{c|c|c}
 \text{stage}&\text{before the central change}&
                         \text{after the central change}\\ \hline
 u &(I_0p,I_0)&(I_0vp,I_0v)\\
 c<m<u &(I_0,I_0)&(I_0v,I_0v)\\
 c &(I_0,I_0)&(I_0vw,I_0w)\\
 \ell\le m<c &(I_0,I_0)&(I_0w,I_0w)
\end{array}
\]
Some ranges may be empty. Removing simultaneous repetitions
gives the two rows \(\Nn,\Gg\) of \eqref{NG} and the
map between them, even when \(v=q\) or \(w=p\).

To take total fibers we need the exterior factors to be
independent of \(I_0\). In both rows omit the two local
variables from every exterior stage. In the right region
\(m>u\) the separator \(u\) belongs to \(B_m\), so the
omitted cuts are either present already or strictly smaller
than the separator. In the left region \(m<\ell\) both
shifted cuts \(\ell,c+1\) are present already. By the test
these omissions give a pointwise equivalence once we
check that the new paths are defined at the junctions.

If \(u<r\), the low point at the incoming junction is
\[
 I_{\rm out}\cup H_{\le\ell-1}\cup\{u\}\cup(H_{>u}+1)
       \ \subseteq\ A_{\rm out}\cup\{u\}.
\]
If \(u=r\), the same inclusion holds for \(s_j\) since
\(j\subseteq H\). The set on the right lies in both first
high points. At the outgoing junction both last low points
are contained in \(A_{\rm out}\cup\{\ell,c+1\}\).
For \(\ell>1\) this set is exactly the primed high point
at \(\ell-1\), computed with \(I_{\rm out}\). For
\(\ell=1\) it is contained in \(t_k\) since \(H'\subseteq k\)
and \(I_{\rm out}\subseteq t_{H'}\). We can therefore
subdivide the two forward junction arrows through these fixed
sets, giving local input \(p\) and output \(qw\).

The omissions and subdivisions are inclusions natural in \(I_0\)
and in both rows. After evaluation, the exterior factors act by
the same exact whiskerings on both rows. Proposition~\ref{split}
thus gives an equivalence after we take the two local fibers.
Taking the remaining fibers preserves it. Pasting the three
inclusions recovers the original ladder by Lemma~\ref{ladder}.

\smallskip\noindent\emph{Descent.}
Every comparable pair factors into the changes above. For example, as \(T\)
decreases to \(T'\) we still have \(H\subseteq T'\). When \(H\) increases,
the square of parameter arrows compares both rows with their restrictions
to \(t_{H'}\). Two-out-of-three then applies to the original rows. On
longer chains the lax structure identifies the comparison on the long edge
with the pasted comparison. This proves that the transformation is strong
on \(P\). The decoration arrows have identical endpoints, so they give
invertible modifications between strong transformations.

Pass to the underlying \((\infty,1)\)-category, retaining all
one-morphisms, and apply Lemma~\ref{desc}. At \(x_U\) with zero decoration,
each block \([\ell,u]\) needs only its own deletion direction \(\ell\). In
its low and high points, all other deletion positions are either already
present or separated by \(\ell-1\) on the left or \(u+1\) on the right,
whenever that side exists. Omitting them gives pointwise equivalences by
(F).

These omissions define a map of cubes. On the block \([\ell,u]\), replace
\(I\) by \(I\cap\{\ell\}\) in the low and high points. Each resulting point
is contained in the original one. At a junction, the outgoing low point on
the right is contained in the singleton interface, which in turn lies in
the incoming high point on the left. Indeed, the interface contains the
unshifted cuts to the left, the shifted cuts to the right, and both copies
of the junction. The low point has at most the extra shifted junction, and
the high point supplies the unshifted one. Thus the replacement defines a
ladder natural in \(I\). The separation test above makes each backward
square invertible.

Insert the intermediate singleton at each block boundary in the resulting
forward steps. In the local numbering of a block of length \(s=u-\ell+1\),
its two paths after these subdivisions are
\[
 \begin{array}{c|c}
 \ell\notin I & \{s\}\leftarrow\emp\to\{1\}\\
 \ell\in I & \{s\}\to\{1,s\}\leftarrow\{1\}.
 \end{array}
\]
For \(s=1\) the lower path is constant and the ladder is the
counit. Otherwise the ladder is the mate for \(Z(1,s)\). Each
factor now uses only its own coordinate, so taking fibers
one block at a time gives the twists \(T_{s,1}\) composed
from right to left. By (T) their composite is an equivalence.
The decoration comparisons extend this conclusion to every
\(z\). Since the points \(x_U\) detect invertibility after
descent, the descended transformation is an equivalence.
\end{proof}

\subsection{The target of descent}
For \(c\in D_E\) write \(B_c^E:Q_{r+1}\to Q_E^\times\) for restriction
to the fixed blocks with a singleton at \(c\), suppressing the
identity factor \(Q_1\). These are the curried forms of
\(X_c^{\mathrm{ins}}\). Lemma~\ref{strong} gives
\begin{equation}\label{Psi}
 \Psi_E:|NZ_E|\ra
 \Path_{B_r^E,B_0^E}\Map_{\cE}(Q_{r+1},Q_E^\times),
\end{equation}
where \(N\) denotes the nerve. To justify this target, fix \(g:\cM\to\cV\)
in \eqref{univend} and uncurry the equivalence to a transformation of
product-indexed diagrams with input in \(Q_{r+1}\cM\). Both endpoint
diagrams already take values in \(Q_E^\times\cV\). For a pointwise
equivalence the mate of a refinement square is invertible. Indeed,
conjugation reduces it to the comparison of two right adjoints to the same
arrow. Apply this argument one block at a time.

The endpoint functors already preserve the required mate
conditions on input morphisms, and the allowed morphisms form
a full subcategory of each Hom. Thus currying retains the whole
equivalence in the specified diagram category. For an input
arrow \(u\), closure under composition puts both ends of the
naturality comparison over \(u\) in the full Hom of
Definition~\ref{Q}. All its simplices over modifications of \(u\)
lie there, including those over noninvertible modifications.

For a change \(g\mapsto bga\) in \eqref{univend}, precomposition
restricts the inputs and postcomposition by \(b\) preserves
the adjunctions and finite limits used in the construction.
We formed the ladder, zero extension and total fiber in the
end itself. Its projections compute these operations and
supply the comparisons for every string of changes of \(g\).
Descent uses the inverse of \eqref{endmap} with these
parameters, and both whiskerings preserve the full Hom
conditions just verified. Taking the core gives \eqref{Psi}.
This proves interchange with locally exact functors even
when another block varies as a parameter. The individual
paths before totalization need not be equivalences.

\section{Factorization over subdivisions}\label{subdivision}

A cut in \eqref{Psi} has two distinguished decorations.
The value \(0\) restricts the output, while \(1\) allows
the moving strand to stop at the cut. We express the compatibility
of these rules under successive subdivisions by a natural
transformation of diagrams of spaces.

For a single stop \(c\) between \(b\) and \(a\) the two
shorter transports and the direct transport must form a triangle.
\[
\begin{tikzcd}[column sep=large,row sep=large]
 & B_c^E \ar[dr,"{(a,c]}"] &\\
 B_b^E \ar[ur,"{(c,b]}"]\ar[rr,"{(a,b]}"'] && B_a^E
\end{tikzcd}
\]
The edge labels specify the deletion coordinates. The long
edge needs both sets of coordinates, whereas each short edge
depends only on its own set. We construct a line of paths with
this dependence on intervals and specify the parameter changes
under which it is natural. Taking total fibers then preserves
the triangle and its higher analogues.

\subsection{Intervals and parameters}\label{intervalparameters}
Write \(D_F=\{r\}\cup F\cup\{0\}\) in decreasing order, and put
\[
 Z_E(F)=\{(R,L)\in Z_E:F\subseteq L\},\qquad
 \cT_r=\cT(Q_{r+1},\one).
\]
For \(r=0\) take the empty list of blocks, whose product of \(Q\)'s is
\(\one\). The cut, slot, and decoration posets and \(P_E\) are all points.
The sole vertex after insertion is the evaluation of \(Q_1=\one\).

Define an ordinary category \(\cK\). An object \(\lambda\) consists of
\[
 (r,E,F,Z,\zeta),\qquad F\subseteq E\subseteq[r-1],
       \qquad \zeta:Z\longrightarrow Z_E(F),
\]
where we use the convention above at length zero and allow \(Z\) to be
any finite poset. The extra parameters in \(Z\) account for mergers of
different letters of a word. Write \(r_\lambda,E_\lambda,\ldots\) for
these data and put \(D_\lambda=D_{F_\lambda}\). An arrow \(\phi:\lambda\to\mu\)
consists of a translation \(i(c)=d+c\) of the closed interval into
\([0,r_\mu]\) and a functor \(h:Z_\lambda\to Z_\mu\) satisfying
\begin{enumerate}
\item \(i(D_\lambda)\subseteq D_\mu\) and \(i(E_\lambda)\subseteq E_\mu\).
\item In the open interval \((d,d+r_\lambda)\), the decoration
\(\zeta_\mu h\) agrees with the translate of \(\zeta_\lambda\) at old
cuts and is \(0\) at every new cut.
\end{enumerate}
Exterior decorations are unrestricted. In particular, a point interval
maps to a slot. To compose arrows, add the offsets and compose the
parameter maps. A cut introduced at the first step remains at zero
in the second, so the composite again satisfies both conditions.

To see why the second condition refers to the open interval,
embed the last letter of \((1,1,1)\) either via \((2,1)\) or
via the last two letters. Assigning \(0\) to every new internal
cut and \(1\) to every discarded boundary would give \((0,1)\)
and \((1,1)\), respectively. The two answers disagree at
the first cut, which lies outside the last letter. In
\(\cK\) the parameter map records the actual image, with no
constraint on that exterior cut. Formula~\eqref{regions}
will show that the result is independent of its decoration.

We use two functors on \(\cK\).
\begin{equation}\label{slotfunctors}
 \mathsf{Par}(\lambda)=\cl{Z_\lambda}\times\cl{D_\lambda},
 \qquad
 \mathsf{Op}(\lambda)=
 \Map_{\cE}(Q_{r_\lambda+1},Q_{E_\lambda}^\times).
\end{equation}
The first acts by \(h,i\). To define the second, group the
target blocks to the left and right of the interval into
ordered products \(Q_-,Q_+\). Let \(\delta_{\rm in}\)
subdivide the old output blocks at the additional internal
cuts. Then \(B\in\mathsf{Op}(\lambda)\) maps to the composite
\begin{equation}\label{blockinsert}
 Q_{r_\mu+1}\xrightarrow{\delta_{\rm out}}
 Q_-\circ Q_{r_\lambda+1}\circ Q_+
 \xrightarrow{\id\otimes(\delta_{\rm in} B)\otimes\id}
 Q_{E_\mu}^\times .
\end{equation}
The middle block of the first map includes the inserted strand and has weight
one when the interval has length zero. These maps are substitutions on lists
as in Section~\ref{lists}. In a composite we subdivide the old exterior blocks
and concatenate the new ones. The interior subdivisions form a flag, so
Lemma~\ref{block} supplies the structure simplices. In particular, the map takes
\(B_c^{E_\lambda}\) to \(B_{i(c)}^{E_\mu}\) with its restriction comparisons.

\begin{prop}\label{factor}
There is a natural transformation \(\Phi:\mathsf{Par}\to\mathsf{Op}\).
Its value at the vertex \(c\) is \(B_c^{E_\lambda}\),
independent of the decoration parameters. On the object with
\(Z=Z_E(F)\) and the inclusion as decoration map, it gives
\begin{equation}\label{phiflag}
 \Phi_{E,F}:\cl{Z_E(F)}\times\cl{D_F}
     \longrightarrow\Map_{\cE}(Q_{r+1},Q_E^\times).
\end{equation}
For \(r>0\) the long edge is the restriction of \(\Psi_E\) to
this face. The edge \(b\to a\) comes from the interval \((a,b]\)
with its internal decoration via \eqref{blockinsert}. Forgetting
slots restricts the simplex, while imposing zeroes at new
internal cuts restricts the output. At length zero the transformation
is the constant identity with its unit identifications.
\end{prop}

\smallskip\noindent\emph{Two face formulas.}
For \(a<b\) in \(D_F\), let \(E',F'\) be the intersections of
\(E,F\) with \((a,b)\), translated by \(-a\). Write \(\rho\)
for restriction of decorations to these coordinates and \(i\)
for translation of slots by \(a\). Denote the insertion
\eqref{blockinsert} for this interval by \(\mathsf{Ext}_{a,b}\).
For a set \(N\) of new cuts disjoint from \(E\) let
\(\delta_N:Q_E^\times\to Q_{E\cup N}^\times\) subdivide the
output blocks at those cuts. Proposition~\ref{factor} gives
\begin{equation}\label{twofaceformulas}
\begin{aligned}
 \Phi_{E,F}(z,i(-))&\simeq
   \mathsf{Ext}_{a,b}\big(\Phi_{E',F'}(\rho z,-)\big),\\
 \Phi_{E\cup N,F}((z,0_N),-)&\simeq
   \delta_N\circ\Phi_{E,F}(z,-).
\end{aligned}
\end{equation}
In both formulas the decoration ranges over \(\cl{Z_E(F)}\).
The slot variable ranges over the entire simplex \(\cl{D_{F'}}\)
in the first formula and \(\cl{D_F}\) in the second. For
the first formula, start with an object of length \(b-a\)
with parameter poset \(Z_E(F)\) and decoration map \(\rho\).
It maps to the ordinary local object by \(\rho\) and to the
ambient object by \((i,\id)\). The second formula uses the
parameter map \(z\mapsto(z,0_N)\) on the same interval.
When we combine the two changes, restriction of the extended
decoration appends zeroes precisely at the new interior
cuts. Thus either order gives the same parameter map on
the smaller interval. Naturality on the resulting diagrams
in \(\cK\) compares the homotopies in \eqref{twofaceformulas},
even after we forget slots or pass to longer flags.

Composing the two edges of \(b\to c\to a\) to obtain
\(b\to a\) retains \emph{all} deletion coordinates
of \((a,b]\). Restricting to the subedge \(b\to c\)
uses only that edge's own diagram on \((c,b]\).

\subsection{The diagram before taking limits}
By the end formula we must give a point of
\begin{equation}\label{slotend}
 \lim_{(\phi:\lambda\to\mu)\in\Tw(\cK)}
 \Map\big(\cl{Z_\lambda}\times\cl{D_\lambda},\mathsf{Op}(\mu)\big).
\end{equation}
An arrow in the indexing category replaces \(\phi\) by \(\psi\phi\chi\).
The source supplies the parameters and slot labels, and the target
supplies the ambient diagram. For a fixed \(\phi=(i,h)\) put
\[
 P^\phi=P_{E_\mu}\times Z_\lambda,\quad
 A_c^\phi=X^{\rm ins}_{i(c)}v_{i(c)},\qquad
 \cH^\phi_{b,a}=\cL_{P^\phi}(A_b^\phi,A_a^\phi)
       \quad(b\ge a\text{ in }D_\lambda).
\]
The ambient category in the last expression is \(\cT_{r_\mu}\).
The endpoints are constant in \(Z_\lambda\). Use
\(\zeta_\mu h\) for the decoration in \eqref{formula}.

In the twisted arrow category, precomposition by
\(\chi\) pulls back the parameters and selects the
corresponding sublist of slots. The next lemma describes
how postcomposition changes the ambient category and
acts on diagrams and their noninvertible modifications.

\begin{lem}\label{exteriorfunctor}
For an inclusion of intervals \(\psi:\mu\to\nu\) as above, let \(C_-\)
and \(C_+\) denote the products of the exterior composition posets in
the target, with their prescribed cuts. There is a locally exact
two-functor
\begin{equation}\label{extambient}
 \cT_{r_\mu}\longrightarrow
 \Fun_{\rm str}(C_-\times C_+,\cT_{r_\nu}).
\end{equation}
Applying it to diagrams on \(P^\phi\) and evaluating along
\begin{equation}\label{extparameters}
 (x,z)\longmapsto
  \big((x_{\rm in},z),j_-,k_+\big),
 \qquad x=(j,H,T,k)\in P_{E_\nu},
\end{equation}
gives the postcomposition functor on the lax categories, carrying
\(A_c^\phi\) to \(A_c^{\psi\phi}\). It preserves strong cells and
pointwise finite limits in each Hom. The functors compose over flags
and commute with the source restrictions.
\end{lem}
\begin{proof}
A subscript on cut data indicates restriction to the open interval of
the corresponding block followed by subtraction of the left offset.
The additional internal cuts have state \(1111\), so \(x_{\rm in}\)
belongs to \(P_{E_\mu}\). For each slot in the embedded interval,
\(v_{i_\psi(i(c))}\) uses \(j_-\) on the left and \(k_+\) on the right
in the new coordinates. Both boundary cuts remain fixed whenever present.

\smallskip\noindent\emph{One inclusion, at the level of two-functors.}
Write \(H_i=Q_{r_i+1}\) for \(i=\mu,\nu\), and set \(R=Q_+\).
We use two locally exact maps, natural in the indicated arguments,
\[
\begin{aligned}
 p_{\cM}:H_\nu\cM
 &\xrightarrow{\delta_{\rm out}} Q_- H_\mu R\cM
 \longrightarrow\Fun_{\rm str}(C_-,H_\mu R\cM),\\
 q_{\cV}:R\cV&\longrightarrow\Fun_{\rm str}(C_+,\cV).
\end{aligned}
\]
The unlabelled arrows uncurry admissible diagrams. Each arrow of the
left diagram is therefore an allowed \emph{input} morphism for the
middle operation. This avoids applying \(Q_-\) to a lax transformation.

At \(g:\cM\to\cV\), project the source end to the factor indexed by
\(Rg\), and send a functor \(B^{Rg}:H_\mu R\cM\to R\cV\) in that factor to
\[
 Y\longmapsto
 \big[(l,t)\longmapsto
    q_{\cV}\big(B^{Rg}(p_{\cM}(Y)(l))\big)(t)\big].
\]
This formula uses whiskering and cartesian evaluation on
internal Homs. Local exactness in \(Y\) and on the Hom categories
in the variable \(B\) follows from Lemmas~\ref{block}
and~\ref{strongpointwise}. Currying gives a two-functor into
\(\Fun_{\rm str}(C_-\times C_+,\Fun_{\rm le}(H_\nu\cM,\cV))\).

To check the cone condition for these two-functors, take
\(g'\simeq bga\) with \(a:\cM'\to\cM,\ b:\cV\to\cV'\). We suppress
\(l,t\) but retain their entire diagrams. The two routes satisfy
\[
\begin{aligned}
 q_{\cV'} B^{Rg'}p_{\cM'}
 &\simeq q_{\cV'}(Rb) B^{Rg} H_\mu(Ra) p_{\cM'}\\
 &\simeq b\, q_{\cV} B^{Rg} p_{\cM}\, H_\nu(a).
\end{aligned}
\]
The first equivalence uses the source cone pulled back by
\(\Tw(R)\). The second follows from naturality of \(p,q\),
with \(b\) acting pointwise. Both are equivalences of whiskering
functors. For example, a modification \(m:d\to d'\) in the
source first maps to \(q_{\cV}m^{Rg}p_{\cM}\). The same two
equivalences compare this image with the one at \(g'\)
without inverting \(m\). For a chain of arrows in \(\Tw(\cD)\),
we restrict the same cone and the two naturality simplices
to the chain. Since the cartesian internal Hom in the
target commutes with limits, this proves \eqref{extambient}.

Apply the \hyperref[diagonaleval]{parameter evaluation}
of Section~\ref{moving} to the two maps in \eqref{extparameters}.
At each vertex of the universal composition diagram this
inserts the prescribed exterior blocks and carries the
right adjunction of a refinement to that of its image.
In the exterior variables the cells are the mates of
the refinement squares, which are invertible by (F).

\smallskip\noindent\emph{Subdivision on the right.}
Subdividing the left list restricts \(p\) to fewer indices.
On the right the test arrow \(Rg\) itself changes. A subdivision
\(\delta:R\to R'\) gives the cospan in \(\Tw(\cD)\)
\[
\begin{tikzcd}[column sep=large]
 Rg\ar[r]&
 \delta_{\cV}Rg\simeq R'g\,\delta_{\cM}&
 R'g\ar[l].
\end{tikzcd}
\]
At the middle term the input uses \(R\cM\) and the output
uses \(R'\cV\). Using these mixed terms for all subdivisions
at once gives the higher comparisons between the
different orders in which we can enlarge an interval.

\smallskip\noindent\emph{Growth and subdivision in the same step.}
Suppose one inclusion adds a right block of length two and the
next splits this block and adds a singleton. The successive right
exteriors \((2)\) and \((1,1,1)\) have different weights. Appending
the new singleton to the first list brings both lists to the
same weight. On the final interval we can now compare them by
\[
 (2,1)\longrightarrow(1,1,1),\qquad
 Q_2\circ Q_1
 \xrightarrow{\ \delta_{\{1\}}\otimes\id_{Q_1}\ }
 Q_1\circ Q_1\circ Q_1 .
\]
The first arrow is a refinement in \(\Comp(3)\). The corresponding arrow
in the word category \(\cW\) goes in the opposite direction. We keep track
of the position of each factor, including those that represent the unit.

Fix a string \(\lambda_0\to\cdots\to\lambda_n\) in \(\cK\) with
\(n\ge1\). (For a string of length zero use the identity.)
Translate all intervals and cuts into the coordinates of the
final level. Write \([a_i,b_i]\) for the interval at level
\(i\), so \(a_j\le a_i\le b_i\le b_j\) for \(i\le j\). Let
\(L_{ij}\) and \(R_{ij}\) be the ordered products of the \(Q\)'s
for the positions in \((a_j,a_i]\) and \((b_i,b_j]\), respectively.
In both products use the internal cuts of the translated
\(E_{\lambda_j}\). An empty interval contributes \(\one\). For
each subchain \(S=(0=i_0<\cdots<i_h=n)\) form the two lists
\begin{equation}\label{outsideorders}
\begin{aligned}
 L(S)&=L_{i_{h-1}i_h}\circ\cdots\circ L_{i_0i_1},\\
 R(S)&=R_{i_0i_1}\circ\cdots\circ R_{i_{h-1}i_h}.
\end{aligned}
\end{equation}
We prepend new positions on the left and append them on
the right. Both lists are therefore in spatial order, and
every subchain covers the same two exterior intervals.

Order the subchains by reverse inclusion and denote the
resulting poset by \(\cP\). Omitting \(j\) from three
consecutive retained levels \(i,j,k\) gives the maps
\[
 L_{jk}\circ L_{ij}\longrightarrow L_{ik},\qquad
 R_{ij}\circ R_{jk}\longrightarrow R_{ik}.
\]
Write \(E_j\) for the translated cuts at level
\(j\). The source list on the right has internal cuts
\[
  \big(E_j\cap(b_i,b_j)\big)
  \ \cup\ \big(\{b_j\}\cap(b_i,b_k)\big)
  \ \cup\ \big(E_k\cap(b_j,b_k)\big).
\]
The first set survives because \(E_j\subseteq E_k\). An old
endpoint that becomes interior belongs to the translated slot
set at level \(k\), hence to \(F_k\subseteq E_k\). This accounts
for the middle set. All three sets therefore lie in
\(E_k\cap(b_i,b_k)\), so the map on the right is a subdivision.
For the left map use, in order, \(E_k\cap(a_k,a_j)\), the
interior join at \(a_j\) and \(E_j\cap(a_j,a_i)\). Intersecting
with open intervals also covers equal endpoints and the inclusion
of a point. Even a step that adds no positions can subdivide
an earlier exterior, as in \(Q_2\circ\one\to Q_1\circ Q_1\).

For a composite inclusion \(u\) let \(\cP_u\) be the
poset of pairs of subsets of the prescribed final exterior
cuts, ordered by inclusion on each side. Its terminal
object \(f\) uses all those cuts. The preceding calculation
gives a monotone map \(\cP\to\cP_u\) that sends \(S\)
to the cut sets of \eqref{outsideorders}. We now allow
\(S,T\) to be arbitrary objects of \(\cP_u\), with lists
\(L(S),R(S)\) and similarly for \(T\). Lemma~\ref{block}
gives diagrams with maps \(\delta^-_{ST}:L(S)\to L(T)\)
and \(\delta^+_{ST}:R(S)\to R(T)\) for \(S\le T\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,
  arr/.style={->,ink,semithick,shorten <=1pt,shorten >=1pt}]
 \node[ink] at (2.38,2.95) {Right subdivisions};
 \node (a) at (0,2) {\(R_{01}R_{12}R_{23}\)};
 \node (b) at (4.75,2) {\(R_{02}R_{23}\)};
 \node (c) at (0,0) {\(R_{01}R_{13}\)};
 \node (d) at (4.75,0) {\(R_{03}\)};
 \draw[arr] (a)--node[above]{omit \(1\)}(b);
 \draw[arr] (a)--node[right]{omit \(2\)}(c);
 \draw[arr] (b)--(d);
 \draw[arr] (c)--(d);
 \begin{scope}[xshift=8.65cm]
  \node[ink] at (1.7,2.95) {Twisted intervals};
  \foreach \x/\y/\v in {00/2/00,34/2/10,00/0/01,34/0/11,
      17/2/{*0},17/0/{*1},00/1/{0*},34/1/{1*},17/1/{**}}{
    \node[inner sep=2pt] (p\x\y) at ({\x/10},\y) {\(\v\)};}
  \foreach \i/\j in {002/172,002/001,342/172,342/341,
       000/001,000/170,340/170,340/341}{
    \draw[arr] (p\i)--(p\j);}
  \foreach \i in {001,341,172,170}
    \draw[arr,accent] (p\i)--(p171);
 \end{scope}
\end{tikzpicture}
\caption{For three inclusions, the square on the left compares
the two orders of omitting intermediate levels. On the right,
a bit \(0\) retains a level and a bit \(1\) omits it. A star
denotes the interval from \(0\) to \(1\). The central
object compares the full string with the direct inclusion.}
\label{outsidecube}
\end{figure}

\smallskip\noindent\emph{A cone over all subdivisions and all test arrows.}
Write \(u:\mu\to\nu\). Keep \(C_\pm\) at the \emph{final} indices.
Define \(p_{S,\cM}\) by restricting an input \(Y\) to
\(L(S)H_\mu R(S)\cM\), applying the subdivision \(\delta^-_{Sf}\)
on the left and uncurrying the left list. Define \(q_{T,\cV}\) by
applying \(\delta^+_{Tf}\) on the right and uncurrying. For each
\(S\le T\) we have
\[
  p_{T,\cM}\simeq H_\mu(\delta^+_{ST,\cM})p_{S,\cM},
  \qquad q_{S,\cV}\simeq q_{T,\cV}\delta^+_{ST,\cV}.
\]
For the first formula, restrict the same input to the terminal
left list and to the right list \(R(T)\) in either order. The
maps of product indices in Lemma~\ref{block} agree in both
variables simultaneously, so the formula is natural in the
left variable, in \(\cM\), and over the entire poset of lists.

The functor \((S,\cM)\mapsto R(S)\cM\) induces a functor
\[
 \Gamma:\Tw(\cP_u)\times\Tw(\cD)\longrightarrow\Tw(\cD).
\]
Taking twisted arrows preserves products, as one sees
by evaluating a pair of diagrams on a twisted simplex.
At \(([S,T],g)\) write \(g_{ST}=\Gamma([S,T],g)\). The
test arrow and the value on \(B\in\cT_{r_\mu}\) are
\begin{equation}\label{outsideeval}
\begin{aligned}
 g_{ST}&=\delta^+_{ST,\cV}\,R(S)g:
        R(S)\cM\longrightarrow R(T)\cV,\\
 D_{ST}^g(B)&=q_{T,\cV}B^{g_{ST}}p_{S,\cM}.
\end{aligned}
\end{equation}
As before, the second line means that we compose with the
entire left diagram and then evaluate the entire right diagram.

To factor this evaluation into two maps of diagrams on the
product indexing category, put
\[
\begin{aligned}
 \cU_{ST,g}&=\Fun_{\rm le}\big(H_\mu R(S)\cM,R(T)\cV\big),\\
 \cV_g^{\,u}&=\Fun_{\rm str}
     \big(C_-\times C_+,\Fun_{\rm le}(H_\nu\cM,\cV)\big).
\end{aligned}
\]
The second diagram is constant in \([S,T]\). There are maps
\[
  \operatorname{const}(\cT_{r_\mu})
   \longrightarrow \cU_{ST,g}
   \longrightarrow \cV_g^{\,u}.
\]
The first map is the defining cone pulled back by \(\Gamma\).
The second whiskers by \(p_{S,\cM}\) and \(q_{T,\cV}\).
Indeed, for \(S'\le S\le T\le T'\) and \(g'\simeq bga\)
the transition in \(\cU\) sends \(B^{g_{ST}}\) to
\[
 R(T')b\,\delta^+_{TT',\cV}\ B^{g_{ST}}\
 H_\mu\big(\delta^+_{S'S,\cM}\,R(S')a\big).
\]
Whiskering on the outside by \(q_{T',\cV'}\) and
\(p_{S',\cM'}\) gives \(b\,D_{ST}^g(B)\,H_\nu(a)\). The
naturality simplices of the two flags for \(p\) and \(q\)
give this comparison even when the subdivision and the
test arrow change simultaneously, before we pass to cores.

Taking the limit in \(g\) alone gives a map from
\(\cl{\Tw(\cP_u)}\) to the space of two-functors
\eqref{extambient}, since the resulting transformation
is between constant diagrams of two-categories. Its value
at \([f,f]\) is the original one-step functor. Restriction
along \(\Tw(\cP)\to\Tw(\cP_u)\) gives the whole subdivided
cube in Figure~\ref{outsidecube}. In particular, the
center of the square comes from the mixed test arrow
between the full string and the direct inclusion. The
cone thus determines the filling of the four edges.

\smallskip\noindent\emph{Compatibility with composition.}
For composable arrows \(u,v\) concatenate the exterior lists in
spatial order, writing \(S_1*S_2\) for the result. Thus
\[
 L(S_1*S_2)=L(S_2)L(S_1),\qquad R(S_1*S_2)=R(S_1)R(S_2).
\]
Insert a join only when both adjacent lists on that side have
positive weight. The cut calculation above gives an associative
monotone map \(\cP_u\times\cP_v\to\cP_{vu}\). The final exterior
indices for \(vu\) restrict to those of \(u\) and \(v\), since the
cuts at their joins are present. Pull all functors back to these
final indices.

To compose two mixed terms, take
\(g_2=\delta^+_{S_2T_2,\cV}R(S_2)g\) from \(v\) as the
test arrow for \(u\). The resulting test arrow for \(B\) is
\[
 \delta^+_{S_1T_1,R(T_2)\cV}\ R(S_1)g_2
    \simeq g_{S_1*S_2,\,T_1*T_2}.
\]
This equivalence expresses horizontal composition of the two
subdivisions. To obtain the input of \(B\), apply \(p^v_{S_2,\cM}\)
and then apply \(p^u_{S_1,R(S_2)\cM}\) to each resulting
input. On the output apply \(q^u_{T_1,R(T_2)\cV}\), then
\(q^v_{T_2,\cV}\) at every index. By the restriction flags
these composites are \(p^{vu}_{S_1*S_2,\cM}\) and
\(q^{vu}_{T_1*T_2,\cV}\) after pullback. Thus the input subdivision
on the left commutes with the change of test arrow on the right.

\smallskip\noindent\emph{Coherence before taking the end.}
For each inclusion take the terminal interval
\(e_u=[\min,f]\) of \(J_u=\Tw(\cP_u)\). In general \(e_u*e_v\ne e_{vu}\), and the unique arrow
from the concatenation to the terminal interval gives the
composition constraint.

Write \(I=\Tw(\cD)\), let \(\mathfrak V\) be the
\(\infty\)-category of two-categories in a sufficiently large
universe, and put \(\mathfrak W=\Fun(I,\mathfrak V)\).
For \(z=[S,T]\in J_u\) let
\[
 \gamma_{u,z}:I\to I,\quad g\mapsto g_{ST},
 \qquad L_{u,z}Y=Y\gamma_{u,z}\quad(Y\in\mathfrak W).
\]
The subscripts distinguish the reindexing functor \(L_{u,z}\) from
the left exterior list \(L(S)\). Each arrow \(z\to z'\) induces
\(L_{u,z}\to L_{u,z'}\) via \(\Gamma\). Put \(L_u=L_{u,e_u}\). For \(u\) followed by \(v\)
the multiplication is
\begin{equation}\label{testmultiplication}
 L_v L_u\simeq L_{vu,e_u*e_v}\longrightarrow L_{vu}.
\end{equation}
The calculation with test arrows gives the first equivalence.
The second map comes from the unique arrow to \(e_{vu}\).

We describe the higher simplices using flags of partitions into
consecutive groups. Give each arrow of the index category a color.
For each composable string take an operation with output the color
of its composite. The empty string gives an identity. For a left action give
each object a color as well. A string may then start with the color
of its initial object and have the color of its final object as
output. In functor notation such a string acts by
\(L_{u_n}\cdots L_{u_1}Y_0\).

The objects of the category of operators are lists of colors.
A map contracts consecutive sublists by these operations and
projects away unused entries. Recording the successive boundary
maps as in Section~\ref{lists} identifies a simplex with a flag
of groupings, with empty groups allowed for identities. It suffices
to specify contractions and their simplices on flags, compatibly
with restriction and repetition. Indeed, for each final letter
we trace its predecessors back through the flag and then take
the product over the final letters. When every arrow color acts by
the identity functor and multiplication uses the unit identifications,
only strings starting with an object color contribute data.
Their arrows and composition simplices form a diagram on the
index category.

For a string \(u_1,\ldots,u_n\) and a consecutive segment
\((a,b]\), write \(u_{ab}=u_b\cdots u_{a+1}\). At a partition
\(a=i_0<\cdots<i_k=b\) use the interval
\[
 z(i_\bullet)=e_{u_{i_0i_1}}*\cdots*e_{u_{i_{k-1}i_k}}
                   \quad\text{in }J_{u_{ab}} .
\]
Since \(*\) is monotone and the merged factor is terminal,
merging two parts enlarges the interval. A flag of mergers
therefore gives a simplex of \(J_{u_{ab}}\). Applying \(\Gamma\) with
\(g\) variable gives the simplex of reindexings for
\eqref{testmultiplication}. To compare it with iterated reindexing, consider
\[
 \prod_{j=a+1}^b\cP_{u_j}\times\cD\longrightarrow\cD,\qquad
 (S_{a+1},\ldots,S_b,\cM)\longmapsto
 R(S_{a+1})\cdots R(S_b)\cM .
\]
Taking twisted arrows evaluates the test arrows successively.
The composition simplices of endofunctors identify this evaluation
with that for the concatenated list. Each grouping composes the
consecutive sublists of Section~\ref{lists} using the order for
the right exterior in \eqref{outsideorders}. Passing to a subflag restricts these
same simplices.

This calculation also proves compatibility with substitution into
a longer string. Start with arbitrary \(z_j\in J_{u_j}\), concatenate
within each group and enlarge any of the resulting intervals.
Further concatenation carries each enlargement to the corresponding
arrow in the larger interval poset. Thus the flag calculation
applies with the starting intervals as parameters.

For the action we incorporate the parameter change
\eqref{extparameters} so that all formulas use the final indices.
For \(\phi:\lambda\to\mu\) in \(\Tw(\cK)\) put
\[
 \mathfrak B_\mu(g)=
 \Fun_{\rm le}(H_\mu\cM,\cV),\qquad
 Y_\phi(g)=\Lax(P^\phi,\mathfrak B_\mu(g))
                  \quad(g:\cM\to\cV).
\]
For \(t:\phi\to u\phi\chi=\phi'\) put \(L_t=L_u\). Apply the two whiskerings of
\eqref{outsideeval} to \(\mathfrak B_\mu(g_{ST})\), then apply \(\Lax(P^\phi,-)\).
At the new indices \((x,z')\in P^{\phi'}\) pull the parameters back to
\((x_{\rm in},h_\chi z')\). Evaluating the exterior variables at \(j_-,k_+\)
as in Section~\ref{moving} gives
\begin{equation}\label{testaction}
 d_{t,z}:L_{u,z}Y_\phi\longrightarrow Y_{\phi'} .
\end{equation}
No choice of cone on \(\mathfrak B_\mu\) enters this construction.
By the calculation with \(\cU_{ST,g}\) the maps form a transformation
from the diagram of sources on \(J_u\) to the constant target.
Its simplex on \(z_0\to\cdots\to z_k\) therefore carries the reindexing
comparisons on every face. For strong diagrams on \(C_{E_\mu}\)
the same construction uses \(U_-,U_{\rm in},U_+\). It applies as well
to the parameter posets below whenever their restrictions compose.

For a string \(\phi_0\xrightarrow{t_1}\cdots
\xrightarrow{t_n}\phi_n\), write \(Y_i=Y_{\phi_i}\),
\(t_{ab}=t_b\cdots t_{a+1}\) and use \(u_i\) for the
target part of \(t_i\).
In any partition of this string, the groups already applied to
the object color form a prefix. Write \(z_{ab}^0\) for the concatenation
of the original intervals on \((a,b]\), initially the \(e_{u_i}\).
For the groups in the remaining suffix, let \(z^\pi_{an}\)
denote the concatenation of their terminal intervals.
The contraction associated to the partition \(\pi\) is
\[
 L_{u_{an},z^0_{an}}L_{u_{0a},z^0_{0a}}Y_0
 \longrightarrow L_{u_{an},z^0_{an}}Y_a
 \longrightarrow L_{u_{an},z^\pi_{an}}Y_a .
\]
The first map applies \(d_{t_{0a},z^0_{0a}}\) at the test arrow for the suffix.
The second is induced by \(z^0_{an}\to z^\pi_{an}\). An empty segment acts by the
identity. For the next contraction, regard the current groups as
letters. If the object absorbs \((a,b]\) at this stage, the
comparison with direct contraction uses
\[
 z^0_{0b}=z^0_{0a}*z^0_{ab}\longrightarrow
               z^0_{0a}*z^\pi_{ab}
\]
and the cone \eqref{testaction} on this arrow. The source of \(d\)
varies covariantly and the target is fixed, which determines the
direction of the comparison.

Fix a flag of contractions and order its subflags with the same
two ends by inclusion. Each subflag determines a partition of
the absorbed prefix. At each stage record the groups about to be
absorbed as they stand \emph{before} the contraction. Append these
groups to the ones already recorded, retaining all boundaries
between them, and concatenate their terminal intervals.

Inserting a stage can only coarsen the recorded partition. The
inserted stage absorbs groups of the preceding partition unchanged.
The next stage absorbs unions of the remaining groups of that
partition, and the later stages are unaffected. We thus get a
functor from the subflag poset to \(J_{u_{0a}}\), where \(a\) is
the final length of the absorbed prefix. If the starting intervals
vary, keep them on unchanged letters and use the subdivision
arrows on contracted groups. On the suffix each subflag records
the successive mergers leading to the prescribed partition.

We can now compare all these maps with the domain fixed.
Write \(w(A)\) for the interval recorded by a subflag \(A\),
put \(K=L_{u_{an},z^\pi_{an}}\) and let \(K_0=L_{u_{an},z^0_{an}}\). Taking the initial groups as letters
gives the following string over the subflag poset
\[
 \begin{aligned}
 K_0 L_{u_{0a},z^0_{0a}}Y_0
 &\longrightarrow K L_{u_{0a},z^0_{0a}}Y_0
 \longrightarrow K L_{u_{0a},w(A)}Y_0\\
 &\xrightarrow{\ K d_{t_{0a},w(A)}\ } K Y_a .
 \end{aligned}
\]
The first two arrows come from the suffix subdivision and
\(w(\min)\to w(A)\), respectively. By \eqref{testaction} the last arrow is a map
of diagrams. Its composite with the first two gives a cube in
the mapping space between the constant ends. At the least subflag
the suffix map and the action occur in the reverse order from
the contraction above. The naturality square of \(K_0\to K\)
compares the two orders over the entire poset. For successive
changes of suffix, evaluating the string of reindexings on the
action arrow gives all these squares with their interchange
comparisons.

For three arrows ending at the object color, a flag with two
intermediate stages gives a square of subflags. Both routes
compare direct action with action in three stages.
Applying \eqref{testaction} to the square compares the routes
and supplies the diagonal.

In general each intermediate stage gives one direction of the
cube. Omitting that stage yields the cube for the shortened flag.
Retaining it yields the product of the cubes for the two flags
on either side. On this face we concatenate the earlier record
with the record for the groups still present at the retained
stage. To identify this operation with composition, we examine
how the two kinds of contraction act on the whiskerings.

Enlarging an interval uses the simplex of \eqref{testaction} over
\(J_u\), or the corresponding reindexing on the suffix.
Absorbing the first group of the suffix composes the two
whiskerings. Before any enlargement, the composite is
\(d\) at the concatenation by the calculation with
\(p^{vu},q^{vu}\).

To paste both kinds of contraction along a flag, work at the
final test arrow \(g\) and pull the exterior indices back
to the final list. For a fixed tuple \(z_i=[S_i,T_i]\) put \(M_n=\cM,\ V_n=\cV\) and
\[
 M_{i-1}=R(S_i)M_i,\qquad V_{i-1}=R(T_i)V_i .
\]
At exterior indices \(l_i,t_i'\) the two strings of whiskerings are
\[
 \begin{aligned}
 H_n M_n&\longrightarrow H_{n-1}M_{n-1}
       \longrightarrow\cdots\longrightarrow H_0M_0,\\
 V_0&\longrightarrow V_1\longrightarrow\cdots\longrightarrow V_n .
 \end{aligned}
\]
Here \(H_i\) denotes the functor at the \(i\)-th ambient interval.
The input arrows are \(p_{S_i,M_i}(-)(l_i)\) and the output arrows are \(q_{T_i,V_i}(-)(t_i')\).
Regard both strings as diagrams in the exterior variables.
Between any two retained levels, the long arrows give the
restriction flags for the concatenated lists by Lemma~\ref{block}.

As the intervals enlarge, the sources \(M_i\) vary contravariantly
and the targets \(V_i\) covariantly. The identities for \(p_S,q_T\)
preceding \eqref{outsideeval} describe the induced maps of strings.
On each subinterval we subdivide from the smaller cut set to
the larger on the relevant side, then evaluate at the final
indices. Along a flag the cut sets on each side are nested in
this order. The simplices of Lemma~\ref{block} therefore give maps
of the entire strings, even when a later arrow subdivides an
earlier exterior.

Whisker the variable middle functor by these strings. Cutting
them at level \(a\) applies the prefix at the test arrow for
the suffix. Taking long arrows across that level applies the
concatenated string. Both are faces of the composition diagram
with the middle functor retained.

For a flag of mergers, begin with the finest grouping. Take
long arrows within each merged group and apply the subdivision
maps at the retained levels. At each such level the index is
the concatenation over the corresponding suffix. Deleting a
level composes the subdivisions by inclusion of cut sets, so
restriction of the flag commutes with taking long arrows.
The same reasoning applies to a cut through the object color,
where the maps are the whiskerings of these strings.

Thus on a product face we compose at the required stage and
use naturality for the subdivisions of the suffix. On an
intersection of faces we cut the same strings at every required
stage. Functoriality of whiskering on the full internal Homs
includes modifications in this calculation. For the exterior
variables, evaluation by \eqref{extparameters} composes successive restrictions
by intersection and addition of offsets. Empty groups contribute
identity strings. This supplies the simplices on flags for the
action of \eqref{testmultiplication}.

\smallskip\noindent\emph{Passing from the action to the end.}
Write \(\Delta:\mathfrak V\to\mathfrak W\) for the constant
diagram functor. For any object \(D\) of \(\mathfrak V\)
apply \(\Map_{\mathfrak W}(\Delta D,-)\).
A transition sends a cone \(b:\Delta D\to Y_\phi\) to
\[
 \Delta D=L_u\Delta D\xrightarrow{L_u b}
 L_uY_\phi\xrightarrow{d_{t,e_u}}Y_{\phi'} .
\]
For a string of transitions insert \(b\) in the object position
of each action simplex. Reindexing and multiplication both act
on \(\Delta D\) by the identity. For two transitions the comparison
with their composite comes from naturality of \eqref{testmultiplication} at \(b\)
and the action simplex for \(e_u*e_v\to e_{vu}\).

On a segment \((a,b]\) let \(P_{ab}\) be the poset of subchains
containing both ends, ordered by inclusion. The resulting family
of maps on cones is
\[
 (\pi,b_0)\longmapsto
 d_{t_{ab},z(\pi)}\,L_{u_{ab},z(\pi)}b_0,\qquad
 b_0:\Delta D\to Y_a .
\]
Here \(z\) reverses the order on \(P_{ab}\), so we use
\(\lvert N P_{ab}^{\op}\rvert\simeq\lvert N P_{ab}\rvert\)
by reversing the flags and their barycentric coordinates.
This is natural for all order-preserving maps of the
posets. On the face containing a level \(c\), the interval
is the concatenation for \((a,c]\) and \((c,b]\), and
cutting the whiskering strings at \(c\) gives composition
of the two corresponding families. With several required
levels we use the product-face identifications just proved.
The opposite face uses the shorter string. For a monotone
map of ordinals take the image of the subchain, so that
either occurrence of a repeated level retains its image.
The lists between equal levels are empty.

These are the subchain cubes of \cite[Definitions~1.1.5.1 and~1.1.5.5]{HTT}, with composition given
by union of subchains. We use the Segal nerve to retain the
identifications on product faces without imposing strict
equalities.

Put \(\mathcal A=\Fun(\mathfrak V^{\op},\cS)\) and let
\(V_m=\Fun(\langle m\rangle,\mathcal A)^\simeq\).
A map from the nerve of \(\Tw(\cK)\) to \(V_\bullet\)
is a point of the limit of \(V_m\) over the opposite of
the category of simplices of that nerve. This follows by
expressing the nerve as the colimit of its simplices.
For a flag of restrictions
\[
 \sigma_0\longrightarrow\cdots\longrightarrow\sigma_k,
 \qquad \sigma_j=\sigma_{j-1}\alpha_j ,
 \qquad \alpha_j:\langle n_j\rangle\to\langle n_{j-1}\rangle ,
\]
the cone requires a \(k\)-simplex in \(V_{n_k}\). Trace the endpoints
of each edge of the spine of \(\sigma_k\) back to \(\sigma_0\).
The intervening levels in \(\sigma_j\) map to a subchain of \(\sigma_0\),
which we denote by \(\pi_j\). As the subchains \(\pi_j\) decrease by inclusion,
the intervals \(z(\pi_j)\) form an increasing flag. Evaluating the
family of maps on cones along this flag gives a \(k\)-simplex
of arrows in \(\mathcal A\) with fixed endpoints for each edge of
the final spine. A collapsed interval contributes the constant
identity. Form the Segal composition diagram retaining this spine.

The last face involves the long arrows of this diagram.
Over the first \(k\) vertices, each intervening level of
\(\sigma_{k-1}\) belongs to every \(\pi_j\). The comparison on each
segment is therefore the product-face identification for those
levels over the entire flag. Successive last faces give nested
sets of cuts. Cut the two strings of whiskerings at the union
of these sets and take their simultaneous composition diagram.
By the calculation on intersections of product faces, restricting
this diagram gives the comparison for each shorter sequence of
last faces.

An inner face restricts the flag of intervals. For the first
face take the image of the new initial string and regard its
composite arrows as letters. Their intervals are the factors
of \(z(\pi_1)\). Unused ends drop out and repeated levels insert
identity strings. The Segal equivalence with the spine retained
remains an equivalence on diagrams indexed by any of these flags,
so the construction gives the cone with its face identifications
for families of spines as well. Here we use only composition along
a given spine. We draw no conclusion about fillers for a
prescribed sphere in a mapping space.

By the limit adjunction, \(\lim_I Y_\phi\) represents the value of the
diagram at each index. Full faithfulness of Yoneda thus gives
a diagram in \(\mathfrak V\). The description by squares and cotensors
shows that lax functor categories commute with limits in the
target, so its values are \(\Lax(P^\phi,\cT_{r_\mu})\).

The arrow \([f,f]\to e_u\) identifies each transition with the one-step
formula of the lemma. Concatenating these arrows and then mapping
to the terminal intervals gives the identifications on every
subchain. To compare with Figure~\ref{outsidecube}, let \(F_\pi\)
denote the final cut sets concatenated over the groups of \(\pi\).
If \(\pi\) refines \(\sigma\), then \([F_\pi,F_\sigma]\) and \(z(\pi)\) both
map to \(z(\sigma)\). Indeed, the left endpoint of the target is
contained in the left endpoint of \(z(\pi)\) and its right endpoint is \(F_\sigma\).
These arrows form a diagram in \(J_u\) over the whole flag,
comparing the central mixed term in the figure with the construction
using terminal intervals even when the finest list already has cuts.

Source restrictions on parameters and slots commute with
each test arrow and with both strings of whiskerings. They
therefore preserve the structure simplices constructed before
taking limits. The pointwise calculation above gives preservation
of the indicated finite limits on Homs.
\end{proof}

\subsection{One subdivided path for every slot}
We first work with the allowed deletion sets, before extending
by zero. Write \(s=r_\lambda\) and use the source positions
\((a,b]=\{a+1,\ldots,b\}\), translated by \(i\) at the target. Put
\begin{equation}\label{allowedintervals}
 M^\phi_{b,a}=\{(x,z,I)\in P^\phi\times 2^{(a,b]}:
                      i(I)\subseteq t_T(x)\},\qquad
 M^\phi=M^\phi_{s,0}.
\end{equation}
Here \(t_T(x)\) is the target deletion set in \eqref{formula}. At
length zero put \(M^\phi=P^\phi\). The projection from \(M^\phi\)
to \(M^\phi_{b,a}\) has a section that inserts the empty set outside
the interval. The composite in the opposite order maps to the
identity over \(P^\phi\). By Lemma~\ref{retractpull}, pullback on
the lax Homs between the specified endpoints is fully faithful.

Use target coordinates and write \(r=r_\mu\).
For every decoration, insert vertices at all
integer junctions of the path. Set \(V_r=s_j,\
V_0=t_k\) for \(r>0\). For \(0<m<r\) put
\begin{equation}\label{allinterfaces}
 V_m=
 \begin{cases}
 W_{m+1},&m\notin R,\\
 W_{m+1}\cup\iota_m v_m(x),&m\in R .
 \end{cases}
\end{equation}
Here \(m\in R\) implies \(m\in E_\mu\). Even a cut
marked \(*\) needs the extra vertex. A decoration
\(1\) can map to \(*\), and reverting at \(*\) to
\(W_{m+1}\) could lose part of the singleton interface.

We check \(W_{m+1}\subseteq V_m\subseteq U_m\) and monotonicity.
The case \(m\notin R\) uses the forward step in \eqref{longpath}.
For \(m\in R\) we have
\[
 \iota_m v_m(x)=(j\cap[1,m])\cup
                      \{h+1:h\in k,\ h\ge m\}.
\]
Indeed, \(m\in E_\mu\subseteq j\subseteq k\) gives both copies
of the junction. We restore the cuts of \(j\) through \(d_m\)
to \(W_m\). Those strictly between \(d_m\) and \(m\) belong to
\(B_m\), and \(U_m\) contains \(m\). Since \(b_m=m\), all the
shifted cuts on the right are present, proving the upper bound.

If \(m\in L\), then \(d_{m+1}=m\), so the left part of \(W_{m+1}\)
is exactly \(j\cap[1,m]\). Every remaining position comes from
\(I\subseteq t_T\) or from the shifted part of \(H\) or \(k\).
It has the form \(h+1\) with \(h\ge m\) in \(k\), since
\(T,H\subseteq k\). Hence \(V_m=\iota_m v_m(x)\) at a full
junction. Both \(W_{m+1}\) and \(\iota_mv_m\) are monotone
wherever they occur. Since a cut can enter \(R\) but cannot
leave it, the change of cases only adds a summand to the union
and preserves monotonicity. Each unit interval now has the form
\begin{equation}\label{unitpath}
 V_m\longrightarrow U_m\longleftarrow W_m\longrightarrow V_{m-1}.
\end{equation}
Only forward arrows have been subdivided.

For any two full endpoints \(a'<b'\), allowing \(0,r\), restrict
\(x,E_\mu,R,L\) to the open interval and \(I\) to \((a',b']\).
Use the subscript \({\rm loc}\) after translation by \(-a'\).
For \(a'<m\le b'\) the formula is
\begin{equation}\label{regions}
 W_m=(j\cap[1,a'])\cup(a'+W^{\rm loc}_{m-a'})
                \cup\{h+1:h\in k,\ h\ge b'\}.
\end{equation}
Since every nonextreme endpoint is full, the predecessor and
successor tests in \eqref{formula} give \(d_m=a'+d^{\rm loc}_{m-a'}\)
and \(b_m=a'+b^{\rm loc}_{m-a'}\). Through \(a'\) we replace
the deletion and block choices by \(j\). Beyond \(b'\) the
shifted \(k\)-cuts already contain all contributions from \(I\)
and \(B_m\), since \(H,T\subseteq k\). On \((a',b']\) the
translated block and decoration formulas agree. The first local
deletion position is always allowed because its global
predecessor is either zero or \(a'\in T\). The last local high
point can add the cut \(b'\) because \(b'=r\) or \(b'\in H\).
This proves the formula for the lows and highs. For internal
interfaces use \eqref{allinterfaces}, and at the two ends use
the full-junction calculation. Thus the segment between slots
\(i(b)\) and \(i(a)\) depends only on the deletion coordinates
of \((a,b]\), even when it contains further full slots.

For fixed \(\phi\), pull the line between \(i(s)\) and
\(i(0)\) back to \(M^\phi\) with deletion set \(i(I)\)
and empty exterior coordinates. The segment between \(i(b)\)
and \(i(a)\) is the pullback of a diagram on \(M^\phi_{b,a}\).
At length zero take the single specified vertex. We
evaluate these lines compatibly over \(\Tw(\cK)\).

\smallskip\noindent\emph{Choosing adjunctions on the entire line.}
Put \(\mathcal A_\phi=\Lax(M^\phi,\cT_{r_\mu})\). Let \(G_\phi\)
be the space of zigzags of shape \eqref{unitpath} repeated
\(s\) times in \(\mathcal A_\phi\), with each left-pointing
arrow admitting a right adjoint. We take the core to retain all
identifications of zigzags. A point of \(\widetilde G_\phi\)
also specifies these adjunctions and a \(3s\)-simplex in the
underlying category. Its spine is identified with the steps in
order of travel, using the chosen right adjoints for the
backward steps. At \(s=0\) both spaces record a single vertex.

For \(\phi\to\psi\phi\chi\) select the contiguous subline
determined by \(i_\chi\). The map to the old allowed poset is
\[
 (x,z,I)\longmapsto (x_{\rm in},h_\chi(z),i_\chi(I)).
\]
The first retained position is allowed because its predecessor
is zero or a fixed endpoint. At later positions, restricting
\(T\) preserves the test on the predecessor. Pull back along
this map and apply the exterior evaluation of
Lemma~\ref{exteriorfunctor} at \(j_-,k_+\). On the simplex take
the face corresponding to the entire subline. These transitions
preserve the adjunctions and commute with forgetting the lift.

We construct the cone of oriented lines before taking adjoints.
Precomposition selects a contiguous subline, retaining even the
junctions that cease to be marked slots. Postcomposition fixes new
internal cuts at state \(1111\) with decoration \(0\). The local
sets \(R,L\) therefore stay unchanged, and \eqref{regions} identifies
each low, high and intermediate vertex with the corresponding
exterior evaluation. Since the maps are inclusions of cut sets,
these identifications hold on the product of the parameter poset
and the entire oriented line. For nested intervals, we recover the
cuts outside the smaller interval by taking the union of the two
left portions of \(j\) and, on the right, the union of the two shifted
portions of \(k\). These are precisely the exterior portions for
the direct inclusion, and the translations on the middle part add.

To check coherence after evaluation in \(\cT_{r_\mu}\),
substitute \(B=X_U\) in \eqref{outsideeval}. Its value at
\(g_{ST}\) on an input \(Y_S\) is \(g_{ST}((Y_S)_U)\). Restriction
of the output to \(f\) composes \(\delta^+_{Tf}\delta^+_{ST}\)
to \(\delta^+_{Sf}\). Thus for every mixed term we evaluate
the original input at the cut set in \eqref{regions} and apply
\(g\). This calculation is natural in \(U\), including on
refinement arrows, and uses the same restriction flags over
the whole product of subdivision posets. It gives a point of
\(\lim_{\Tw(\cK)}G_\phi\) with the specified slot vertices.

The forgetful map \(\widetilde G_\phi\to G_\phi\) is an equivalence.
By Lemma~\ref{ladder} the space of choices of adjunctions over
the oriented line is contractible. For each such choice the Segal
condition gives a contractible space of simplices with the identified
spine. Both forgetful maps commute with the transitions above.
Their limit therefore has contractible fiber over the given point,
even when we retain the identifications at slot vertices. Restrict
a lift to the face spanned by \(V_{i(c)}\) for \(c\in D_\lambda\).
Its edge \(b\to a\) lies in the essential image of pullback
from \(M^\phi_{b,a}\). Indeed, we can evaluate the segment first
on the smaller poset, since restriction preserves both the
adjunctions and the composite. Skipping a slot takes a face of
the simplex and keeps the intervening factors in the composite.

\subsection{Composition and lifting of the interval diagrams}
Comparing a composite with a total fiber requires the projections
of the limit cones. We specify the categories in which we
lift the interval diagrams so as to retain these projections.

For a single deletion coordinate we take the
fiber of a map \(D_0\to D_1\). To retain the
projection, we keep the entire pullback square
\[
\begin{tikzcd}[row sep=large,column sep=large]
 \fib(D_0\to D_1)\ar[r]\ar[d]&D_0\ar[d]\\
 0\ar[r]&D_1
\end{tikzcd}
\qquad
\begin{tikzcd}[row sep=large,column sep=large]
 \bot\ar[r]\ar[d]&0\ar[d]\\
 *\ar[r]&1 .
\end{tikzcd}
\]
The diagram on the right labels the undeleted entry by
\(0\) and the zero object by \(*\). When we change intervals,
we may need to compare the entries at \(\bot\) and \(0\).
The arrow between these vertices gives the comparison.

Fix \(\phi\) and abbreviate \(P=P^\phi\),
\(\cH_{b,a}=\cH^\phi_{b,a}\). Use the three shapes
\[
  \mathbf 2=(0\to1),\qquad J=(0\to1\leftarrow *),\qquad
  \widehat J=J^{\triangleleft}
\]
and denote the added initial vertex by \(\bot\).
For a shape \(K\) in this list let the ambient Hom from \(b\) to \(a\)
be \(\Fun(K^{[s]},\cH_{b,a})\). For the allowed shape use instead
the lax Hom on \(M^\phi\), with the two endpoints pulled back
from \(P\).

\smallskip\noindent\emph{Keeping track of the labels.}
For a product shape let \(\mathcal A\) be the underlying
\(\infty\)-category of \(\Lax(P\times K^{[s]},\cT_{r_\mu})\).
Pull the objects \(A_c^\phi\) back from \(P\). Before
passage to cores, \eqref{fixedparam} gives the Hom
categories above. Applying the same calculation to
composable strings shows that composition is pointwise
in \(K^{[s]}\). For the allowed shape use the
underlying category of \(\Lax(M^\phi,\cT_{r_\mu})\).

Slot labels distinguish different occurrences of the same object.
For a weakly decreasing list \(\sigma=(c_0,\ldots,c_n)\) in \(D_\lambda\), start with the space
\[
  W(\sigma)=
  \Fun(\langle n\rangle,\mathcal A)^\simeq
      \times_{(\mathcal A^\simeq)^{n+1}}
       \{(A^\phi_{c_0},\ldots,A^\phi_{c_n})\}.
\]
The map to the base is vertex evaluation. Restrict \(W(\sigma)\)
to the union of components on which each successive edge
lies in the designated full Hom subcategory below. By the
Segal condition this space is the product of the cores of
the successive Hom subcategories. Closure under composition
makes the restriction compatible with faces, and the
presence of identities gives compatibility with degeneracies.

Taking the coproduct over all lists in each degree gives a
Segal space over the discrete simplicial space \(ND_\lambda\),
with contractible fiber over each vertex. A slot diagram is
a section in simplicial spaces. Expressing the base as a
colimit of its simplices identifies the space of sections
with the limit of the restricted \(W(\sigma)\) over the opposite
of the simplex category of \(ND_\lambda\). Before we impose
the Hom conditions, the simplicial space is the pullback
\[
 ND_\lambda
  \times_{\operatorname{cosk}_0(\mathcal A^\simeq)}
            N_{\rm Rezk}\mathcal A .
\]
Here the zero-coskeleton has \(n\)-th space
\((\mathcal A^\simeq)^{n+1}\) and the first map specifies the
vertices. By the adjunction for the zero-coskeleton a section
is a functor \(D_\lambda\to\mathcal A\) with one identification
for each labeled vertex. All occurrences of a label use the
same identification, even if different labels name the same object.

Put \(B=(a,b]\). We use four types of Hom, each with its own restriction.
\begin{enumerate}
\item[\(\mathrm{I}\)] On \(M^\phi\) use the essential image of the
lax Hom on \(M^\phi_{b,a}\) under pullback.
\item[\(\mathrm{II}\)] On \(\mathbf 2^{[s]}\) use diagrams pulled back
from \(\mathbf 2^B\) that are zero off \(M^\phi_{b,a}\) on
\(P\times\mathbf 2^B\).
\item[\(\mathrm{III}\)] On \(J^{[s]}\) use diagrams pulled back from
\(J^B\) satisfying \(\mathrm{II}\) on ordinary entries and zero
on every tuple with at least one star in \(B\).
\item[\(\mathrm{IV}\)] On \(\widehat J^{[s]}\) use diagrams pulled
back from \(\widehat J^B\) restricting to \(\mathrm{III}\), with
a limit cone in each coordinate of \(B\) for every fixed choice
of the other coordinates.
\end{enumerate}
In each case pullback specifies an essential image. For each of
the three product shapes, projection to \(B\) induces a fully
faithful pullback. Indeed, the omitted factor has contractible
groupoid completion. Currying in that variable reduces the claim
to full faithfulness of the constant diagram functor, which
follows by taking the limit of a constant diagram. For \(b=a\)
the interval is empty, so these conditions prescribe a constant
diagram on the auxiliary coordinates and allow the identity.

\begin{lem}\label{fourmodels}
The restrictions
\begin{equation}\label{restrictionlevels}
  \mathrm{I}\ \longleftarrow\ \mathrm{II}\
  \longleftarrow\ \mathrm{III}\ \longleftarrow\ \mathrm{IV}
\end{equation}
induce equivalences on spaces of slot diagrams, naturally
over \(\Tw(\cK)\). Evaluating a lift in \(\mathrm{IV}\) at
the tuple of cone vertices gives a compatible diagram of
slots in the underlying category of \(\Lax(P,\cT_{r_\mu})\).
\end{lem}
\begin{proof}
\emph{Composition.} For \(b\ge c\ge a\), the coordinate sets
\(B_1=(c,b]\), \(B_2=(a,c]\) partition \(B=(a,b]\).
On allowed subsets there is an isomorphism
\[
 M^\phi_{b,a}\ \xrightarrow{\sim}\
 M^\phi_{b,c}\times_P M^\phi_{c,a},\qquad
 I\longmapsto (I\cap B_1,I\cap B_2)
\]
over \(P\), with inverse union. Pull the two transformations back
along these projections, compose on \(M^\phi_{b,a}\), and pull
back to \(M^\phi\). This gives the ambient composite and proves
closure in \(\mathrm I\). The three product shapes have the same
coordinate decomposition, so composition preserves dependence
on \(B\) alone. For \(\mathrm{II}\) a disallowed tuple makes
at least one of the two factors zero at that node of \(P\).
For \(\mathrm{III}\) a star in \(B\) has the same effect.
Composition with zero gives zero by separate exactness.

In \(\mathrm{IV}\) only one factor depends on a given
coordinate. By exactness, whiskering its limit cone by the
value of the other factor preserves the cone even when
other coordinates are fixed at \(\bot\). Separate exactness
of composition thus suffices for all four conditions.

\smallskip\noindent\emph{Restriction on one Hom.}
In each of the four cases, fully faithful pullback
identifies the full subcategory on the interval coordinates
with the corresponding subcategory on all coordinates.
For the first restriction the diagram of shapes is
\[
\begin{tikzcd}[row sep=large,column sep=huge]
 M^\phi\ar[r,hook]\ar[d,"I\mapsto I\cap B"']&
 P\times\mathbf 2^{[s]}\ar[d,"I\mapsto I\cap B"]\\
 M^\phi_{b,a}\ar[r,hook]&P\times\mathbf 2^B .
\end{tikzcd}
\]
The square commutes, although the top row may exclude deletions
outside \(B\) that the bottom row does not detect. It therefore
suffices to check restriction along the bottom row. This inclusion
is a sieve because the available cuts \(T\) shrink and \(I\)
grows. By Lemma~\ref{laxlimits}, extension by zero is fully
faithful on the lax Hom and identifies it with the subcategory
defined by \(\mathrm{II}\) on the bottom row. This comparison
includes maps between diagrams with their cells over arrows in \(P\).

In the stable category \(\cH_{b,a}\) the second restriction on
\(B\) is along \(\mathbf 2^B\subseteq J^B\). No ordinary tuple
maps to a tuple containing a star. Pointwise left Kan extension
therefore assigns the initial value zero to each tuple containing
a star and retains the ordinary entries. Its counit is an
equivalence precisely on diagrams with these zero values, so it
inverts restriction on \(\mathrm{III}\), including on modifications.

Finally, restriction from \(\widehat J^B\) to \(J^B\) is an equivalence on the
subcategory of coordinatewise limit cones. In one coordinate this is the equivalence
\begin{equation}\label{coneprojection}
 \Fun(J^{\triangleleft},\cV)_{\rm lim}
       \xrightarrow{\ \sim\ }\Fun(J,\cV)
\end{equation}
for a category \(\cV\) with finite limits. The inverse is
right Kan extension. For several coordinates, extend in one
coordinate at a time. Each right Kan extension preserves
the preceding cone conditions because limits commute.
Equivalently, at a tuple with cone vertices in \(B_0\subseteq B\),
take the limit over \(J^{B_0}\) with the other entries fixed.
Indeed the comma category for the right Kan extension is the
product of \(J\) in the cone positions and undercategories
\(v/J\) in the ordinary or star positions \(v\). The latter have
initial objects. Conversely, if the coordinate cones are limits,
successively replacing each cone entry by its limit shows that
the unit to this right Kan extension is an equivalence at every
tuple. The projections are the arrows of this single extension.

All three functors restrict ambient diagrams along
maps of posets and hence preserve the composition
simplices. The equivalences on Homs induce equivalences
on the products for each string and therefore on
the limits defining slot diagrams. We can thus
check the inverse extensions one Hom at a time.

\smallskip\noindent\emph{The functors on the index.}
For an arrow \(\phi\to\psi\phi\chi\), first
restrict the slots and parameters along \(\chi\).
If the interval translation is \(i_\chi\), pull
back tuples on the full shapes along the map
\begin{equation}\label{pad}
 \nu\longmapsto i_{\chi!}\nu,\qquad
 (i_{\chi!}\nu)_m=
 \begin{cases}
 \nu_l&m=i_\chi(l),\\
 0&m\text{ outside the translated interval}.
 \end{cases}
\end{equation}
Use this map for all three product shapes and for allowed subsets. Then
apply Lemma~\ref{exteriorfunctor} to \(\psi\) with the same tuple. On an
allowed poset combine \eqref{extparameters} with the tuple in \eqref{pad}.

Here \(0\) denotes the undeleted entry, including in \(J\) and
\(\widehat J\). For any retained edge with coordinate set \(B'\)
in the new source, the old edge has coordinate set \(B=i_\chi(B')\).
Consequently
\[
  (i_{\chi!}\nu)|_B=(i_\chi|_{B'})_*(\nu|_{B'}),
\]
where the right side simply renames the coordinates. This change
also preserves the allowed regions. An interior deletion position
is allowed if and only if its predecessor belongs to \(T\).
The first predecessor is zero or a fixed endpoint in \(T\). At
later positions, restriction to \(x_{\rm in}\) preserves the
test, including the state \(1111\) at new cuts. Thus, writing
\(T_{\rm in}\) for the corresponding part of \(x\), we have
\[
  i_\psi i_\phi i_\chi(I)\subseteq t_T
    \quad\Longleftrightarrow\quad
  i_\phi i_\chi(I)\subseteq t_{T_{\rm in}} .
\]
This covers the empty set and point intervals as well.

Projection to interval coordinates therefore commutes
with padding, which preserves disallowed entries and stars
on the retained edge. The postcomposition functor preserves
zeroes and finite limits in each Hom. For \(\mathrm{IV}\)
we can hold all other entries fixed because the exterior
indices \(j_-,k_+\) are independent of the tuple. Thus
the four conditions persist. The three restriction squares
commute because each coordinate inclusion preserves
\(0\) and the allowed region pulls back as above. Along
a chain the tuple maps compose strictly by adding offsets
and inserting zeroes. Their independence of the exterior
and decoration parameters makes them commute with the
entire flag in Lemma~\ref{exteriorfunctor}. This gives
the diagram of restrictions over \(\Tw(\cK)\) before
we choose any inverse in \eqref{restrictionlevels}.

\smallskip\noindent\emph{Evaluation at the cone.}
The map \eqref{pad} need not preserve the all-\(\bot\) tuple.
Write \(s'\) for the new source length. The arrow
\[
       \bot^{[s]}\longrightarrow i_{\chi!}\big(\bot^{[s']}\big)
\]
is the identity on the coordinates of every retained edge.
It evaluates to an equivalence on each such edge because
the diagram is pulled back from those coordinates. In fact,
the comparison extends to the entire retained slot simplex.
With endpoints constant, an arrow of tuples gives a
modification on each edge by \eqref{fixedparam}. On composable
strings, pointwise composition gives the successive
modifications together with their composition simplex. When
all the modifications are invertible, this yields a path
of slot diagrams with fixed labels. For nested intervals
the analogous arrows form a chain in the original
\(\widehat J^{[s]}\). At each step another set of omitted
coordinates becomes \(0\). Every face is the chain for the
corresponding subflag, and evaluation on each surviving edge
gives a simplex of equivalences. This proves naturality.
\end{proof}

For example, retain positions \(2,3\) in a line of length four,
then only position \(2\). The arrows above the tuples show which
positions change. The lower rows record the effect on two edges.
\[
\begin{tikzcd}[row sep=small,column sep=large]
 (\bot,\bot,\bot,\bot)
   \ar[r,"{1,4}"]&
 (0,\bot,\bot,0)\ar[r,"3"]&
 (0,\bot,0,0)\\[3pt]
 D_{\{2\}}(\bot)\ar[r,"\sim"]&
 D_{\{2\}}(\bot)\ar[r,"\sim"]&D_{\{2\}}(\bot)\\
 D_{\{2,3\}}(\bot,\bot)\ar[r,"\sim"]&
 D_{\{2,3\}}(\bot,\bot)\ar[r,"\mathrm{pr}"]&
 D_{\{2,3\}}(\bot,0)
\end{tikzcd}
\]
Here \(D_B\) denotes the diagram for the edge with coordinates
\(B\). Only the first edge survives both restrictions. The last
projection in the bottom row need not be invertible.

\subsection{Taking the fibers and descending}
\begin{proof}[Proof of Proposition~\ref{factor}]
The line \eqref{unitpath} over \eqref{allowedintervals}
defines a point in the limit of the diagram \(\mathrm{I}\) by
\eqref{regions} and the restriction calculation above. By
Lemma~\ref{fourmodels}, the space of lifts of this point to
the limit for \(\mathrm{IV}\), including the identification
of the lift, is contractible. Evaluating at the cone vertices
gives the total fiber of the diagram for each slot interval,
with the zero extensions of Lemma~\ref{strong}. For any
subdivision, the projections determine the limit comparison
\begin{equation}\label{Fubini}
 \tfib_{I_1,\ldots,I_h}\big(C_1(I_1)\cdots C_h(I_h)\big)
 \simeq(\tfib_{I_1} C_1)\cdots(\tfib_{I_h} C_h).
\end{equation}
To project the composite on the right to a tuple, compose the
projections of the factors to their respective subtuples and
then contract the subdivided forward steps. This evaluates
the composition simplex of \(\mathrm{IV}\) on the arrow from
the cone vertices to that tuple. For three or more intervals
we use the corresponding simplex on the whole string. The
inner face that deletes a slot is ambient composition, so we
need no separate choice of orientation for a partition poset.

\smallskip\noindent\emph{Which edges are strong?}
Consider \(b>a\), set \(a'=i(a)\), \(b'=i(b)\), and let
\(E'=(E_\mu\cap(a',b'))-a'\). Take the local block of length
\(b'-a'\) with its \emph{entire} set \(E'\) of interior cuts,
including any cuts introduced by \(\phi\). Restrict \(x\) to
the open interval and pull the local decoration back along
\(Z_\lambda\to Z_{E'}\). More explicitly take the object
\[
  (b-a,E',\emp,Z_\lambda,\operatorname{res}(\zeta_\mu h))
\]
of \(\cK\), translating the restricted decoration by
\(-a'\). Translation by \(a'\) and the original parameter
map \(h\) give an arrow to \(\mu\) because both ends are
slots and we retain all interior cuts. We need not extend
local decorations to arbitrary parameters of \(\mu\). By
\eqref{regions} the oriented line of this block with
exterior indices \(j_-,k_+\) is the retained line. The
allowed deletion tests agree, including the test at \(a'+1\).
Lemma~\ref{exteriorfunctor} therefore carries the local
evaluation to the edge before extension and preserves its
backward adjunctions. Extension by zero agrees on both
sides because the allowed regions coincide. The fibers
agree by local exactness. Lemma~\ref{strong} now shows that
the edge is strong on \(P^\phi\), with invertible modifications
in the decoration variable. The same holds for identity
edges. Since the full subcategory of strong transformations
retains all their invertible modifications, the entire
slot diagram restricts to strong transformations.

\smallskip\noindent\emph{Simultaneous descent.}
Let \(\cV_\mu\) be the underlying \(\infty\)-category of
\(\cT_{r_\mu}\). For each \(\phi\) take the space of
\(D_\lambda\)-diagrams in
\[
  D_{E_\mu}\times
  \Fun\big(P_{E_\mu},\Fun(Z_\lambda,\cV_\mu)\big)
\]
with vertex \(c\) identified with \((i(c),A_c^\phi)\).
We have constructed a point of the limit of these spaces.
The corresponding spaces on \(C_{E_\mu}\) have vertices
\((i(c),X_{i(c)}^{\rm ins})\), constant in \(Z_\lambda\).
Lemma~\ref{desc}, applied to the spaces of strings with
these vertices, shows that the map from the latter spaces
to the former is an equivalence. The map uses the
arrow \(v_{i(b)}\to v_{i(a)}\) on each edge \(b\to a\).

For precomposition this map commutes with restriction of labels
and parameters. For postcomposition \(u:\mu\to\nu\) split
\(U\in C_{E_\nu}\) into its left, middle and right parts.
The relevant square of indices, with the slot \(c\) unchanged
and the decoration parameter suppressed, is
\[
\begin{tikzcd}[row sep=large,column sep=3.9cm]
 D_\lambda\times P_{E_\nu}
   \ar[r,"{(c,x)\mapsto(j_-,c,x_{\rm in},k_+)}"]
   \ar[d,"v_{i_u i(c)}"']&
 C_-\times D_\lambda\times P_{E_\mu}\times C_+
   \ar[d,"{\id\times v_{i(c)}\times\id}"]\\
 C_{E_\nu}\ar[r,"{U\mapsto(U_-,U_{\rm in},U_+)}"']&
 C_-\times C_{E_\mu}\times C_+ .
\end{tikzcd}
\]
Here \(U_{\rm in}\) may satisfy additional cut conditions.
The square commutes because the left portion of every retained
\(v\) uses \(j\), the right portion uses \(k\), and the
middle portion follows the defining rule for \(v\) with
translated indices. This equality holds on the entire product
of posets, including arrows that change both the slot and
the cut data. For nested intervals the three projections
iterate by restriction. Evaluating with the functors of
Lemma~\ref{exteriorfunctor} thus gives a map of diagrams on
\(\Tw(\cK)\). Taking the limit of the preceding equivalences
descends the point together with all its higher comparisons.

\smallskip\noindent\emph{From diagrams to operations.}
At a diagonal point \(x_U\) all \(v\)'s equal \(U\), so the
descended edge at \(U\) is the local equivalence of
Lemma~\ref{strong} with its exterior blocks fixed. Evaluation at
all \(U\) detects equivalences. The decoration arrows at slot
vertices are identities. After forgetting the labels in
\(D_{E_\mu}\), the descended diagram thus factors through
\(\Fun(C_{E_\mu},\cV_\mu)^\simeq\).
Every vertex is the image of \(B_{i(c)}^{E_\mu}\) under
\eqref{coreinclusion}. This inclusion identifies a union of
components. Hence for fixed \(\phi\) the space of lifts to
\(\mathsf{Op}(\mu)\) is contractible.

\smallskip\noindent\emph{Naturality of the inclusion of operations.}
To lift the descended diagrams simultaneously, we must show that
\eqref{coreinclusion} respects the target transitions. This amounts to
identifying the comparisons in the end with those for horizontal
composition in \eqref{blockinsert}.

Fix \(u:\mu\to\nu\), put \(J=Q_{E_\mu}^\times\), and represent
\(\beta:H_\mu\to J\) by a functor
\(\bar\beta:\cD\times\langle1\rangle\to\cD\).
In the end formula its value on a test arrow \(g\) is the
arrow from \(H_\mu\cM\) to \(J\cV\) given by
\begin{equation}\label{crossedge}
 \Tw(\cD)\xrightarrow{(-,[0,1])}
 \Tw(\cD\times\langle1\rangle)
 \xrightarrow{\Tw(\bar\beta)}\Tw(\cD).
\end{equation}
On a twisted simplex the transformation is evaluated at \(0\)
on the source half and at \(1\) on the target half.
With the two boundaries fixed, these arrows form the cone
in the mapping-space end. This is the evaluation map of
\cite[Proposition~5.1]{GHN}, which also applies to a space of transformations.

Precomposing \eqref{crossedge} with \(\Gamma\) gives two presentations of the
middle arrow at \(z=[S,T]\),
\[
 J(g_{ST})\,\beta_{R(S)\cM}
   \ \simeq\ \beta^{g_{ST}}\
   \simeq\ \beta_{R(T)\cV}\,H_\mu(g_{ST}).
\]
The two equivalences come from the triangles of the naturality
square at \(g_{ST}\). To compare them along a flag, take the functor
\begin{equation}\label{crossflag}
 \cP_u\times\cD\times\langle1\rangle\to\cD,\qquad
 (S,\cM,i)\longmapsto\bar\beta(R(S)\cM,i).
\end{equation}
Taking twisted arrows and fixing \([0,1]\) recovers the mixed
test and provides the diagonal factorizations simultaneously.

After uncurrying \(J\), evaluation at \(U_{\rm in}\) implements
the restriction \(\delta_{\rm in}\). Whisker the input by \(p_{S,\cM}(-)(U_-)\)
and evaluate the output by \(q_{T,\cV}(-)(U_+)\). At \(z=[f,f]\) we recover
\eqref{blockinsert} evaluated at \(g,U\). For arbitrary \(z\) the comparison
with the final list uses the natural cospan in \(J_u\)
\[
       [S,T]\longrightarrow [S,f]\longleftarrow[f,f].
\]
The left leg subdivides the right output by \(\delta^+_{Tf}\) and the
right leg uses the input subdivision \(H_\mu(\delta^+_{Sf})\). The identities
for \(p,q\) in Lemma~\ref{exteriorfunctor} absorb both subdivisions, leaving
the naturality square of \(\beta\) for the right subdivision.
At an identity test this square compares \(J(\delta^+_{Sf})\beta_{R(S)\cM}\) with
\(\beta_{R(f)\cM}H_\mu(\delta^+_{Sf})\). For arbitrary \(g\) we evaluate the same square
together with \(g\) by \eqref{crossflag}.

Monotonicity of \([S,T]\mapsto[S,f]\) makes the cospan natural. At the
terminal interval its left leg is the identity, so the comparison
uses the same arrow \([f,f]\to e_u\) as the action on cones.

Along a string, the intervals on either side of the inclusion
need not form a chain. Two distinct diagonal intervals, for
instance, are incomparable in the twisted arrow poset.
We compare them on a common subdivision of the flag simplex.

Consider strings in \(\cK\times\langle1\rangle\), with \(\mathsf{Op}\) in row \(0\)
and the target of \eqref{coreinclusion} in row \(1\). On a segment
crossing from one row to the other, apply the inclusion at the
source and then the target transition. As in the Segal cone of
Lemma~\ref{exteriorfunctor}, fix a segment of the final spine with
successive groupings \(\pi_j\). In each grouping assign to a
group with composite \(u\) the interval
\[
  [f_u,f_u]\quad\text{if the group ends in row }0,
  \qquad e_u\quad\text{if it ends in row }1 ,
\]
where \(f_u\) is its final list. Concatenation gives an interval
\([S_j,T_j]\) in the poset for the whole segment. The first choice computes ordinary
list substitution after uncurrying. The second computes the
action on cones.

For a flag indexed by \(\langle k\rangle\) the following formula defines
a functor from \(\Tw(\langle k\rangle)\) to the twisted interval poset of
the segment.
\begin{equation}\label{flaghull}
 [i,j]\longmapsto
 z_{ij}=[S_i\cap S_j,T_j]
       =\left[\bigcap_{i\le l\le j} S_l,\,
              \bigcup_{i\le l\le j} T_l\right].
\end{equation}
The unions and intersections are componentwise. The exterior cut
calculation shows that the \(T_l\) increase. To compute the left
endpoint, follow a cut from the stage at which it first appears.
It persists as long as it separates two groups of positive length
on that side. If the groups merge in row \(0\), the exterior cut
calculation keeps the cut in the final list. Further mergers
in that row preserve all such internal cuts.

A cut can therefore disappear only when it lies inside a group
ending in row \(1\). The left endpoint of that group's interval
is the empty cut set.
Every subsequent group containing the cut still has it in its
interior and ends in row \(1\), so the cut cannot reappear.
This proves the intersection formula even if a step merely
subdivides an earlier exterior. The expression over all levels
shows monotonicity on twisted intervals. The expression in
terms of the endpoints gives compatibility with every ordinal
map, including omissions and repetitions.

Evaluate \eqref{crossflag} on these intervals for the whole exterior,
using the two whiskerings of \eqref{outsideeval} and restriction to \(U_{\rm in}\).
In detail, take twisted arrows, fix \([0,1]\) in the transformation
variable and evaluate the resulting cone. This defines a map
from the twisted subdivision of the flag simplex to the space
of maps from operations to uncurried diagrams, with the operation
and the final indices still variable.

In row \(0\) the concatenated final lists \(F_j\) increase along
the flag. After uncurrying, \eqref{flaghull} gives \([F_i,F_j]\). On an edge
we obtain
\[
 [F_i,F_i]\longrightarrow[F_i,F_j]\longleftarrow[F_j,F_j].
\]
This cospan evaluates the naturality square of the variable
operation on the subdivision \(R(F_i)\to R(F_j)\) by \eqref{crossedge}.
For the full flag we evaluate \((j,\cM,l)\mapsto\bar\beta(R(F_j)\cM,l)\)
since \([i,j]\mapsto [F_i,F_j]\) is the twisted arrow functor of the flag
of lists. On a simplex of nested intervals
\([i_0,j_0]\subseteq\cdots\subseteq[i_h,j_h]\) the evaluation reads the string
\[
  (i_h,0),\ldots,(i_0,0), (j_0,1),\ldots,(j_h,1)
\]
in the list and transformation variables, with the two halves
of the test simplex in the \(\cD\)-variable. Composition within
either half gives the restriction flag on that side of \(\beta\),
while composition across the middle gives the mixed evaluation.
Both are faces of a single evaluation simplex, even when indices
coincide. On the left and in the old inputs the restrictions
are the flags of \eqref{delta}. Together these give the horizontal
composition simplices of Section~\ref{lists} with variable entry \(\beta\).

In row \(1\) the intervals are nested, hence \(z_{ij}=z(\pi_j)\).
The family on cones thus pulls back along the target projection
of the twisted subdivision. On realizations the subdivision
identification sends \([i,j]\) to the midpoint of the vertices
\(i,j\) and the projection sends it to \(j\). Affine interpolation
between these maps on each simplex of nested intervals is natural
in all ordinal maps. We interpolate in the parameter simplex
before evaluation. Each segment lying in one row retains that
row's diagram, and the preceding identifications compare the
diagrams across rows.

At every level retained throughout the flag, \eqref{flaghull} commutes
with cutting the string. Indeed, concatenation translates cuts
on disjoint open intervals and adds fixed joins. It therefore
preserves intersections and unions over nonempty families, even
when we cut at several levels at once. Pulling \eqref{crossflag} back
along the concatenation evaluates the successive right factors.
By Lemma~\ref{exteriorfunctor} the input and output strings split at the
retained levels, giving the last-face comparisons and their
restrictions to intersections.

For the other faces and the degeneracies, use the endpoint
formula in \eqref{flaghull}. The midpoint comparison commutes with
restriction to each segment and hence applies to their product.
This constructs the Segal cone on strings in the product category
and proves naturality, including under source restriction.

The natural inclusion is objectwise a union of components.
Mapping out of the source parameters preserves this monomorphism.
The space of lifts of the descended point is the limit of the
objectwise fibers. By the vertex test each fiber is nonempty,
hence contractible, so the limit is contractible as well.
Passing to the groupoid completion of \(Z_\lambda\times D_\lambda\) gives
the required point of \eqref{slotend}.

For \(\phi=\id_\lambda\) and the two extreme slots,
contracting the added forward steps of \eqref{unitpath}
recovers \eqref{longpath} and hence \(\Psi_E\) with
its specified endpoints. The inclusion of an interval
gives the subedge formula. Keeping the interval fixed
and dropping source slots gives the face rule, while
setting extra cuts to zero restricts the output. At
length zero the string consists of the specified single vertex.
Let \(\cK_0\subseteq\cK\) be the full subcategory of length
zero. Over every object of \(\Tw(\cK_0)\) the four spaces of
slot diagrams are contractible when we retain the vertex
identification. The specified vertex is the evaluation of the
identity of \(\one\). It is constant in all parameters, with
identity restriction flags. Hence the identification with the
unit holds in the limit over \(\Tw(\cK_0)\), giving a single
natural homotopy on \(\cK_0\). We use this relative statement
at every separate mark in Section~\ref{sectionconstruction}.
\end{proof}

\begin{example}[A subedge and a composite]\label{shortedge}
Let \(r=2,\ E=F=\{1\}\) and suppose that on three strands only the
finest category \(C=\Perf(k)\) is nonzero. All refinements
have right adjoints. Both rank-two squares are zero because
they are endomorphism diagrams of zero categories. The
length-three twist is the equivalence \(0\to0\), and the
elementary twists are \(\fib(0\to\id_C)=\Omega\id_C\).
The other tests are vacuous. With the full decoration
the two low points are \(W_2=\{1\}\cup(I\cap\{2\})\) and
\(W_1=\{2\}\cup(I\cap\{1\})\). Thus the long deletion
square and the two short diagrams for \(2\to1\to0\) are
\[
\begin{tikzcd}[row sep=small,column sep=large]
 0\ar[r]\ar[d]&0\ar[d]\\
 0\ar[r]&\id_C
\end{tikzcd}
\qquad
\begin{tikzcd}[row sep=small,column sep=large]
 0\ar[r,"{2\to1}"]&\id_C\\
 0\ar[r,"{1\to0}"]&\id_C .
\end{tikzcd}
\]
The long total fiber is \(\Omega^2\id_C\). Each short edge
has total fiber \(\Omega\id_C\).

Restricting the long square to an undeleted face gives the zero
diagram. A short edge comes from its own subpath. Forgetting
the middle slot composes the two short edges by \eqref{Fubini}.
\end{example}

\section{The multiplicative section}\label{sectionconstruction}

For a single operation \(\alpha\in A_r\), applying \(\alpha\) to
the equivalence of diagrams in \eqref{Psi} with no separators
gives a path. Multiplicativity compares this path with the
one that crosses the factors of a product in succession.

The decoration of a cut depends on its origin. Subdividing
an input leaves the crossing uninterrupted, whereas multiplying
outputs joins paths that already stop at the common boundary.
These rules assign decorations \(0\) and \(1\), respectively.
To compare the paths along every chain of word maps, we form
an end. Replacing each index by a contractible space of
decorations and positions gives a diagram whose transitions
come from maps of finite posets. Restricting Proposition~\ref{factor}
to this diagram supplies the required point of the end.

\begin{thm}\label{sectionthm}
The semigroup \(A\) of \eqref{oper} admits a map \(S:A\to PA\)
and a homotopy \(pS\simeq\id_A\) of semigroup maps. On the letter
\(r\), the path of \(S(\alpha)\) is \(\alpha\Psi_\emp\).
\end{thm}

\subsection{The limit defining the section}
\begin{proof}[Proof of Theorem~\ref{sectionthm}]
A stop requires decoration \(1\), but the path may skip a cut
carrying \(1\). We therefore track two sets of cuts, those
available as slots and those whose decorations must remain full.
With these two sets we can define the transition maps of the
parameter spaces by ordinary functors between finite posets.

Let \(\cI=\Tw(\cW)\). Its arrows have the form
\[
 f:\aaW\to\bbW\quad\longmapsto\quad
 gfh:\aaW'\xto{h}\aaW\xto{f}\bbW\xto{g}\bbW' .
\]
Pull back the category of pairs from Section~\ref{pathmodel} to \(\cI\)
along the target functor and write \(\pi':\cB\to\cI\) for the resulting
projection. An object \(d=(f,\tau)\) consists of a word map \(f\) and a
cell of the line of \(\bbW\). An arrow \(t:d\to d'\) specifies, in addition
to \(h,g\), an incidence \(\tau\to g^*\tau'\). Write \(w_d=w_\tau(\bbW)\).
Each arrow then induces a marked quotient \(w(t):w_d\to w_{d'}\), even when
a merger absorbs a singleton.

By the end formula \cite[Proposition~5.1]{GHN} and the right Kan
extension formula of Section~\ref{pathmodel},
\begin{align}
 \Map_{\sg}(A,PA)
 &\simeq\lim_{f\in\cI}\Map(A(\aaW),PA(\bbW))\notag\\
 &\simeq\lim_{d\in\cB}\cY(d),&
 \cY(d)&=\Map(A(\aaW),H_A(\bbW,\tau)).
 \label{sectionend}
\end{align}
We orient twisted arrows as in \eqref{univend}. The first
equivalence follows from fullness of the Segal subcategory.
To check the second at the level of limits, write \(s_0,t_0\)
for the source and target projections from \(\cI\),
with \(s_0\) taking values in \(\cW^{\op}\). Let
\(k:\cB\to\cB_{\cW}\) denote the other projection. The square
\[
\begin{tikzcd}
 \cB\ar[r,"k"]\ar[d,"\pi'"']&\cB_{\cW}\ar[d,"\pi"]\\
 \cI\ar[r,"t_0"']&\cW
\end{tikzcd}
\]
is a pullback of cartesian fibrations. The comparison
\(t_0^*\Ran_\pi H_A\to\Ran_{\pi'}k^*H_A\) is an equivalence
because the initial fibers in the two comma categories are
the same line. The evaluation cone of \(PA\) then induces
\[
 \Map(A(s_0-),PA(t_0-))\longrightarrow\Ran_{\pi'}\cY .
\]
On each fiber \(s_0\) is fixed, and mapping out of its value under
\(A\) preserves limits. Thus this map is also an equivalence. On
arrows the comparison precomposes by \(A(h)\) and postcomposes
by the map of cospans for \(g\) and the given incidence. Since
the comparison comes from the evaluation cone, this description
holds for composable arrows as well. Taking the limit over \(\cI\)
and composing right Kan extensions proves \eqref{sectionend}.

\subsection{A diagram of maps before applying operations}
For each output letter \(J\) of \(\bbW\), let \(E_J\) be the set of
boundaries between its input letters, measured from the left endpoint of
\(J\). Put \(E(f)=\coprod_J E_J\), distinguishing occurrences even when the
weights agree. Define a shape \(\theta_d\) from \(\aaW\) to \(w_d\) as in
Section~\ref{lists}. Keep the fibers of \(f\) and assign the empty fiber to
a separate marked singleton. Increasing the weight of an active letter
leaves its input fiber unchanged. On boundaries the map of shapes is \(q_p\) of
\eqref{markedboundaries} followed by the boundary injection of \(f\).
The square there gives the identity of shapes
\[
 \theta_{d'}=w(t)\theta_d h .
\]
In particular, absorbing a singleton adjoins an empty list to an
interval, and discarding an end restricts to the surviving sublist.
This identity also holds for a map to the empty word, where \(q_p\)
takes both boundaries to the boundary selected by \(f\). Define
\begin{equation}\label{rops}
 \cR(d)=\prod_{j\in w_d}
 \Map_{\cE}\left(Q_{(w_d)_j},
                   \bigotimes_{i\in(\theta_d)_j}Q_{a_i}\right).
\end{equation}
Let \(\mathsf{List}\to\mathsf{Sh}\) be the category of lists
over shapes from Section~\ref{lists}. We have two functors to
lists, \(Q(\aaW)\) contravariant via \(h\) and \(Q(w_d)\) covariant
via \(w(t)\). Applying the mapping-space functor gives a diagram
over the corresponding diagram of discrete mapping spaces of
shapes. The identity of shapes above gives a point \(\theta\)
of the latter diagram. Pulling back along this point in
\(\Fun(\cB,\cS)\) gives \eqref{rops} by \eqref{listmap}. On each
new fiber the transition composes the following arrows in \(\cE\)
\begin{equation}\label{compsub}
 \delta_{w(t)}\,,\qquad \bigotimes_j R_j\,,\qquad
 \bigotimes_i\delta_{h,i},
\end{equation}
where \(R_j\) is the old component and the indices range over that fiber
alone. The last map acts on the old inputs. For longer chains we use the
mapping-space functor on lists. The formula includes the case \(Q_1=\one\).

Define \(\cR_0(d)\) by a homotopy pullback. Identify each unmarked
component with the ordinary restriction \(\delta_{E_J}\) and a separate
singleton with \(\id_{\one}\). Equivalently, project to the product over
these constrained letters and take the fiber at the specified tuple.

To impose these constraints on diagrams, consider the consecutive
list of predecessors of a target letter under \(w(t)\). An
unmarked letter has only unmarked predecessors, and a separate
target mark must come from the same separate singleton. Thus
the constrained outputs in \eqref{compsub} depend only on the
constrained source factors. For a string, pull each retained
output back through the successive boundary injections, keeping
all its predecessors at every level. Shortening a string
concatenates the corresponding lists of predecessors, while
repeating a level leaves its list unchanged. Restrict the
mapping-space construction for lists to each such fiber and take
the product over the retained outputs. This gives a diagram of
constrained factors and a projection from \(\cR\). In particular,
we can first constrain only the unmarked factors to obtain
\(\cR_{\rm side}\) and then impose the singleton condition.

On these fibers all prescribed maps are ordinary subdivisions
or the identity of the unit. The restriction flags of
Lemma~\ref{block} give a section of the projected diagram, so we
can take the indicated fibers in \(\Fun(\cB,\cS)\). For an active
letter \(J\) of length \(s\) the resulting value is
\[
 \cR_0(d)\simeq\Map_{\cE}(Q_{s+1},Q_{E_J}^\times).
\]
For a separate singleton the value is contractible.

There is a natural map \(\cR_0\to\cY\). At
\(\alpha=(\alpha_i)_i\in A(\aaW)\), its ordinary value is
\(A(f)(\alpha)\) and its marked word has entries
\[
 \left(\bigotimes_{i\in(\theta_d)_j}\alpha_i\right) R_j .
\]
The specified identifications give the two side identifications in
\eqref{cellvalue} and the value \(u\) at a separate mark. To check
naturality, apply the last substitution of \eqref{compsub} before
evaluation. This replaces each old \(\alpha_i\) by the corresponding
component of \(A(h)(\alpha')\). The first substitution then multiplies the
old entries along \(w(t)\). On unmarked letters this is ordinary
composition along \(g\).

To check naturality in the parameters, work in
\(\mathsf{List}\). Write \(U(\aaW)\) for the
corresponding list of units. For \(t:d\to d'\) the
two evaluations are the two parenthesizations of
\[
\begin{tikzcd}[column sep=large]
 U(\aaW')\ar[r,"\alpha'"]&
 Q(\aaW')\ar[r,"Q(h)"]&
 Q(\aaW)\ar[r,"R"]&
 Q(w_d)\ar[r,"Q(w(t))"]& Q(w_{d'}).
\end{tikzcd}
\]
To recover operations, factor the composite through the
coCartesian arrow of unit lists over its shape. For a chain
of arrows replace \(Q(h)\) by the string of input arrows
in reverse order and \(Q(w(t))\) by the string of output
arrows in forward order. Composing over all subintervals
of this string gives the required comparisons. The equivalence
on spines in Section~\ref{lists} and the coCartesian
factorization are equivalences of spaces with the input
arrows retained. They therefore apply as \(R\) and \(\alpha'\)
vary and are compatible with restriction to substrings.

On a side projection the identification in \(\cR_0\)
replaces the middle arrow by the restriction for \(f\),
giving the corresponding projection of \(A(gfh)(\alpha')\).
For a surviving singleton, the empty tensor of inputs
and the specified identity give \(u\). These projections
of the same strings to the selected fibers supply
homotopies on the base of \eqref{cellvalue} in the diagram
category. Taking the pullback gives \(\cR_0\to\cY\).
It remains to construct a point of \(\lim_\cB\cR_0\).

\subsection{Two sets of cuts and the space of slots}
Allowing a stop enlarges the simplex of positions, while forcing
decoration \(1\) shrinks the space of decorations. With two sets
of cuts we can force the decoration before allowing the stop.
The maps on both parameter spaces then run in the same direction.
For \(t:d\to d'\), define \(t_*:2^{E(f)}\to 2^{E(f')}\) by retaining the
selected cuts on surviving intervals and translating them to the new local
coordinates. Add every boundary between consecutive old outputs merged by
\(g\). Omit all cuts that \(h\) introduces inside an old input letter.

This rule preserves inclusions and satisfies \((t't)_*=t'_*\ t_*\). To see
the composition law, trace a final cut back to the original list. It either
separates two old output intervals, lies inside an old input letter, or was
already a coordinate of \(E(f)\). Later steps cannot separate a merged
output or remove an input boundary in a retained interval. If an interval
is discarded, none of its interior cuts can reappear.

For the last letter of \((1,1,1)\) in Section~\ref{intervalparameters},
the discarded first cut has no final coordinate, resolving
the ambiguity. In the coordinates of the largest input,
write \(C,C'\) for the old and new output boundaries. Then
\[
 t_*F=(F\cup(C\setminus C'))\cap(\min C',\max C').
\]
Since the intervals are nested, restricting twice
gives the same formula with the final boundary
set. For the empty output the open interval is
empty. This explains why \(\cK\) prescribes decorations
only in the interior of the embedded interval.

Form the covariant Grothendieck construction \(\rho:\cU\to\cB\) for the
posets of pairs
\[
 u_d=(d,F_-,F_+),\qquad
 F_-\subseteq F_+\subseteq E(f).
\]
An arrow over \(t\) exists precisely when
\begin{equation}\label{pairineq}
 t_*F_-\subseteq F'_-\subseteq F'_+\subseteq t_*F_+ .
\end{equation}
The pair \((\emp,E(f))\) is initial in each fiber. To prove
that \(\rho\) is initial for limits, take an object of
\((\rho\downarrow d)\) and push its pair forward along the
given arrow to \(d\). This retracts the comma category onto
the fiber. The coCartesian arrows give a natural transformation
from the identity to this retraction followed by
inclusion, so the comma category has contractible nerve.

Define a diagram of spaces on \(\cU\) by
\begin{equation}\label{resolver}
 \cX(u_d)=
 \prod_J\cl{Z_{E_J}(F_+\cap E_J)}
          \ \times\ \cl{J_\tau(F_-)} .
\end{equation}
If \(\tau\) activates \(J\), the last category is the descending chain
\(D_{F_-\cap E_J}\) in that interval. At a separate mark it consists of a
single point at the boundary. The time cell thus selects the interval while
leaving the position in its slot simplex free.

For decorations, use the retention rule for \(t_*\). Set newly absorbed
output boundaries to \(1\) and new input cuts to \(0\). The last inclusion
in \eqref{pairineq} ensures that the image lies in the required face.

For slots, include the old positions in the new active interval by
adding the offset of the preceding retained blocks. An old endpoint
that becomes interior is an absorbed boundary and hence belongs to
\(F'_-\). A separate mark maps to its vertex, which at an incidence
may also be an endpoint of the neighboring letter. If the target
has a separate mark, its preimage is that same boundary. Translations
add and the rules for the three types of cuts respect composition,
so these maps of posets compose strictly before realization.

For an active letter of length \(r\) with a single
input cut \(c\), the three possible pairs form a span.
The corresponding parameter spaces appear in the
second row, with each simplex indexed by its vertices.
\[
\begin{tikzcd}[row sep=small,column sep=large]
 (\emp,\emp) & (\emp,\{c\})\ar[l]\ar[r] & (\{c\},\{c\})\\
 \lvert N(0\to *\leftarrow1)\rvert\times\Delta^{r,0} &
 \{1\}\times\Delta^{r,0}\ar[l,hook']\ar[r,hook] &
 \{1\}\times\Delta^{r,c,0}
\end{tikzcd}
\]
Here \(\Delta^{r,0}\) is the geometric edge from \(r\) to
\(0\), and \(\Delta^{r,c,0}\) is the triangle with the
extra vertex \(c\). On the left we can change the decoration.
On the right we can bend the path through \(c\). The two
spaces share the direct edge with \(c\) already full, so
both maps from the middle pair are inclusions. At a separate
singleton all three slot simplices reduce to points.

Each decoration poset in \eqref{resolver} has a terminal element with value
\(1\) on the forced coordinates and \(*\) elsewhere. Each slot category is
a nonempty finite chain. Thus \(\cX\to *\) is an equivalence of diagrams.
This objectwise argument requires neither a natural choice of terminal
elements nor a time parametrization preserved by mergers.

\subsection{The map out of the resolution}
We now construct the natural transformation
\begin{equation}\label{resolutionmap}
 \cX\longrightarrow\rho^*\cR_0 .
\end{equation}
The two bounds in \eqref{pairineq} allow us to
map the \emph{whole} parameter diagram to the
category \(\cK\) of Section~\ref{subdivision}.

\smallskip\noindent\emph{The functor to intervals.}
For \(u=(d,F_-,F_+)\) set
\[
 Z(u)=\prod_J Z_{E_J}(F_+\cap E_J),\qquad D(u)=J_\tau(F_-).
\]
When a letter \(J\) of weight \(s\) is active, take the object of
\(\cK\) of length \(s\) with \(E=E_J,\ F=F_-\cap E_J\). Its
decoration map projects \(Z(u)\) to the \(J\)-factor and then
includes that factor in \(Z_{E_J}(F)\). For a separate singleton
use length zero with the \emph{same} parameter poset \(Z(u)\) and
the unique decoration map. Denote the assignment by \(\kappa\).

For an arrow of \(\cU\), use the decoration map and interval
translation defining \eqref{resolver}. The first inclusion in
\eqref{pairineq} retains each surviving old slot. An old endpoint
that becomes interior is a newly absorbed boundary, so it too
survives. Inside the old active letter only changes of inputs
can introduce cuts, and every such cut has decoration zero. Old
interior decorations stay fixed even if the forced set shrinks.

For a separate mark the source interval is a point. It maps to
the same point, to an endpoint of the new active letter, or to
a newly absorbed boundary. Each is a slot. If an incidence and
a merger occur together, both factorizations translate the
same boundary. This verifies the two conditions on interval
maps and gives a functor \(\kappa:\cU\to\cK\). In particular,
\begin{equation}\label{profilesource}
 \cX\simeq\kappa^*\mathsf{Par}
\end{equation}
by the product formula for the realization of finite posets.

\smallskip\noindent\emph{The constrained target.}
Let \(j:\cU_0\hookrightarrow\cU\) denote the full subcategory
of separate marks. It is a sieve because a separate target mark
can only come from a separate source mark. Write
\(B=\kappa^*\mathsf{Op}\). On \(\cU_0\) this diagram has a distinguished
constant point \(\id_{\one}\in\Map_{\cE}(\one,\one)\). Define
\begin{equation}\label{relativetarget}
 B^{\rm rel}=B\times_{j_*j^*B}j_* * ,
\end{equation}
where \(j_*\) denotes right Kan extension and the second map uses
the distinguished point. At an active mark the pullback has value
\(B\), since no arrow goes from that mark to \(\cU_0\). At a
separate mark it has contractible value because we retain the
identification with \(\id_{\one}\). This argument requires no
contractibility assumption on the endomorphism space of \(\one\).

We claim that the following equivalence of diagrams is
given objectwise by projection to the marked factor.
\begin{equation}\label{profiletarget}
 \rho^*\cR_0\simeq B^{\rm rel}.
\end{equation}
We first construct the inverse without imposing the singleton
condition. Define \(B\to\rho^*\cR_{\rm side}\) by filling
each unmarked position with its specified restriction and
placing the variable map \(R\) at the mark. On a marked
singleton this variable ranges over \(\Map_{\cE}(\one,\one)\).

For any arrow the target marked letter has a unique marked
predecessor, possibly the separate singleton. Its other predecessors
lie on either side. After the first arrow of \eqref{compsub}
split each side block by the restriction just inserted, then
split its inputs by the last arrow of \eqref{compsub}. The flag
of restrictions composes to the single exterior subdivision on
that side. In the marked block the last arrow is \(\delta_{\rm in}\).
Thus the marked output is \eqref{blockinsert} and each
unmarked output again carries its prescribed restriction. For
example, merge two outputs of lengths \(a,b\) with the right
one active. Before any further input subdivision we obtain
\[
 Q_{a+b+1}\xto{\delta_{a,b+1}} Q_a\otimes Q_{b+1}
 \xto{\delta_{E_1}\otimes R_{\rm mark}}
 Q_{E_1}^\times\otimes Q_{E_2}^\times .
\]
A list in the subscript of \(\delta\) denotes the
associated cut set. When the left letter is active,
use \(\delta_{a+1,b}\) and \(R_{\rm mark}\otimes\delta_{E_2}\).
After we insert the identity at the separate mark, both
formulas give the same value at the common endpoint,
\[
 (\delta_{E_1}\otimes\id_{\one}\otimes\delta_{E_2})
                    \delta_{a,1,b}.
\]
This is also the transition from a separate singleton at that
boundary. For an empty output there is only the singleton.

For a chain \(u_0\to\cdots\to u_n\) follow the marked
predecessor backwards. In the composite of the lists,
place a cut immediately on either side of that predecessor
at each level. The intervals outside these cuts involve
only ordinary restrictions. Each such interval has an
ordered list of final inputs and a flag of partitions of
that list by its ancestors. Applying Lemma~\ref{block}
to this flag gives the composite with all its intermediate
comparisons. Pulling an interval back one more step
refines the flag, while projecting it away discards that
factor. On the marked interval we first restrict the
exterior, then insert \(R\) and subdivide its old inputs.
These are the substitutions that define \(\mathsf{Op}\).

On the marked factor, follow the ambient intervals under
\(\kappa\). In \eqref{crossflag} take \(\beta=R\) and let \(R\)
vary over the full space of choices. On a consecutive subchain
each group of right predecessors contributes the list at its
last level. Concatenating these lists gives \(R(S)\) in
\eqref{outsideorders}. Here \(R(S)\) denotes the right list and is
independent of the variable map.

Omitting a level subdivides the right list. Moving this
subdivision past the variable entry of \eqref{compsub} gives
the square obtained by evaluating \eqref{crossflag} on the subdivision
arrow. Omitting several levels restricts the same functor to
the corresponding flag of lists. The left predecessors give
the input restriction flag, and the descendants of the original
inputs give the internal restriction flag. On unmarked outputs
these agree with the preceding flags because restricting the
final input list to a surviving block commutes with tracing its
ancestors.

This identifies the comparisons on strings with those of
\eqref{blockinsert} and preserves the specified identifications on the
unmarked factors. For a singleton predecessor the calculation
still retains the variable endomorphism. The map is an objectwise
equivalence since each filled factor with its identification is
a contractible space of paths with one endpoint fixed and the
starting point free.

On \(\cU_0\) the remaining factor is the singleton with
its identity transition. To impose the identification
there, take the pullback along \(j_* *\to j_*j^*B\). This
follows by evaluating at each object, since \(j\) is a
sieve, and applying the right Kan adjunction on the separate
marks. Pulling back the preceding equivalence gives the
inverse of \eqref{profiletarget} without requiring a
strict natural projection on the unconstrained product.

\smallskip\noindent\emph{Naturality, including the last face.}
Pull back Proposition~\ref{factor} along \(\kappa\). The
natural identification on \(\cK_0\) restricts along
\(\kappa|_{\cU_0}\) to a homotopy from \(j^*\cX\to j^*B\)
to the map through the distinguished point. By adjunction
this is precisely the datum giving a map into
\eqref{relativetarget}.
Combining \eqref{profilesource} and \eqref{profiletarget}
gives \eqref{resolutionmap}. Explicitly, the induced map of
ends restricts the point of \eqref{slotend} along
\(\Tw(\kappa):\Tw(\cU)\to\Tw(\cK)\). At \(u\to v\) its value
has source \(\cl{Z(u)}\times\cl{D(u)}\) and target \(B(v)\).
The two operations on this arrow are restriction by \eqref{pad}
and exterior substitution by \eqref{extparameters}, so this
construction uses naturality on the full twisted arrow category.

To describe this naturality on strings of parameter
choices, put \(L(u)=Z(u)\times D(u)\) and let
\(\pi_L:\int_{\cU}L\to\cU\) be the covariant Grothendieck
construction. Pushforward is left adjoint to the inclusion
of the fiber over \(u\) into \((\pi_L\downarrow u)\), so
\(\operatorname{Lan}_{\pi_L}*\simeq\cX\). Consequently
\begin{equation}\label{stringsend}
 \Map_{\Fun(\cU,\cS)}(\cX,\rho^*\cR_0)
       \simeq\lim_{\int_{\cU}L}\pi_L^*\rho^*\cR_0 .
\end{equation}
At a point of \(\int_{\cU}L\), that is, a pair
\((u,\xi)\) with \(\xi=(z,c)\in L(u)\), the unit
\(*\to\pi_L^*\cX\) selects the vertex \(\xi\).
For a string \((u_i,\xi_i)_{0\le i\le n}\), write
\(t_{ij}:u_i\to u_j\) for the composite. The unit
then uses the following simplex in \(L(u_n)\)
\begin{equation}\label{lastfacesimplex}
 L(t_{0n})\xi_0\le L(t_{1n})\xi_1\le\cdots\le \xi_n .
\end{equation}
The comma category computing the left Kan extension
contains the string of objects \(((u_i,\xi_i),t_{in})\).
The retraction to the final fiber sends this string to
\eqref{lastfacesimplex}, so the inequalities come from
the Grothendieck construction. Each decoration in the
chain is full on all the required slots because
\(F_{-,n}\subseteq F_{+,n}\subseteq(t_{in})_*F_{+,i}\).

Let \(T:\cX\to B\) denote the pullback of \(\Phi\), suppressing
the fixed identifications on separate marks. Under
\eqref{stringsend} we obtain its cone by composing the unit
with \(\pi_L^*T\) and restoring those identifications. Inner
faces of \eqref{lastfacesimplex} compose the pushforwards,
and the first face deletes the first entry. For the last
face put \(t=t_{n-1,n}\). Deleting the last entry gives the
image under \(L(t)\) of the simplex formed at \(u_{n-1}\).
The two evaluations are therefore compared by the square
\[
\begin{tikzcd}[row sep=large,column sep=huge]
 \lvert NL(u_{n-1})\rvert\ar[r,"T_{u_{n-1}}"]\ar[d,"{|NL(t)|}"']&
 B(u_{n-1})\ar[d,"{B(t)}"]\\
 \lvert NL(u_n)\rvert\ar[r,"T_{u_n}"']&B(u_n).
\end{tikzcd}
\]
Here \(B(t)\) is the marked substitution computed
above. Restricting the end cone to
\(\id_{u_{n-1}}\to t\leftarrow\id_{u_n}\) in \(\Tw(\cU)\)
gives the homotopy in the square. For two or more last
faces, restrict along \(\Tw(\langle n\rangle)\to\Tw(\cU)\to\Tw(\cK)\)
for the same string. Subinterval inclusions give the
source restrictions \eqref{pad} and target changes
\eqref{extparameters}. The cone comparisons of
Lemma~\ref{fourmodels} belong to this same end, and
a repeated index acts by the corresponding degeneracy.
Thus the last-face homotopies come with their higher
comparisons even when an incidence, an input
subdivision and an output merger occur in one step.

\smallskip\noindent\emph{Taking the limit and reading the path.}
The equivalences
\[
 \lim_\cB\cR_0\simeq\lim_\cU\rho^*\cR_0
 \simeq\Map_{\Fun(\cU,\cS)}(\cX,\rho^*\cR_0)
\]
follow from initiality and \(\cX\simeq *\), respectively. They identify
\eqref{resolutionmap} with a point of the first limit. The natural map to
the diagram of operations then gives a point of the limit in
\eqref{sectionend}. Throughout the construction the ordinary projection is
the cone \(A(f)\). Under the end formula this cone gives \(\id_A\) with its
composition simplices, hence the specified homotopy \(pS\simeq\id_A\).

Over the identity of \((r)\), both cut sets are empty. The resolution on
\(T_r\) is a point at each extreme vertex and the simplex on \(r,0\) at
every other cell. The two incidences from the extremes select the
corresponding vertices.

To invert the contraction, use the diagram of closed time cells
\(\bar\tau\), which also maps by an equivalence to the constant point
diagram. At time \(t\), send the corresponding point of \(\bar\tau\) to the
barycentric coordinates \((1-t/r,t/r)\) in the slot edge, taking the unique
value at each extreme. These maps are natural for inclusions of closed
cells. Their colimit traverses the path once from right to left. Evaluation
therefore gives \(\alpha\Psi_\emp\) with the specified endpoints.
Indeed, an inverse of \(\cX\to *\) restricts to an inverse
on this line. The closed-cell diagram gives a second
representative of that inverse, and the space of comparisons
over the contraction is contractible. At times \(0,r\)
the marked factors after absorption are
\(\delta_{(r,1)},\delta_{(1,r)}\), so the two operation
values are \(\alpha u,u\alpha\) in the required order. We
have chosen a time representative only on this line. The
global construction uses the adjunction \eqref{stringsend}.
\end{proof}

\subsection{A two-simplex written in time coordinates}
We compare paths by changing the decorations along a fixed
route and by varying the route within a simplex containing all
its stops. The order of these operations matters when a stop
loses its full decoration.

For a single merger \((a,b)\to(r)\) with \(r=a+b\), the homotopy has two parts.
The new cut is \(a\). Subdividing the input of the identity on the target
gives the pair \((\emp,\emp)\) with decoration \(0\) and the long slot edge.

Merging the outputs of the identity on the source gives \((\{a\},\{a\})\) with
decoration \(1\) and the path through slot \(a\) at time \(b\). The initial
pair \((\emp,\{a\})\) maps to both and has decoration \(1\) with the long edge.

Over the first pair, follow \(0\to *\leftarrow1\) in the
realization while keeping the long edge fixed. Over the second
pair, interpolate in the triangle on \(r,a,0\) from the long edge
to the broken path. Keep the endpoints fixed at the extreme
times. The separate mark at the old boundary maps to the vertex
\(a\) of the broken path by \eqref{profiletarget}. In each
parametrization the paths agree at shared endpoints of the closed
time cells, so the comparisons are compatible on those cells.

\smallskip\noindent\emph{Identification relative to the time endpoints.}
The two-cell in weight three can depend on the identifications
at the endpoints. To compare the preceding representatives
with the section relative to these endpoints, take \(f:(a,b)\to(r)\)
and consider the span in the twisted word category
\[
  \id_{(r)}\longrightarrow f\longleftarrow\id_{(a,b)}.
\]
Pull the diagram of time cells back over this span. The two
outer lines lift to \(\cU\) by their unique pairs. Over the
middle line take the three pairs for a single cut described in
Section~\ref{sectionconstruction}. The outer lines map to the lines indexed
by \((\emp,\emp)\) and \((\{a\},\{a\})\), respectively. The third line
over \(f\), indexed by \((\emp,\{a\})\), maps to both. All four arrows
preserve time and use the same pairs at every cell, so they
are natural over the incidence category. Retain both extreme
times on each of the five lines.

Let \(D\) assign to each cell its closure, with inclusions
for incidences. Both \(D\) and the restriction of \(\cX\)
are equivalent to the constant point diagram. At the two
extreme times prescribe the indicated slot vertices with the
decorations and comparisons below. On the outer lines take the
affine paths for the identity words, using local time in each
letter. These prescriptions agree on their intersections.

The space of maps \(D\to\cX\) with the prescribed restrictions
and identifications is contractible. Indeed, it is the homotopy
fiber of the restriction map on mapping spaces to the union of
the outer lines and the endpoints. Both mapping spaces are
contractible since their target diagrams are equivalent to
terminal diagrams. Equivalently, the space of
prescriptions is the pullback of the two spaces of restrictions
over their intersection. The same argument applies to the inverse
of \(\cX\to *\) used in \eqref{resolutionmap}, restricted to these lines and
precomposed with \(D\to *\).

At the central pair take the long affine path with decoration
\(1\). At its two targets take the images of the outer paths.
The first image is the long affine path with decoration \(0\).
The second is the broken affine path with decoration \(1\)
since the local slot translations meet at \(a\). Along the first
arrow out of the central pair, vary the decoration from \(1\)
through \(*\) to \(0\). Along the second, interpolate affinely
from the long path to the broken path. Traversing the first
comparison backwards gives the order specified above.

At each extreme time the separate mark fixes the slot but
allows the decoration to vary. Use the same decoration path
there. This specifies the endpoints and their comparisons
on the three middle lines. The formulas restrict to every
closed time cell, including the vertex at time \(b\), and
so give maps and paths of diagrams on the incidence category.
Since the graph of the five lines has no composable nonidentity
arrows, these paths specify a map on its product with the
incidence category.

Apply \eqref{resolutionmap} to this comparison of representatives and pull
the descended cone back along \(\rho\). The equivalence of limits
given by initiality includes an identification of the pullback
with the cone just evaluated. On the graph of five lines the
pullback repeats the middle time line three times. The arrows
from the central copy to the other two lie over the identity
and act by identities in the pullback. The comparison on the
original span therefore passes through the central copy,
inverting the first comparison.

At the extreme times the maps factor through \(B^{\rm rel}\) on the
sieve of separate marks. Here Proposition~\ref{factor} supplies
a single unit homotopy. After insertion of the ordinary entries
it identifies the endpoint restrictions with that unit, while
projection gives the same ordinary cone \(A(f)\) throughout.
The comparison is thus relative to the endpoint identifications
and to the specified projection homotopy. The contraction takes place
in the parameter diagrams before we apply the operations.

\smallskip\noindent\emph{Two successive mergers.}
In the simplex of slots \(r,F,0\), write \(e_c\) for
the vertex at \(c\). For \(D\subseteq F\), let \(\ell_D\)
be the path that visits \(e_c\) at time \(r-c\) for
\(c\in D\cup\{r,0\}\) and is affine between visits. In
particular, \(\ell_\emp\) is the long edge. To see how
both decoration and position vary, consider the chain
\[
  (x,y,z)\longrightarrow(x+y,z)\longrightarrow(r),
  \qquad a=x,\quad b=x+y,\quad r=x+y+z .
\]
Fix the original inputs and the final output, so that
\(E=\{a,b\}\). With the decorations written in the order
\(a,b\), the three stages give the following representatives.
\[
\begin{array}{c|c|c}
 \text{stage of the crossing}&\text{decoration}&\text{position path}\\ \hline
 (x,y,z)&(1,1)&\ell_{\{a,b\}}\\
 (x+y,z)&(0,1)&\ell_{\{b\}}\\
 (r)&(0,0)&\ell_\emp .
\end{array}
\]
The second row combines an input subdivision at \(a\) with an
output merger at \(b\). In the third row both cuts are input
subdivisions. We construct the comparison in three pieces.

\smallskip\noindent\emph{The triangle at fixed decoration.}
Move all three paths to decoration \((1,1)\)
without changing their positions. In
the slot simplex they visit the vertices
\[
 (e_r,e_b,e_a,e_0),\qquad (e_r,e_b,e_0),\qquad (e_r,e_0).
\]
In barycentric coordinates a triangle comparing them is
\begin{equation}\label{convex}
 (\lambda,t)\longmapsto
 \lambda_0\ell_{\{a,b\}}(t)+\lambda_1\ell_{\{b\}}(t)
                          +\lambda_2\ell_\emp(t).
\end{equation}
Apply \(\Phi_{E,\{a,b\}}\) and evaluate on the input operations.
The triangle is constant at \(t=0,r\). On \(\lambda_2=0\) the paths
agree through time \(z\) and then compare the first merger with the
right block fixed. The face \(\lambda_1=0\) compares directly with the
composite merger. On \(\lambda_0=0\) the paths skip \(e_a\) while
retaining decoration \((1,1)\). To identify this last edge with the
position comparison for the second merger, we must vary the decoration.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
 \coordinate (P) at (0,1.30);
 \coordinate (Q) at (3.15,2.60);
 \coordinate (R) at (3.15,0);
 \coordinate (S) at (6.70,2.60);
 \coordinate (T) at (6.70,0);
 \coordinate (U) at (9.85,0);
 \coordinate (V) at (6.70,-1.34);
 \fill[ink!7] (P)--(Q)--(R)--cycle;
 \fill[accent!7] (Q)--(S)--(T)--(R)--cycle;
 \fill[ink!7] (R)--(T)--(U)--(V)--cycle;
 \draw[ink,semithick] (P)--(Q)--(R)--cycle;
 \draw[accent,semithick] (Q)--(S)--(T)--(R);
 \draw[ink,semithick] (T)--(U)--(V)--(R);
 \foreach \l in {P,Q,R,S,T,U,V}{\fill (\l) circle (1.45pt);}
 \node[above left,inner sep=3pt] at (P) {\(P_0^{11}\)};
 \node[above] at (Q) {\(P_1^{11}\)};
 \node[above] at (S) {\(P_1^{01}\)};
 \node[below left] at (R) {\(P_2^{11}\)};
 \node[above right] at (T) {\(P_2^{01}\)};
 \node[right] at (U) {\(P_2^{00}\)};
 \node[below] at (V) {\(P_2^{00}\)};
 \node[ink,align=center] at (2.03,1.32) {slot\\triangle};
 \node[accent,align=center] at (4.92,1.34) {vary \(a\)\\keep \(b\) full};
 \node[ink] at (6.70,-.49) {vary decorations};
\end{tikzpicture}
\caption{Two mergers. \(P_i^{uv}\) denotes the path in row \(i\)
of the list, numbered from zero, at decoration \((u,v)\). The
bottom region compares changing the two decorations successively
and simultaneously. Its two copies of \(P_2^{00}\) are joined
by a constant edge.}
\label{comparisonpieces}
\end{figure}

\smallskip\noindent\emph{Why the entire slot simplex is needed.}
The face \(\lambda_1=0\) of \eqref{convex} meets the
interior of the three-simplex. For \(r-b<t<r-a\) the
broken path lies strictly between \(e_b\) and \(e_a\),
while the direct path lies strictly between \(e_r\) and
\(e_0\). For \(0<v<1\) put \(u=(t-r+b)/(b-a)\). In the
order \(r,b,a,0\) the interpolating point has coordinates
\[
 \big(v(1-t/r),\ (1-v)(1-u),\ (1-v)u,\ vt/r\big).
\]
All four coordinates are positive. Reversing the
order of the mergers gives the intermediate route
\(\ell_{\{a\}}\) in place of \(\ell_{\{b\}}\). The
two triangles share the face comparing the broken
and direct paths. This is the first comparison that
the triangular faces alone do not fully determine.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
 \coordinate (D) at (0,0);
 \coordinate (R) at (0,2.45);
 \coordinate (A) at (4,-.54);
 \coordinate (B) at (4.85,3.04);
 \coordinate (M) at ($(R)!.60!(D)$);
 \coordinate (N) at ($(B)!.41!(A)$);
 \coordinate (I) at ($(M)!.48!(N)$);
 \draw[thin,ink!55] (R)--(B) (D)--(A) (R)--(A);
 \draw[thin,dashed,ink!55] (D)--(B);
 \draw[->,semithick,ink] (R)--(D);
 \draw[->,semithick,ink] (B)--(A);
 \draw[line width=1.15pt,accent] (M)--(N);
 \foreach \p/\pos/\name in {R/above/r,D/below/0,A/below/a,B/above/b}
   {\fill[ink] (\p) circle(1.7pt) node[\pos] {\(e_{\name}\)};}
 \fill[accent] (M) circle(2pt) node[left] {\(q\)};
 \fill[accent] (N) circle(2pt) node[right] {\(p\)};
 \fill[accent] (I) circle(2.4pt);
 \node[anchor=west,align=left] at (5.76,1.3)
   {\(\displaystyle r-b<t<r-a\)\\[4pt]
    \(p=\ell_{\{a,b\}}(t)\)\\[3pt]
    \(q=\ell_\emp(t)\)\\[4pt]
    \textcolor{accent}{\((1-v)p+vq,\quad 0<v<1\)}};
\end{tikzpicture}
\caption{A time slice of the ternary merger, projected to the
page. The two blue edges of the tetrahedron have no common
vertex. The open segment joining the two path values lies in the
interior of the tetrahedron.}
\label{slotinterior}
\end{figure}

\smallskip\noindent\emph{The strip along the second merger.}
Let \(\omega:[0,1]\to |N(0\to *\leftarrow1)|\) run from \(1\)
through \(*\) to \(0\), linearly on the two halves. At decoration
\((\omega(s),1)\) use the slots \(r,b,0\), and consider
\begin{equation}\label{decorationstrip}
 \Phi_{E,\{b\}}\big((\omega(s),1),
       (1-v)\ell_{\{b\}}(t)+v\ell_\emp(t)\big)
 \qquad (0\le s,v\le1).
\end{equation}
At \(s=0\) we recover the \(\lambda_0=0\) face of \eqref{convex}
by the slot restriction in Proposition~\ref{factor}. At \(s=1\)
the cut \(a\) is an extra input cut with decoration \(0\). The
zero-face rule in the same proposition identifies this family with
the second merger pulled back along the first input subdivision.
The sides \(v=0,1\) compare decorations on \(\ell_{\{b\}}\) and
\(\ell_\emp\), respectively. The endpoints in time stay fixed.

\smallskip\noindent\emph{The remaining decoration homotopy.}
On \(\ell_\emp\), use
\[
 (s_1,s_2,t)\longmapsto
 \Phi_{E,\emp}\big((\omega(s_1),\omega(s_2)),\ell_\emp(t)\big).
\]
In the parameter square the broken path through \((0,0),(1,0),(1,1)\)
changes the decoration one coordinate at a time, and the
diagonal changes both coordinates at once. Both take \((1,1)\)
to \((0,0)\). Linear interpolation between the two
parametrized paths fixes their endpoints and gives the
comparison in the bottom region of Figure~\ref{comparisonpieces}.

Over the composite word map, the triangle, strip and last homotopy
correspond to the pairs \((E,E)\), \((\{b\},\{b\})\) and
\((\emp,\emp)\) in the resolution. The maps from \((\{b\},E)\) to
the first two pairs give their common edge. The maps from
\((\emp,\{b\})\) to the last two give the long path with \(b\) full.

The pair \((\emp,E)\) compares both restrictions along the
long path with both cuts full. At the extreme time cells we
use the separate-mark vertex throughout. These pieces
represent the restrictions in \eqref{stringsend}. When
adjacent pieces take values at different pairs, the end cone
on the indicated arrows from the smaller pair identifies
their common boundary. Equivalently, we can insert the
corresponding homotopy along a collar of that boundary. On
intersections of collars we use the same end cone. The affine
formulas specify only the parameters. Evaluation still includes
the substitutions of \eqref{compsub} and their homotopies.

For a mixed example, start with two letters of lengths
\(a,r-a\). Subdivide the first input at \(0<c<a\) and then
erase the output boundary \(a\). For the position comparison
the cuts \((c,a)\) carry decorations \((0,1)\). Indeed, we
move the final long path from \((0,0)\) to \((0,1)\) while
keeping the new input cut \(c\) at \(0\). The three paths
are \(\ell_{\{a\}},\ell_{\{a\}},\ell_\emp\). In the slot
variable the simplex collapses to a segment with coefficient
\(\lambda_0+\lambda_1\). The repeated side still uses the
input subdivision map, so we need the comparisons in
\eqref{compsub} even when the time triangle degenerates.

For a longer chain, let \(F_i\) consist of the boundaries erased at
step \(i\) on a fixed final interval. Once all paths have full
decorations at these cuts, the position coordinate is
\(\sum_{i=0}^n\lambda_i\ell_{\bigcup_{j>i}F_j}\). Skipping a step takes the union
of the corresponding consecutive sets of erased boundaries. Repeating a step gives
two identical paths whose coefficients add. At a slot that all paths visit, the
times \(r-c\) agree, so restriction splits the formula into the two local formulas.

On a face with additional input cuts, the position comparison describes
the face only after the decorations have changed. To compare the
decorations, keep the slots visited on that face full and vary the
remaining coordinates in the product of cospans \(0\to *\leftarrow1\).
This product and its restrictions occur in \eqref{resolver}. The proof
of the theorem obtains these higher comparisons from the map of diagrams
\eqref{resolutionmap} without choosing an explicit interpolation.

\section{Evaluation and the braid comparisons}\label{evaluation}

\subsection{The action}
By the boundary condition in Theorem~\ref{extension}, it suffices to
compute the homotopy on each two-cell of the action in the
lowest weight in which that cell occurs.

Apply Corollary~\ref{contract} with \(B=A\) and the section of
Theorem~\ref{sectionthm}. Evaluating the resulting graded semigroup map in
degree \(m\) gives
\begin{equation}\label{action}
 K_m\xto{f_m} A_m\xto{\ev_{\St,X}}\St^\simeq .
\end{equation}
Here \(\St^\simeq\) is the space of stable categories and exact
equivalences. The vertex is the \(m\)-fold product of the chosen
one-strand point, so \eqref{delta} identifies its image with
\(X_{1^m}=C\). Since \(K_m\) is connected, \eqref{action} lands in
the component \(B\Aut_{\ex}(C)\). Evaluation is functorial on the
core of the input category and uses only \(X\) in weight \(m\).

For the first two extensions in Corollary~\ref{contract}, start
with \(f_1(u_K)=u\). In weight two choose the path of \(S_1(u)\)
and the constant homotopy comparing the two paths under \eqref{extmap}.
The one-dimensional deletion cube in \eqref{longpath} is the
counit \(FF^R\to1\), where \(F\) refines the two-strand block.
Thus the positive crossing acts by \(T_F=\fib(FF^R\to1)\).
Juxtaposing singleton factors gives \(T_i\) on each positive edge
of \(K_m\). This proves existence with the stated generators.

In weight three, take \(Sf_{\le2}\) with the preceding
constant boundary homotopy on the right of \eqref{extmap}.
Its inverse image specifies the new cell \emph{relative to
its attaching map}. In particular, the multiplicative
section supplies the comparisons at both ends of the crossing
path. By the relative construction in Theorem~\ref{extension},
every subsequent extension preserves this cell.

\subsection{The adjacent relation}\label{adjacent}
Use the three-strand notation
\[
\begin{tikzcd}[column sep=large]
 X_3\ar[r,"I"]\ar[d,"J"']&X_{21}\ar[d,"F"]\\
 X_{12}\ar[r,"G"']&X_{111}.
\end{tikzcd}
\]
The subscripts are compositions. Put
\[
\begin{gathered}
 L=FI\simeq GJ,\qquad
 m_0:JI^R\to G^RF,\qquad \bar m_0:IJ^R\to F^RG,\\
 \alpha=\fib(m_0),\qquad T=T_F,\qquad S'=T_G,\qquad K'=TS'.
\end{gathered}
\]
The maps \(m_0,\bar m_0\) are the mates of the square and its
transpose, respectively. Put \(d_0=\emp,\ p=2,\ q=1\) and
\(t=\{1,2\}\), identifying each cut with its singleton when it
occurs as a cut set. In weight three, transport takes the input
arrow \(F\) to the output arrow \(G\). Its components at the
sources and targets are \(\alpha\) and \(K'\), respectively.

On the rectangle in Figure~\ref{hexagon}, the two
vertical sides evaluate the same one-crossing operation
on \(F\) and \(G\), respectively. Both horizontal sides
move the third strand through the first two. To
compare the counits we first compute the transport
between the two refinement arrows. It gives the square
\[
\begin{tikzcd}[row sep=large,column sep=large]
 X_{21}\ar[r,"\alpha"]\ar[d,"F"']&X_{12}\ar[d,"G"]\\
 X_{111}\ar[r,"K'"']&X_{111}.
\end{tikzcd}
\]
The equivalence between the two composites
\(G\alpha\) and \(K'F\) enters the comparison of
counits twice, once directly and once by adjunction.

To compute this equivalence, follow the single
free coordinate of \(P_\emp\) for \(r=2\),
\[
 0000\ra0001\longleftarrow0011\ra0111\ra1111 .
\]
The first step refines the output, giving \(G\alpha\). At \(0011\) the
deletion square is \(\Nn\) in \eqref{NG} for \(a=b=1\). Projecting to
the face where \(w=p\) is unselected gives the arrow to \(0001\) on
total fibers. The other face has zero fiber by Proposition~\ref{split}.

The step to \(0111\) is the ladder \(\Nn\to\Gg\). Here \(\Gg\) is the word
square of the two counits whiskered on the right by \(F\). Indeed, the
low points in operator order are \(A\cup p,A\cup q\) for a deletion set
\(A\subseteq t\), and both high points are \(t\). The step to \(1111\)
accounts for the initial refinement \(F\). Descent gives the comparison
\begin{equation}\label{wall}
 v^{-1}:G\alpha\xto{\sim}K'F.
\end{equation}
Write \(v\) for the inverse of \eqref{wall}. To avoid a
clash of notation, we rename the local cut in \eqref{NG}
from \(v\) to \(a\). It equals \(q\) in this calculation.
After we compose with the exterior refinements on
the appropriate sides, the middle three states give
\[
 G\alpha\ \xleftarrow{\ \sim\ }\ \tfib\Nn
 \ \xrightarrow{\ \sim\ }\ \tfib\Gg\simeq K'F.
\]
The left arrow is the projection and the right arrow is induced by
the ladder. This specifies the direction of \eqref{wall}.

At \(1111\) the two low points above and their high points are
independent of the decoration by \eqref{formula}. The only cut
contributed on the right already belongs to \(B_1\), and on the
left the cut fixed by \(j\) already belongs to \(B_2\). The
extra vertex \(V_1\) in \eqref{allinterfaces} can still change
from \(W_2\) to \(t\). Both choices subdivide \(W_2\to U_1\).

By Lemma~\ref{ladder}, contraction of this forward subdivision is natural
over the deletion square and the decoration cospan. Hence the decoration
path of Section~\ref{sectionconstruction} contracts on the long edge.

At the full slot, \eqref{Fubini} uses the projections of this same square to compare the
long edge with the two successive crossings, the right crossing acting first. These
comparisons identify both side paths of the weight-three insertion rectangle with \(K'\).

To track the endpoint identifications, specialize the five
lines of Section~\ref{sectionconstruction} to \(a=b=1\). On the input side,
the zero-face comparison of Proposition~\ref{factor} restricts
along \(P_{\{1\}}\to P_\emp\) at state \(1111\). Both exterior lists are empty,
so the change of test arrow in Lemma~\ref{exteriorfunctor} is the identity.
The two lines already agree after restriction, before we take
fibers.

On the other side the stop at \(1\) carries decoration \(1\).
Each short edge has a single exterior of length one, whose
cut poset is a point. The cone comparison in Lemma~\ref{fourmodels}
changes the omitted coordinate by \(\bot\to0\) and fixes the retained
coordinate. The short edge, including its endpoint labels, is
pulled back from the retained coordinate. The specified coordinate
restriction thus identifies the comparison with the identity
on the pullback.
At the common vertex both identifications are restrictions
of the same unit identification at the separate mark. The two restriction
flags give its images on the adjacent time cells.

After contraction of the forward subdivision, the comparison
between the unbroken route and the composite is therefore the
composition simplex of the lifted slot diagram. Its projections
are those of \eqref{Fubini}. The homotopy over the ordinary
product is the one supplied by \(S\).

For a deletion set \(A\subseteq\{q,p\}\) the right
factor is \(GG^R\to1\) in direction \(p\), and the left
factor is \(FF^R\to1\) in direction \(q\). Inserting
the vertex \(t\) between the factors gives their exterior
product. By the forward subdivision comparison, omitting
this vertex leaves the projections of the long edge
unchanged. They determine the identification of the
total fiber with \(TS'\), including the homotopies
at both ends of the path. The same projections fix
the order of the fibers in the two prisms below.

Write \(E=FF^R\), \(H=GG^R\), and \(1=\id_{X_{111}}\). With
the chosen lift \(Sf_{\le2}\), the two-cell evaluates the path
of the counit fiber operation \(f_2\) on the equivalence of
arrows \eqref{wall}. In Figure~\ref{hexagon} the bottom edge
followed by the right side gives \(S'K'\), and the left side
followed by the top edge gives \(K'T\). To compare the
second route with the first, we form the square of counits
\begin{equation}\label{counitsquare}
\begin{tikzcd}[column sep=huge]
 K'E\ar[r,"(G r_v)(vF^R)"]\ar[d,"K'\varepsilon_F"']&
 HK'\ar[d,"\varepsilon_G K'"]\\
 K'\ar[r,equal]&K'.
\end{tikzcd}
\end{equation}
Transport of the left adjoint uses \(v:K'F\to G\alpha\).
For the right adjoint we use the right mate \(r_v:\alpha
F^R\to G^RK'\) of \(v^{-1}\), namely the transpose of
\[
 p_v=(K'\varepsilon_F)(v^{-1}F^R):G\alpha F^R\ra K'.
\]
Since \(\alpha\) and \(K'\) are equivalences, the mate
identifies the right adjoints after transport. The
homotopy in \eqref{counitsquare} is the composite
\[
 (\varepsilon_G K')(G r_v)(vF^R)
 \simeq p_v(vF^R)
 \simeq K'\varepsilon_F .
\]
The first step is the transposition homotopy and the second uses
cancellation of \(v^{-1}v\). Taking vertical fibers gives
\(K'T\to S'K'\), or equivalently \(TS'T\to S'TS'\).

Two equivalences between the same functors can differ by an
automorphism. In particular, the top and bottom arrows of
\eqref{counitsquare} need not determine the induced map on fibers.
To identify that map we recover the path filling the square
from the cone of the common diagram.

\begin{prop}\label{calibrate}
The fiber comparison of \eqref{counitsquare} agrees with the
preferred identification via the common total fiber in
\cite[Theorem~3.30]{DW}.
\end{prop}
\begin{proof}
Both prism comparisons fit into a diagram of
arrows over \(K'\). Its middle arrow \(d\) comes
from the common diagram in \cite[p.~32]{DW}.
\[
\begin{tikzcd}[column sep=large,row sep=large]
 K'E\ar[d,"K'\varepsilon_F"']&
 G\alpha F^R\ar[l,"v^{-1}F^R"']\ar[r,"G\widetilde r"]\ar[d,"d"]&
 HK'\ar[d,"\varepsilon_G K'"]\\
 K'& K'\ar[l,equal]\ar[r,equal]&K' .
\end{tikzcd}
\]
We will construct a path from \(d\) to
\(p_v=(K'\varepsilon_F)(v^{-1}F^R)\) in the left square
and exhibit \(d\) as the transpose of a map \(\widetilde
r:\alpha F^R\to G^RK'\) in the right square. Using the
same arrow \(d\) in both squares lets us concatenate
their paths in \(\Map(G\alpha F^R,K')\). Adjunction then
compares \(\widetilde r\) with \(r_v\) together with the
prescribed homotopy. We therefore retain the cone from
the initial vertex when identifying the two outer cubes.
For the right square we construct the comparison with
output in \(X_{12}\) before postcomposing by \(G\).

\smallskip\noindent\emph{The common diagram.}
Set \(O=LL^R\), and form \(N=E\times_1 H\) using the counits.
Let \(\Gamma\) be the poset with successive levels
\[
 O,\qquad\{EH,HE\},\qquad\{E,H\},\qquad 1
\]
and all relations from each level to every subsequent level.
We keep the labels distinct even when the objects coincide.
In the diagram of \cite[pp.~31--32]{DW}, the two maps from
\(EH\) to \(E,H\) are \(E\varepsilon_G,\varepsilon_F H\),
and those from \(HE\) are \(\varepsilon_G E,H\varepsilon_F\).
The counit squares supply the homotopies of the
projections to \(1\). Grouping the last two levels gives
\begin{equation}\label{shared}
\begin{tikzcd}[column sep=large]
 O\ar[r,"F\bar m_0G^R"]\ar[d,"Gm_0F^R"']& EH\ar[d]\\
 HE\ar[r]&N .
\end{tikzcd}
\end{equation}
We use both factorizations of \(L\) and the composite adjunctions.
Below we describe the cone homotopy in terms of paths.

The punctured poset \(\Gamma\setminus\{O\}\) consists of two rows over
\(E\to1\leftarrow H\) with initial vertices \(EH\) and \(HE\), respectively.
Every chain lies in one row, so their nerves glue along the nerve of
the common subposet. A cone on the union thus amounts to a cone on
each row and an identification of their restrictions to the overlap.

The row limits are \(EH\) and \(HE\). Their restriction maps
are the two maps to \(N\) in \eqref{shared}. The punctured limit
is therefore \(EH\times_N HE\), with the specified map from
\(O\). In particular, the total fiber is the fiber of the arrow
\begin{equation}\label{commonarrow}
 d:A_0=\fib(O\to HE)\simeq G\alpha F^R
       \longrightarrow \fib(EH\to N)\simeq K'
\end{equation}
obtained by taking vertical fibers in \eqref{shared}.
The last identification uses the two-counit square
with its \(E,H\) labels. In terms of fibers we have
\[
\begin{aligned}
 \fib(d)&\simeq\fib\big(O\to EH\times_N HE\big),\\
 \fib(EH\to N)&\simeq
 \fib\big(\fib(EH\to H)\to\fib(E\to1)\big)\\
 &\simeq\fib(TH\to T)=TS'.
\end{aligned}
\]
Expanding the two pointed pullbacks that define the fibers in
\eqref{commonarrow} gives the first equivalence. The map to
\(N\) includes a path between the projections to \(1\), so the
expansion retains the nullhomotopy in the definition of \(d\).
Since \(O\to HE\) is \(Gm_0F^R\), exactness identifies its
fiber with \(G\alpha F^R\) via the corresponding fiber cone.

\smallskip\noindent\emph{Two path prisms.}
The three coordinates of a word cube record deletion of
the left, middle, and right letters, in that order. The
outer cubes of the two prisms have the following vertices.
\begin{equation}\label{outertable}
\begin{array}{c|cccccccc}
 &000&100&010&001&110&101&011&111\\ \hline
 TS'T&O&HE&E&EH&E&H&E&1\\
 S'TS'&O&EH&H&HE&H&E&H&1
\end{array}
\end{equation}

To read the coordinates of the first cube, follow each
column of compositions in \cite[Remark~3.10]{DW} from
top to bottom along the corresponding path. In the
last cube on p.~31 of \cite{DW}, the column
\((111,3,111)\) represents \(O\). Its three neighbors are
\[
\begin{array}{c|c|c|c}
 \text{direction in the drawing}&
 \text{column in order of travel}&\text{vertex}&\text{operator}\\ \hline
 \text{down}&(111,21,111,12,111)&100&HE\\
 \text{diagonally down and right}&(111,21,111)&010&E\\
 \text{right}&(111,12,111,21,111)&001&EH .
\end{array}
\]
On the downward edge, for example, the path through
\(21\) acts before the path through \(12\), giving
\(HE\) in our composition convention. Reflecting
the three-strand square interchanges \(21,12\)
and gives the second row of \eqref{outertable}.

To specify the higher simplices of these cubes, use the five entries
\((l_1,h_1,l_2,h_2,l_3)\) of the path
\[
 t\leftarrow l_1\to h_1\leftarrow l_2\to h_2
   \leftarrow l_3\to t
\]
in operator order, traveling from right to left. Use the same convention
for paths with two low points. A bar denotes a constant string. The first
outer cube is the following monotone map to the path poset.
\begin{equation}\label{prismstrings}
\begin{array}{c|c@{\qquad}c|c}
 000&\overline{d_0}&111&\bar t\\
 100&(t,t,q,t,p)&110&(t,t,t,t,p)\\
 010&\bar p&101&(t,t,q,t,t)\\
 001&(p,t,q,t,t)&011&(p,t,t,t,t)
\end{array}
\end{equation}
Interchanging \(p,q\) gives the second cube. The word cube for
\(TS'T\) has high points \(t,t\) and low points \(p,q,p\), with
each deleted low point replaced by \(t\). The pointwise inclusion
of \eqref{prismstrings} into the word cube changes only the vertices
\(000,010\). This inclusion defines a functor from the product of
the cube with an arrow to the path poset. Lemma~\ref{ladder}
evaluates the functor and the homotopies on its rectangular faces.

The prism in \cite[pp.~31--32]{DW} and its reflection
each have three columns along the horizontal axis.
Fix the first two bits. Reading from left to right,
we find the outer path with third bit \(0\), the
word path with third bit \(0\), and the common path
with third bit \(1\). These paths increase in the
path poset and define a diagram on
\(\langle1\rangle^2\times\langle2\rangle\). Write \(j\)
for the third bit and \(\lambda\) for the comparison
parameter. Pulling back in the last factor along
\[
 (j,\lambda)\longmapsto\max(2j,\lambda)
 \qquad
 \big(\langle1\rangle^2\to\langle2\rangle\big)
\]
gives the map of cubes. At \(\lambda=0\) the outer
face uses columns \(0,2\), and at \(\lambda=1\) the
word face uses columns \(1,2\). The comparison thus
runs from the pasted cube to the right-hand cube.

Reflection exchanges \(p,q\) and preserves the order of the
deletion coordinates, so the third coordinate describes
the pasting in both prisms. To compute fibers we slice each
map of cubes in the direction that leaves the two-letter
word \(EH\). This direction differs in the two prisms.

At \(010\) the inclusion inserts \(F\eta_F F^R\). At \(000\) it
factors through \((p,p,d_0,p,p)\). The first map subdivides the
two exterior arrows of \(L,L^R\) and is therefore an equivalence.
After we remove the exterior \(F,F^R\), the second map compares
the path through \(d_0\) with the path through \(t,q,t\). The
auxiliary refinement inserts the unit of \(J\), and the two
exchanges give the two mates. This recovers the upper map of
(A2.5). Before the exterior whiskerings the comparison is
\[
 II^R\xrightarrow{I\eta_J I^R} IJ^RJI^R
       \xrightarrow{\bar m_0\,m_0} F^RGG^RF ,
\]
where the second arrow is the horizontal composite of the two mates.
This calculation uses both occurrences of \(t\) in the target string.

The inequality \((p,p,d_0,p,p)\le\bar p\) makes the subdivision
compatible with the map to \(010\). Indeed, removing the two exterior
low points and reading in order of travel gives the two rows of triples
\[
 \begin{array}{c|cc}
  000&(p,d_0,p)&(t,q,t)\\
  010&(p,p,p)&(t,t,t).
 \end{array}
\]
These are exactly \eqref{paddedbc} under the cut map
\((o,i,z)\mapsto(z,o\lor i)\). The resulting square is therefore
\eqref{bcpaths} for the first cube of (R), whiskered by \(F,F^R\).
Interchanging \(p,q\) gives the square of (A2.6), whiskered by
\(G,G^R\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small]
 \foreach \x/\headword/\outerword/\middleword/\singleword/\lastword in
    {0/{TS'T}/{EHE}/{EE}/{E}/{EH},
     6.5/{S'TS'}/{HEH}/{HH}/{H}/{HE}}{
   \begin{scope}[xshift=\x cm]
    \node[ink] at (2.37,2.4) {\(\headword\)};
    \node (n00) at (0,1.52) {\(O\)};
    \node (n10) at (2.35,1.52) {\(\outerword\)};
    \node (n20) at (4.72,1.52) {\(\lastword\)};
    \node (n01) at (0,0) {\(\singleword\)};
    \node (n11) at (2.35,0) {\(\middleword\)};
    \node (n21) at (4.72,0) {\(\singleword\)};
    \draw[->,accent,thick] (n00)--(n10);
    \draw[->,accent,thick] (n01)--(n11);
    \draw[->,ink] (n10)--(n20);
    \draw[->,ink] (n11)--(n21);
    \foreach \idx in {0,1,2}{\draw[->,ink] (n\idx0)--(n\idx1);}
    \node[accent,below] at (1.14,-.27) {test (R)};
    \node[ink,below] at (3.55,-.27) {delete \(3\)};
   \end{scope}
 }
\end{tikzpicture}
\caption{In each prism the first bit is fixed at zero.
The vertical arrows delete the middle letter, and the
left square is bicartesian. On the opposite face both
orange arrows are identities. We paste along coordinate
\(3\) in both prisms, then slice them along
different coordinates to recover the counit square.}
\label{prismtestfaces}
\end{figure}

In each prism, the pointwise fiber of the map from the outer cube
to the word cube vanishes away from \(000,010\). Since the square
just identified is bicartesian, the map between the fibers at
these vertices is invertible. Taking fibers first in the middle
direction therefore gives zero everywhere, so each prism induces
an equivalence of total fibers. Here we use (A2.5) for the first
prism and (A2.6) for the second. The horizontal coordinate in the
drawing determines how we paste the cubes. We may then compute
fibers by slicing the resulting map of cubes in any coordinate.

\smallskip\noindent\emph{The cone and the repeated entries.}
A single expansion of \(\Gamma\) lets us compare
both cubes and specify the homotopy in \eqref{shared}.
Represent the two rows by three-entry strings
\[
\begin{array}{c|c|cc}
 &\text{middle term}&\text{projection to }E&
                         \text{projection to }H\\ \hline
 EH&(p,t,q)&(p,t,t)&(t,t,q)\\
 HE&(q,t,p)&(t,t,p)&(q,t,t).
\end{array}
\]
Retain both copies of each projection. For \(X=E,H\), add a
vertex \(X_0\) with arrows to the two copies \(X_{EH},X_{HE}\).
The strings for \(E_0,H_0\) are the constant triples at \(p,q\),
respectively. Add the common initial and terminal constant
triples at \(d_0,t\). Use only these relations, the two arrows
from the head of each row to its projections, and their
composites. Denote the resulting poset by \(\widetilde\Gamma\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,font=\small,
  leg/.style={->,ink,semithick},fork/.style={->,accent,thick}]
 \node (eh) at (-4.65,0) {\(EH\)};
 \node (he) at (4.65,0) {\(HE\)};
 \node (eL) at (-2.62,1.02) {\(E_{EH}\)};
 \node (eR) at (2.62,1.02) {\(E_{HE}\)};
 \node (hL) at (-2.62,-1.02) {\(H_{EH}\)};
 \node (hR) at (2.62,-1.02) {\(H_{HE}\)};
 \node (e) at (0,1.02) {\(E_0\)};
 \node (h) at (0,-1.02) {\(H_0\)};
 \draw[leg] (eh)--(eL);
 \draw[leg] (eh)--(hL);
 \draw[leg] (he)--(eR);
 \draw[leg] (he)--(hR);
 \draw[fork] (e)--node[above]{\(\sim\)}(eL);
 \draw[fork] (e)--node[above]{\(\sim\)}(eR);
 \draw[fork] (h)--node[below]{\(\sim\)}(hL);
 \draw[fork] (h)--node[below]{\(\sim\)}(hR);
 \node[ink] at (0,0) {\(\widetilde\Gamma\setminus\{O,1\}\)};
\end{tikzpicture}
\caption{Each row has its own copy of each projection. Contracting
the lower fork gives the first outer cube and contracting the upper
fork gives the second. Contracting both gives the common diagram.
All three diagrams retain the initial \(O\) and terminal \(1\).}
\label{prismforks}
\end{figure}

In Figure~\ref{prismforks} the slanted edges
are the counit projections. The horizontal
arrows compare the two presentations of
each projection entry, one in each row.

Both arrows out of each \(X_0\) evaluate to equivalences.
For example, the inclusions from \((p,p,p)\) into \((p,t,t)\)
and \((t,t,p)\) insert identity steps at opposite ends of
the path for \(FF^R\). Their evaluations contract by
subdivision of a backward and a forward string, respectively.
The same calculation at \(q\) applies to \(GG^R\).

Pullback along the collapse \(\widetilde\Gamma\to\Gamma\) is fully
faithful. Its essential image consists of the diagrams that invert
the fork arrows. To prove this, first remove the two row heads
\(EH,HE\) from both posets. On the remaining posets the collapse
has a section that chooses \(X_0\) over \(X\) and fixes \(O,1\).
The fork arrows give a natural transformation from the composite
of collapse followed by the section to the identity. It induces
an equivalence on any diagram that inverts the fork arrows.

Reattach the row with head \(EH\) along the subposet on \(O,E_{EH},H_{EH},1\)
and the row with head \(HE\) along the corresponding subposet. The collapse
maps each row and its attaching subposet isomorphically to their labeled
counterparts. Every chain lies in one of the two rows or in the part
with both heads removed, so the nerve is a union along subcomplexes.

Write \(B\) for the part with both heads removed and \(R_h,A_h\)
for the row and its attaching subposet for \(h=EH,HE\). For any
target \(\mathcal V\) the category of diagrams on the union is
\[
 \Fun(B,\mathcal V)\!
  \times_{\prod_h\Fun(A_h,\mathcal V)}
          \prod_h\Fun(R_h,\mathcal V) .
\]
Since the nerve inclusions are monomorphisms, this is a
homotopy pullback. The same formula applies after the
collapse, when the two attaching subposets coincide in the
base. The last two factors remain unchanged. In the first
factor we restrict to the full subcategory of diagrams inverting
the fork arrows. Taking the pullback proves the claim.

The argument also works if we contract just one fork, start with
only one fork, or omit \(O\). It applies equally to maps of
diagrams. In particular, on the punctured poset obtained by
omitting only \(O\), it identifies cones from any constant diagram.

To compute the maps out of \(O\), repeat the high
point of each triple twice, writing \((l,h,h,h,r)\)
for \((l,h,r)\). The inclusion from the constant
triple at \(d_0\) to \((q,t,p)\) then factors as
\[
 \overline{d_0}\ \le\ (q,q,d_0,p,p)\ \le\ (q,t,t,t,p).
\]
The first step subdivides the input and output through \(p,q\).
The second compares the intervening paths through \(d_0\) and \(t\)
with endpoints \(p,q\). Transposing \(GJI^R\simeq FII^R\to F\)
gives \(Gm_0F^R\). Exchanging the letters gives \(F\bar m_0G^R\).

The arrows to the projection entries are the two counits
in each row. The cone arrows to \(E_0,H_0\) evaluate to
\(F\varepsilon_I F^R,G\varepsilon_JG^R\), and the arrow
to \(1\) evaluates to \(\varepsilon_L\). The triangles of
this path diagram compare these composites with the two
row projections. The simplices ending at \(1\) further
identify their homotopies over \(1\). Collapsing the forks
now gives \eqref{shared} with its map to the pullback.

For example, the two routes to \(E\) are
\[
 \begin{aligned}
 O&\xrightarrow{F\bar m_0G^R} EH
                          \xrightarrow{E\varepsilon_G} E,\\
 O&\xrightarrow{Gm_0F^R} HE
                          \xrightarrow{\varepsilon_G E} E.
 \end{aligned}
\]
The second composite is \(F\varepsilon_I F^R\) by
definition of \(m_0\). For the first composite we use
the following identity before postcomposing by \(F\).
\[
 (F^R\varepsilon_G)(\bar m_0 G^R)
        \simeq\varepsilon_I F^R
        \qquad(J^RG^R\simeq I^RF^R).
\]
The \(F\)-transposes of the two sides are the composite
counits of \(GJ\) and \(FI\), which the given square
identifies. In the expanded diagram the triangles through
the row heads and through \(E_0\) give the two comparisons.
They glue along the edges from \(O\) to \(E_{EH},E_{HE}\).
Appending the terminal vertex gives the corresponding
tetrahedra. Using \(H_0\) in place of \(E_0\) gives
the other projection with the same edge \(O\to1\).
Thus both comparisons lift simultaneously to \(N\).

To compare the expanded diagram with the first cube, append \(t,t\) to
each nonconstant triple in the \(EH\) row and prepend \(t,t\) to each
nonconstant triple in the \(HE\) row. Extend each constant triple to
the constant string of length five with the same value. In the resulting
monotone diagram the two \(H\) entries coincide at \((t,t,q,t,t)\).

Replacing the string of \(H_0\) by this common string gives a map
of diagrams that evaluates to an equivalence. Indeed, the only
change is the inclusion from the constant string at \(q\), which
contracts the exterior subdivisions on both sides. The result is
the pullback of \eqref{prismstrings} under collapse of the \(H\)
fork, with the \(E\) fork retained at \(110\leftarrow010\to011\).

Both comparisons with the original triples start from the mixed padding
\emph{before} we replace \(H_0\). In particular, the source at \(H_0\) is
\((q,q,q,q,q)\), since \((t,t,q,t,t)\) need not lie below either uniform padding.

On each row, including its constant strings, we have a pointwise
inclusion into the diagram obtained by padding \emph{all} strings
on the side chosen for that row. The inclusion fixes the
nonconstant entries. At each constant entry it contracts an
exterior subdivision, so it evaluates to an equivalence. Uniform
padding adds only identity steps to the three-entry paths.

On the overlap of the two rows, let \(V\) vary over the cut sets
of the constant strings. The two uniform paddings are the middle
terms of the square of inclusions
\[
\begin{tikzcd}[column sep=large]
 (V,V,V,V,V)\ar[r]\ar[d]&
 (V,V,V,t,t)\ar[d]\\
 (t,t,V,V,V)\ar[r]& (t,t,V,t,t).
\end{tikzcd}
\]
All four strings have the same central low point \(V\). On the input
side they descend from \(t\) to \(V\) with identity forward steps.
On the output side they ascend from \(V\) to \(t\) with identity
backward steps. The square is therefore a product of two independent
contractions. Write \(f_V=X(V\to t)\). The input contraction
compares presentations of \(f_V^R\) by their counits, and the output
contraction compares presentations of \(f_V\) by composition.

Apply the repeated-vertex rule of Section~\ref{transfer} in
the lax functor two-category on the subposet of constant
strings. Horizontal composition there identifies the whole
square with the two contractions of \(f_Vf_V^R\) in either
order. This identification is natural even along \(O\to
E_0\to1\) and \(O\to H_0\to1\). Since every chain lies in a
row together with its constant strings, the resulting homotopy
on the overlap glues the equivalences on the two rows.

For the second cube, exchange the sides on which we pad the rows. The \(E\)
fork then collapses to \(101\), while the \(H\) fork remains. Both cubes
thus give the specified common diagram together with its cone from \(O\).

\smallskip\noindent\emph{The right Kan extension.}
We use the collapse maps to compute the right Kan extension
in \cite[p.~32]{DW}. Write \(\square^3=\langle1\rangle^3\)
and let \(\pi_i:\square^3\to\Gamma\), \(i=1,2\), be the
label maps in the two rows of \eqref{outertable}. The
map \(\pi_1\) sends the fork \(110\leftarrow010\to011\)
to \(E\), and \(\pi_2\) sends it to \(H\). Both maps keep
\(EH\) and \(HE\) distinct. Each collapses the remaining
fork in Figure~\ref{prismforks}. Write \(P_i\) for the
evaluated outer cubes and \(D_\Gamma\) for the diagram
on \(\Gamma\) obtained from the expanded triples.

The padding comparisons give \(\pi_i^*D_\Gamma\simeq
P_i\) as diagrams, including the cone at \(000\). Since
the target Hom is stable and all the comma posets are
finite, \(\pi_i^*\) has a right adjoint \(\Ran_{\pi_i}\).
Full faithfulness makes the unit at \(D_\Gamma\)
invertible. Since \(P_i\) belongs to the essential image,
the counit at \(P_i\) is also invertible. We obtain
\[
 D_\Gamma\xrightarrow{\sim}\Ran_{\pi_i}\pi_i^*D_\Gamma
              \simeq\Ran_{\pi_i}P_i,\qquad
 \pi_i^*\Ran_{\pi_i}P_i\xrightarrow{\sim}P_i .
\]
Write a superscript \(\circ\) for the punctured diagrams and
indexing maps. The same argument applies to \(\pi_i^\circ\).
For \(Z\in\Gamma\setminus\{O\}\), every vertex \(x\) with
\(Z\le\pi_i(x)\) is different from \(000\). Hence the comma poset
computing the right Kan extension at \(Z\) is unchanged by
puncturing. The corresponding counits agree by restriction.
For a test object \(Y\), write \(\Delta Y\) for its constant
diagram. The resulting comparison of cones is
\[
 \Map(\Delta Y,D_\Gamma^\circ)
 \xrightarrow{\sim}
 \Map(\Delta Y,(\pi_i^\circ)^*D_\Gamma^\circ)
 \xrightarrow{\sim}
 \Map(\Delta Y,P_i^\circ).
\]
The second equivalence restricts the comparison on the whole
cube. Equivalently, it is the counit under the unit
identification above. For \(Y=O\) it carries the cone of
\(D_\Gamma\) to that of \(P_i\) under \(O\simeq P_i(000)\).

The same right Kan extension thus compares the punctured limits
and the maps into them. The equivalences of total fibers use
the path diagrams with their cone simplices, without assuming
that the vertex labels determine a diagram.

\smallskip\noindent\emph{Parallel edges in the two slices.}
To recover the two sides of the counit square, we choose slices
in which the word map is the counit at the required end. In \(EHE\),
deleting the rightmost \(E\) leaves \(EH\), so we slice the first
prism in direction \(3\). In \(HEH\), deleting the leftmost
\(H\) leaves \(EH\), so we slice the second in direction \(1\).

In each undeleted outer slice take \(O\to HE\) as the horizontal edge.
Using the same horizontal coordinate in the deleted slice gives the
following pairs of parallel edges, with labels from \eqref{outertable}.
\[
\begin{array}{c|c|c|cc|cc}
  &\text{slice}&\text{horizontal}
   &\multicolumn{2}{c|}{\text{undeleted, top}}&
    \multicolumn{2}{c}{\text{deleted, top}}\\ \hline
 TS'T &3&1&000\to100&O\to HE&001\to101& EH\to H\\
 S'TS'&1&3&000\to001&O\to HE&100\to101& EH\to E
\end{array}
\]
The two squares in each pair thus take the form
\[
 \begin{tikzcd}[column sep=large,row sep=large]
 O\ar[r]\ar[d]&HE\ar[d]\\
 U\ar[r,"\sim"']&U
 \end{tikzcd}
 \qquad\xrightarrow{\quad\text{delete }3\text{ or }1\quad}\qquad
 \begin{tikzcd}[column sep=large,row sep=large]
 EH\ar[r]\ar[d]&V\ar[d]\\
 U\ar[r]&1 .
 \end{tikzcd}
\]
Here \((U,V)=(E,H)\) for \(TS'T\) and \((H,E)\) for \(S'TS'\).
The lower horizontal arrow in the left square is a fork
equivalence. Taking horizontal fibers and then vertical
fibers in the two deleted slices gives, respectively,
\[
\begin{aligned}
 &\fib\big(\fib(EH\to H)\to\fib(E\to1)\big),\\
 &\fib\big(\fib(EH\to E)\to\fib(H\to1)\big).
\end{aligned}
\]
We identify both expressions with \(\fib(EH\to N)\) via
the projections labeled \(E,H\). To compute the induced
arrow, map the initial vertex of each slice to the limit
over the other three vertices. The map of slices gives
\[
\begin{tikzcd}[column sep=large]
 O\ar[r]\ar[d]&EH\ar[d]\\
 HE\times_U U\ar[r]& V\times_1 U .
\end{tikzcd}
\]
Projection from the lower left vertex to \(HE\) is an
equivalence. The lower right vertex projects to \(E,H\) in
the order specified by the labels. To compute the bottom map,
write the lower left vertex after collapse as \(HE\times_U
U\), where the second map \(U\to U\) is the identity. Its map
to \(V\) is projection to \(HE\) followed by deletion \(HE\to
V\). Its map to \(U\) is the second projection, which the
pullback cone identifies with the deletion \(HE\to U\).

These are the two projections of \(HE\) with their homotopy over
\(1\) from the \(HE\) row. Switching slices therefore preserves
the chosen path over \(1\). The cone calculation identifies
this square with \eqref{shared}. Taking vertical fibers gives
\eqref{commonarrow}, including its nullhomotopy in \(N\).

Changing the order of the fibers can affect the comparison.
For instance, on a square supported at its terminal vertex
\(Y\), swapping the loop coordinates acts on \(\Omega^2Y\)
by the degree \(-1\) interchange on \(S^1\wedge S^1\). In the
one-point compactification of \(\mathbb R^2\) this is reflection
across the diagonal. Here the map to \(N\) records the
homotopy between the two composites to \(1\). The identifications
of the deleted slices transport both labeled projections
and this homotopy to implement the change of order.

\smallskip\noindent\emph{The first prism and the wall comparison.}
For each deletion set \(A\subseteq\{q,w\}\), where \(w=p\), the two
paths of \eqref{NG} whiskered on the right by \(F^R\) are
\[
 n_A=(A,A,A,Ap,p),\qquad
 g_A=(Ap,t,Aq,t,p).
\]
Here juxtaposition of cut sets denotes union. The values of the
two squares are
\begin{equation}\label{walltable}
\begin{array}{c|c|c|c|c}
 A&\text{vertex}&\Nn F^R&\Gg F^R&\text{comparison}\\ \hline
 \emp&000&O&EHE& F\,\text{(top of (A2.5))}\,F^R\\
 \{q\}&100&HE&HE&\id\\
 \{w\}&010&E&EE&F\eta_FF^R\\
 \{q,w\}&110&E&E&\id
\end{array}
\end{equation}
The identities in this table include the canonical contraction
of subdivisions. For instance \(n_{\{q\}}=(q,q,q,t,p)\) and
\(g_{\{q\}}=(t,t,q,t,p)\) both evaluate to \(HE\). The
inclusion replaces the terminal refinement \(q\to t\) by the
same refinement with identity steps at its end.
The \(q\)-edge with \(w\) unselected is
\(Gm_0F^R:O\to HE\). Its image in the word square deletes the
left \(E\) by \(\varepsilon_F HE:EHE\to HE\).
The \(w\)-edge with \(q\) unselected is
\(F\varepsilon_I F^R:O\to E\), and its image deletes the middle
\(H\) by \(E\varepsilon_G E:EHE\to EE\).
In particular the unit is inserted at \(010\), on the face where
\(q\) is unselected.

To compare the \emph{maps of squares}, let \(P\) be the undeleted
slice of \eqref{prismstrings}. Its word counterpart is \(g\).
In the order of \eqref{walltable}, form the square of paths
\[
 R=\big(\overline{d_0},\ (q,q,q,t,p),\ \bar p,\ (t,t,t,t,p)\big).
\]
There are pointwise inclusions
\[
\begin{tikzcd}
 R\ar[r]\ar[d]&n\ar[d]\\
 P\ar[r]&g .
\end{tikzcd}
\]
The map \(R\to n\) changes only the first entry. It replaces
\(\overline{d_0}\) by \((d_0,d_0,d_0,p,p)\), subdividing the input
right adjoint. The map \(R\to P\) changes only the second entry,
replacing \((q,q,q,t,p)\) by \((t,t,q,t,p)\) and subdividing the
output refinement. Both maps evaluate to equivalences of squares.

The two composites to \(g\) express the same inequality in the poset of
diagrams of paths. Lemma~\ref{ladder} therefore identifies the comparison
in the first prism with the whiskered ladder, including the homotopies
on its faces. On the first \(q\)-edge, the contractions are precisely
the input and output subdivisions used above for the mate \(Gm_0F^R\).

Both calculations factor the edge through \((q,q,d_0,p,p)\). The
calculation with uniform triples has target \((q,t,t,t,p)\), and the
mixed padding of the first prism gives \((t,t,q,t,p)\). These two
paths need not be comparable, but both admit the intermediate string
\((q,q,q,t,p)=n_{\{q\}}\). The comparison with the first path moves
the backward step \(t\leftarrow q\) past two identities. The
comparison with the second moves the terminal refinement \(q\to t\)
past two identities. Both comparisons evaluate to equivalences.

The map from \((q,q,d_0,p,p)\) to the intermediate string is the
ordinary mate with input \(p\) and output \(q\). The two
composition simplices and the contractions of the identity steps
identify the projections to \(A_0\) from these factorizations.

The \(q\)-fibers in \(n\) are \(A_0\) on the face without
\(w\) and zero on the other face. Thus the projection from
the \(w\)-fiber is the whiskered projection defining
\eqref{wall}. In \(g\) the two fibers give \(K'E\). The common
labeled cones identify the induced map with \(v^{-1}F^R\).
The deleted slice is still the counit square. The map to it
from the undeleted word slice is the counit of the rightmost
\(E\). Thus the first prism gives an equivalence of arrows
\begin{equation}\label{firstprism}
 (A_0\xto{d}K')\ra(K'E\xto{K'\varepsilon_F}K')
 \quad\text{with components }(v^{-1}F^R,1).
\end{equation}
In particular it gives a specified path \(d\simeq p_v\).

\smallskip\noindent\emph{The second prism before applying \(G\).}
To express the second arrow out of \(A_0\) as \(G\widetilde
r\), we construct the comparison with target \(X_{12}\)
before applying \(G\). A calculation after postcomposition
by \(G\) alone would not give such a lift.

In the map of undeleted slices, the top row \(O\to HE\) maps
to \(HEH\to HE\) and the bottom row \(H\to H\) maps to \(HH\to
H\). Both right endpoints stay fixed, giving the rectangle
\[
\begin{tikzcd}[column sep=large]
 O\ar[r]\ar[d]& HEH\ar[r,"HE\varepsilon_G"]\ar[d]&HE\ar[d]\\
 H\ar[r,"G\eta_G G^R"']&HH\ar[r,"H\varepsilon_G"']&H .
\end{tikzcd}
\]
We lift this rectangle, including
its homotopies, to the smaller Hom.

In the second outer cube, subdivide the path at \(000\)
by replacing it with \((q,q,d_0,q,q)\). This subdivision
evaluates to an equivalence. The new path lies below
the paths at \(001,010\) and the word path at \(000\).
On the undeleted slice we obtain the rectangle
\[
\begin{array}{ccccc}
 (q,q,d_0,q,q)&\le&(q,t,p,t,q)&\le&(q,t,p,t,t)\\
 \big\downarrow&&\big\downarrow&&\big\downarrow\\
 (q,q,q,q,q)&\le&(q,t,t,t,q)&\le&(q,t,t,t,t).
\end{array}
\]
The leftmost entry in all six strings is \(q\). Omit the
common step \(q\to t\), the last in order of travel.
Lemma~\ref{ladder} gives a diagram with output in \(X_{12}\).
\[
\begin{tikzcd}[column sep=large]
 JJ^RG^R\ar[r]\ar[d,"\varepsilon_JG^R"']&
 G^REH\ar[r,"G^RE\varepsilon_G"]\ar[d,"G^R\varepsilon_F H"']&
 G^RE\ar[d,"G^R\varepsilon_F"]\\
 G^R\ar[r,"\eta_GG^R"']&G^RH\ar[r,"G^R\varepsilon_G"']&G^R .
\end{tikzcd}
\]
The first square is (A2.6) whiskered by \(G^R\) on the right.
The second is the interchange of the two counits. The full
bottom composite is the triangle identity at \(G^R\).

For the top composite identify \(J^RG^R\simeq I^RF^R\).
The top left arrow first inserts \(\eta_I\) between \(J\) and
\(J^R\), then applies \(m_0\) and \(\bar m_0\), with the final
whisker \(G^R\). We have
\[
 (F^R\varepsilon_G)(\bar m_0 G^R)\simeq\varepsilon_I F^R
       :IJ^RG^R\longrightarrow F^R ,
\]
where on the right we identify \(IJ^RG^R\simeq II^RF^R\). Both
\(F\)-transposes are the composite counit of \(L\). This identity and
the triangle identity for \(I\) reduce the long top arrow to \(m_0F^R\).

In the path poset, the string \((q,q,d_0,d_0,d_0)\) lies below
both \((q,q,d_0,q,q)\) and \((q,q,d_0,p,p)\). Both inclusions
subdivide the input right adjoint. From the latter string we can
reach \((q,t,p,t,t)\) through \((q,t,p,p,p)\) by taking the mate
with input \(p\) and then moving the input subdivision to the end.

The paths factor the same inequality. Since we have omitted the common
final step \(G\) throughout, we obtain the comparison with the long
edge and the homotopy of the pasted rectangle in the smaller Hom.

This construction avoids lifting a chosen homotopy through
postcomposition by \(G\). To check compatibility with the deleted
slice, replace the corner \(000\) by \((q,q,d_0,q,q)\) in the
\emph{whole} second outer cube. The string at the additional
neighbor \(100\) is \((t,t,p,t,q)\), which lies above the
replacement. Hence all relations to the deleted slice persist.

The new cube still maps by inclusions to the word cube.
The map from the old cube to the new one is a pointwise
equivalence over the word cube, relative to the deleted
slice. On the undeleted slice it is the subdivision that
exhibits the common final step \(G\) in the rectangle above.

The map from the first column to the middle column and
the identity on the last column define a map from the
outer square of the rectangle to its right square. Take
horizontal fibers in both squares, then vertical fibers.
The outer square gives \(\fib(m_0 F^R)\simeq\alpha F^R\)
because its bottom arrow is invertible. The right
square is the image under \(G^R\) of the counit square
\[
 \begin{tikzcd}[column sep=large]
 EH\ar[r,"E\varepsilon_G"]\ar[d,"\varepsilon_F H"']&
 E\ar[d,"\varepsilon_F"]\\
 H\ar[r,"\varepsilon_G"']&1 .
 \end{tikzcd}
\]
Its total fiber is \(G^RK'\) by the second ordering of the deleted
slice and exactness of \(G^R\). Write
\(\widetilde r:\alpha F^R\to G^RK'\) for the induced map.

Postcomposition by \(G\) restores the map on the undeleted slices.
The input subdivision at \(000\) identifies the source with \(A_0\)
by the same composite adjunction as in \eqref{shared}. Indeed,
\((q,q,d_0,d_0,d_0)\) also receives the constant \(d_0\) string,
and the two factorizations to the path at \(001\) compare the
first edges. Since the bottom fiber vanishes, we identify the
remaining fiber by its projection to the first edge. The deleted
slice stays fixed in the prism, and deleting the leftmost \(H\)
in the word cube induces \(\varepsilon_G K'\). We obtain a path
\[
 (\varepsilon_G K')(G\widetilde r)\simeq d .
\]

\smallskip\noindent\emph{Identification of the homotopy.}
Put \(D=\alpha F^R\). The two prism homotopies together specify a
point in the homotopy fiber at \(p_v\) of
\[
 \Map(D,G^RK')\longrightarrow\Map(GD,K'),\qquad
 z\longmapsto(\varepsilon_G K')(Gz).
\]
Denote the two paths by \(h_1:d\simeq p_v\) and
\(h_2:(\varepsilon_G K')(G\widetilde r)\simeq d\).
By adjunction the displayed map is an equivalence of
spaces, so its homotopy fiber is contractible. We
can therefore identify \((\widetilde r,h_1\circ h_2)\)
with \(r_v\) equipped with its transposition homotopy.
The path to \(p_v\) is part of the data in the
fiber, so this identification compares the homotopies
filling the squares as well as the arrows.

Inverting \eqref{firstprism} and composing with the
second prism gives a square with top arrow \((G r_v)(vF^R)\)
and bottom arrow \(\id_{K'}\). Whiskering the path to
\(p_v\) by \(vF^R\) and then cancelling gives exactly
the homotopy in \eqref{counitsquare}. On vertical
fibers the composite goes from \(TS'T\) to the common
total fiber and from there to \(S'TS'\), as claimed.
\end{proof}

\subsection{Distant generators and conclusion}
A distant relation corresponds to a product of two
one-cells. Use the same notation \(I,J,F,G\) for the
refinement square, now with the refinements on opposite
sides of a fixed separator. By (F), both \(m_0\) and \(\bar
m_0\) are invertible, so we can compute the interchange
in \eqref{oper} directly from the square and its counits.

Regard the vertical refinement as a morphism between horizontal
arrows \(I\to G\). By Lemma~\ref{block} we compute its right
adjoint pointwise in the horizontal diagram category. The fiber
of its counit is therefore an equivalence of the arrow \(G\) with
components \(T_J\) at the source and \(T=T_F\) at the target.

The comparison \(G T_J\to T G\) comes from \(GJJ^R\simeq
FIJ^R\xto{F\bar m_0}EG\) over \(G\). Its mate \(T_J
G^R\to G^R T\) comes from \(JJ^R G^R\simeq JI^R
F^R\xto{m_0F^R}G^RE\) over \(G^R\). To obtain the
mate, transpose the first comparison and use
\((F^R\varepsilon_G)(\bar m_0G^R)\simeq\varepsilon_I
F^R\) as in the proof of Proposition~\ref{calibrate}. On
the initial terms the two transposes are the composites
\[
 LL^R\to EH\to E,\qquad LL^R\to HE\to E .
\]
Both composites are identified with \(F\varepsilon_I F^R\)
over \(1\) by the cone calculation for \eqref{shared}. On
the terminal terms the comparison is the triangle identity
at \(G^R\). Together these comparisons give a map of arrows
before we take the fiber. Its transpose uses the same unit
and counit at both ends, so exactness of whiskering
identifies the fiber of the transpose with the claimed mate.

By substitution on lists, the product of the crossing
paths evaluates the horizontal counit fiber operation
on this equivalence of arrows. Before taking the
horizontal fiber, the interchange has the form
\[
 TH\ \xleftarrow{\ \sim\ }\ G T_J G^R\
      \xrightarrow{\ \sim\ }\ HT
 \qquad\text{over }T .
\]
Indeed the two legs are the comparison and its mate above, whiskered
by \(G^R\) and \(G\), respectively. Before taking the vertical fibers
the middle arrow \(G T_J G^R\to T\) is induced by
\[
\begin{tikzcd}[column sep=large]
 LL^R\ar[r,"F\varepsilon_I F^R"]\ar[d,"G\varepsilon_JG^R"']&
 E\ar[d,"\varepsilon_F"]\\
 H\ar[r,"\varepsilon_G"']&1 .
\end{tikzcd}
\]
The composite counit of \(L\) gives the square homotopy.
The maps to the squares for \(EH\) and \(HE\) change
only the initial vertex, by \(F\bar m_0G^R\) and
\(Gm_0F^R\), respectively. For any such refinement
square, the three-entry paths in Proposition~\ref{calibrate}
identify the projections and the homotopies over
\(1\). Taking total fibers gives the interchange
through the common square of \cite[Remark~2.4]{DW}.

Juxtaposing these cells with the remaining singleton blocks
gives the adjacent and distant two-cells in every weight.
The semigroup map preserves these products and their
attaching comparisons. This proves Theorem~\ref{main}.
\hfill\(\square\)

\begin{rem}
Contractibility is relative to the section, its projection homotopy,
and the one-strand identification. Forgetting the insertion homotopy
can change the space of choices. We make no uniqueness claim for
arbitrary lifts of a prescribed action on homotopy classes.
\end{rem}

\subsection{The boundary on four strands}
The adjacent and distant comparisons meet on the
boundary of a three-cell. We work before taking
the quotient to distinguish repeated copies of each
two-cell. The initial cap of \(\Pi_3\times I_3\)
has type \(3|1\) and the final cap has type \(1|3\).
Both carry the adjacent relation. Each row below
describes three edges of \(\Pi_3\) and the
cells they sweep out in the two time intervals.
\[
 \begin{array}{c|c|c}
  \text{edge type}&\text{first interval}&\text{second interval}\\ \hline
 2|1 &[0,1]\colon 2|2 &[1,3]\colon 3|1\\
 1|2 &[0,2]\colon 1|3 &[2,3]\colon 2|2
 \end{array}
\]
The boundary therefore consists of eight hexagons
carrying the adjacent comparison and six squares
carrying the distant comparison. At a shared vertex
the path visits the four slots \(3,2,1,0\) in order.
The two incident edges retain different breaks, as in
Figure~\ref{fourthstrand}. We must compare the homotopies
that identify their paths at the common vertex.

Consider the contribution of the three-letter word in
Figure~\ref{slotinterior}. Put \(E_*=\{1,2\}\) and order
the decoration coordinates by \(1,2\). Denote the long
edge by \(\Psi(z_1,z_2)=\Psi_{E_*}(z_1,z_2)\). Write
\(e_{31}(z_2)\) for the edge across the two rightmost
letters and \(e_{20}(z_1)\) for the edge across the two
leftmost letters, in each case fixing the remaining letter.

At \((1,1)\) the middle column lists the four faces of
\(\Phi_{E_*,E_*}\). The last column gives the long edge required
by each two-letter comparison after restriction or merger.
\[
 \begin{array}{c|c|c}
 \text{slots}&\text{face at }(1,1)&\text{required long edge}\\ \hline
 3,2,1&\lambda_R&e_{31}(0)\\
 2,1,0&\lambda_L&e_{20}(0)\\
 3,1,0&\tau_1(1)&\Psi(0,0)\\
 3,2,0&\tau_2(1)&\Psi(0,0)
 \end{array}
\]
Here \(\tau_1(z_2)\) comes from \(\Phi_{E_*,\{1\}}\) at
\((1,z_2)\), and \(\tau_2(z_1)\) comes from \(\Phi_{E_*,\{2\}}\)
at \((z_1,1)\). By Proposition~\ref{factor} the first
two faces are the local triangles. We obtain their
prescribed long edges by adjoining the strips
\(e_{31}(\omega)\) and \(e_{20}(\omega)\), where \(\omega\)
is the path from \(1\) to \(0\) in \eqref{decorationstrip}.
For the last two faces the zero-face rule gives
\(\tau_1(0),\tau_2(0)\), to which we adjoin
\(\Psi(\omega,0)\) and \(\Psi(0,\omega)\), respectively.

The prism \(\tau_1(\omega)\) relates \(\tau_1(0)\) to
\(\tau_1(1)\). Its side strips are \(e_{31}(\omega)\) and
\(\Psi(1,\omega)\), and the remaining side is constant.
The prism \(\tau_2(\omega)\) gives the analogous comparison
with side strips \(e_{20}(\omega)\) and \(\Psi(\omega,1)\).
On gluing, the strips along \(31\) and \(20\) each occur
twice with opposite orientations and contract by
retracing. Along \(30\) we are left with the two routes
\[
 (1,1)\to(1,0)\to(0,0),\qquad
 (1,1)\to(0,1)\to(0,0)
\]
in the realized decoration square. The map
\((s,t)\mapsto\Psi(\omega(s),\omega(t))\) identifies
the two homotopies relative to their endpoints.
The remaining boundary is that of the slot
tetrahedron, which \(\Phi_{E_*,E_*}\) fills.

The tetrahedron compares the mergers at the common vertex.
Filling the entire Salvetti cell also requires a family of
paths over the original hexagon. Evaluating \(Sf_{\le3}\) on the
hexagon supplies this family, and the word comparisons attach
the side faces described above. By \eqref{squaregeom} and
Theorem~\ref{extension} the family transfers to the new cell
together with its boundary homotopy.

\newpage
\section*{Use of AI tools}
I first heard about Conjecture~3.32 of Dyckerhoff and Wedrich in a
casual conversation with Yang Hu while I was working at Shanghai Fuxi
Quantum Technology Co., Ltd. At the time I was experimenting with a
workflow for AI-assisted research and decided to try it on this
conjecture. After more than sixty rounds of exploration with Astra~6,
I still had no complete proof. When Astra~6.3 became available, I
picked up where I had left off and completed the proof after several
more rounds.

I shared the first draft with Yang Hu, who read and understood parts
of the proof and used Anthropic's Claude Code with Fable~5.2 to
conduct an adversarial review. The review suggested
numerous revisions. I used Astra~6.3 to address the objections one by
one. Several rounds of review and revision led to the present version.

\end{document}